\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Finite-Variance Universality for the Typical Number of Nash Equilibria},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\newcommand{\paperversion}{1.3}
\newcommand{\paperdate}{18 December 2026}
\newcommand{\repourl}{https://github.com/tatashbar/finite-variance-universality-nash-equilibria}
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks[2]
\title{Finite-Variance Universality for the Typical Number\\ of Nash Equilibria}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version \paperversion, \paperdate}
\begin{document}
\maketitle
\begin{abstract}\lefthyphenmin=2 \righthyphenmin=3
Let $N_n$ count all exact pure and mixed Nash equilibria of an $n$ by $n$ bimatrix game whose $2n^2$ payoffs are independent draws from a fixed absolutely continuous law $F$ with mean zero and variance one. We prove a two-sided comparison between the normalized logarithm of $N_n$ and a smoothed integral without tangent determinants. The comparison uses only a second moment beyond absolute continuity and requires no prior lower bound on the number of equilibria. The key estimate controls the loss in log count caused by one payoff row. A random subset of its coordinates brings a large family of constraints close to their targets. Interpolation on the remaining coordinates controls the probability that their combined weight is very small. The resulting recovery estimate and a truncated second-moment comparison apply even when every higher absolute moment is infinite. Combined with results of our paper ``The Typical Number of Nash Equilibria in Gaussian Bimatrix Games'' (version 1.5, doi:10.5281/zenodo.25341317), which gives a computer-assisted proof that the typical rate for independent Gaussian payoffs is $s_*$ (we use its Lemma~4, Theorems~5 and~6, its exterior bounds, the quadrature error bounds of its Sections~7.4--7.6, and Theorem~8 in the localized form given by its proof), and with a computer-assisted inequality verified here, we obtain $n^{-1}\log N_n\to s_*$ almost surely, with $0.27724911574<s_*<0.27724911592$. The convergence holds under every coupling across sizes. When a game is drawn first and then one of its equilibria is chosen uniformly, the common support fraction tends to $0.30350612\ldots$. We also identify the joint limiting empirical law of activity, strategy weights and scores. Gaussian payoffs correlated within each cell are treated in our companion text ``Payoff Correlation and the Typical Number of Nash Equilibria'' (version 1.4, doi:10.5281/zenodo.25363143), where the typical rate is identified for small correlations under the strict comparisons proved in the Gaussian paper. In our text ``Concentration of the Number of Nash Equilibria in Gaussian Bimatrix Games Across the Full Correlation Range'' (version 1.2, doi:10.5281/zenodo.25365353) we prove, for the same correlated payoffs, that the normalized logarithm of the count concentrates around its mean uniformly over all correlations in $[-1,1]$, including identical payoffs and zero sum; that text does not prove that the means converge. For Gaussian payoffs of within-cell correlation $-9/20$, our text ``The Typical Number of Nash Equilibria in Gaussian Bimatrix Games at Correlation $-9/20$'' (version 1.1, doi:10.5281/zenodo.25370097) identifies the typical rate with computer assistance, as a constant in $(0.1981269210,0.1981269238)$, and on an open interval of correlations about $-9/20$ of unspecified length. For Gaussian payoffs correlated within each cell, our text ``The Dimension Limit for the Number of Nash Equilibria in Gaussian Bimatrix Games'' (version 1.0, doi:10.5281/zenodo.25400153) proves conditions that any failure of convergence of the means of $n^{-1}\log N_n$ must satisfy; it does not prove convergence, and whether the limit exists at every correlation remains open. Neither this paper nor the Gaussian paper has yet been peer reviewed.
\end{abstract}

\noindent\textit{Keywords.} Random bimatrix games, exact Nash equilibria, universality, heavy tails, logarithmic counts, game-first selection. \par\smallskip\noindent\textit{JEL classification.} C72.

\section{The count, its limit and the comparison theorem}
\label{sec:result}

In a random bimatrix game the expected number of equilibria can be
dominated by games with unusually many of them. To measure how many
equilibria a player typically faces, we take the logarithm in each
game before studying its distribution. We ask whether its leading
term depends on the law of the payoffs beyond their first two moments.
There is a difficulty even for a fixed support. An indifference
constraint is an equality, so changing a payoff can create or destroy
an equilibrium on that support.

Write $C_1=A,C_2=B^\top$ for the two payoff operators. Their entries
are jointly independent with a common law $F$. Except where stated
otherwise, $F$ is fixed, absolutely continuous, centered and of
variance one. Both players have $n$ actions. All logarithms are
natural. Let $I_i$ denote the support of player $i$.
A player's mixed strategy $\sigma_i$ has positive unit
direction $u_i=\sigma_i/\|\sigma_i\|_2$ on its support. Set
$T_i=\max_l(C_i u_j)_l$ for $j=3-i$. The Nash conditions are
$(C_i u_j)_l=T_i$ on $I_i$ and $(C_i u_j)_l\le T_i$ elsewhere.
We recover $\sigma_i$ by dividing $u_i$ by its coordinate sum.
Let $N_n$ count all exact pure and mixed Nash equilibria. Existence and the generic rank conditions give
$1\le N_n\le\binom{2n}n-1<4^n$ almost surely. Indeed unequal support sizes force
a rank defect on the side with more indifferences. For equal sizes
the row differences have a one-dimensional null space on each side
and the positive ray, if present, determines the strategy. Each
unwanted extra equality has probability zero. In pointwise estimates
we set the count and marked counts to zero on nongeneric matrices,
a null set for every matrix law used for exact counts here. Write
$L_n(F)=n^{-1}\log N_n$ and let $G$ also denote the standard
Gaussian law when used as a distribution.

\begin{theorem}[Finite-variance universality, given the Gaussian inputs]\label{thm:main}
Under the inputs of Section~\ref{sec:inputs}, for every $F$ as above
$L_n(F)\to s_*$ in probability, in every finite $L^q$, $q\ge1$,
and almost surely under any coupling across sizes.
For each $a>0$,
\[
 \Pr\{L_n>s_*+a\}\le e^{-c_a n},\qquad
 \Pr\{L_n<s_*-a\}\le e^{-c'_a n^{1/17}}
\]
for large $n$, with constants allowed to depend on the law. The power $1/17$ is a convenient choice. We do not claim it is optimal.
If a game is drawn first and an equilibrium is then sampled
uniformly among its equilibria, the common support size divided by
$n$ tends in probability to $p_*\simeq0.30350612$.
The empirical conclusion is stated in Section~\ref{sec:selection}.
\end{theorem}

\smallskip
{\small\textit{Status.} Version \paperversion, \paperdate. Not yet peer
reviewed. Theorem~\ref{thm:recover} and Corollary~\ref{cor:diff} are
independent of the Gaussian exponent. The identification of the full
rate in Theorem~\ref{thm:main} uses more than a Gaussian count limit:
it uses the results of \cite{gauss} listed in Section~\ref{sec:inputs},
the lower bound in the localized form of Lemma~\ref{lem:loc}, and the
computer-assisted Lemma~\ref{lem:shared}, in which one pair of
multipliers must control all possible row thresholds. The accompanying
programs verify the numerical inequalities under the stated arithmetic
assumptions. They do not check the probabilistic arguments; the
Gaussian deformation and the analysis of nearly identical noise copies
are taken from the proofs of \cite[Theorems~6 and~8]{gauss}
(Section~\ref{sec:howdone}).\par}

\smallskip
\noindent{\small\renewcommand{\arraystretch}{1.1}%
\begin{tabular}{@{}p{.24\linewidth}p{.718\linewidth}@{}}
\toprule
\textbf{Analytic comparison}&
Theorem~\ref{thm:det} controls tangent determinants at fixed noise.
Theorem~\ref{thm:recover} removes the smoothing in normalized mean.
Lemma~\ref{lem:diffrep2} treats diffuse coordinates under uniformly
integrable squares.\\[4pt]
\textbf{Numerical argument}&
Lemma~\ref{lem:shared} gives multipliers independent of the tie.
The local curvature calculation and the global cover are in
Appendices~\ref{sec:local} and~\ref{sec:global}.\\[4pt]
\textbf{Results given the inputs}&
Theorems~\ref{thm:bulk2} and~\ref{thm:select} identify the rate and
selection law. Theorem~\ref{thm:strong} gives the deviation bounds and
almost sure convergence; Corollary~\ref{cor:stretched} sharpens the
lower deviation bound to $\exp(-cn^{1/17})$.\\[4pt]
\textbf{Reproducibility}&
Section~\ref{sec:checks} separates exact finite calculations, tail
diagnostics and numerical certificates. The repository includes the
programs, their outputs and instructions for an offline run
(Section~\ref{sec:howdone}).\\
\bottomrule
\end{tabular}\par}

\subsection{The scalar equations and the Gaussian inputs}\label{sec:inputs}

Let $\varphi$ and $\Phi$ be the standard normal density and
distribution function. The Gaussian paper \cite{gauss} uses a zero of its equation (10)
in the box of maximum radius $5.1\cdot10^{-13}$ about
\[
 (.603777635988475,\ .4010521641293752,\ .9702941684202102).
\]
Use the solution $(s_0,t_0,v_0)$ of Lemma 4 there and the rate
in its equation (6).
The scalar $t_0$ is
unrelated to smoothing. For independent standard normals $H,Z$ set
\[
 a=t_0H,\quad b=v_0-s_0Z,\quad w_0=\sqrt{1+s_0^2-t_0^2},\qquad
 J(x)=\int_0^\infty e^{xu-u^2/2}\,du .
\]
Let $R=w_0J(a)+J(b)$, $m=w_0J'(a)/R$, $c=J'(b)/R$,
$p_*=\mathbb E[w_0J(a)/R]$, $\lambda_0=p_*/w_0^2$,
$\mu_0=\lambda_0 t_0^2$. The three equations are
$\mathbb E m^2=\lambda_0 s_0^2$,
$\mathbb E(c-b)^2=\mu_0$, $\mathbb E c=v_0$.
With $K=\varphi(b)R$ and $\phi=\tfrac12\log p_*$, equation (6) of
\cite{gauss} becomes
\[
 s_*=2\{\mathbb E\log K+\lambda_0(1+s_0^2)/2-\mu_0/2-\phi p_*\}
             +p_*(\log p_*-1)=2\mathbb E\log K .
\]
Only the chosen root is needed. To obtain the unit mean constants put
$D_{\rm m}=\lambda_0/(\mathbb E m)^2$, $q_0=D_{\rm m}s_0^2$,
$q_1=D_{\rm m}+q_0$, $\mu=\mu_0/D_{\rm m}$,
$\lambda_{\rm m}=\lambda_0/D_{\rm m}$ and
$\nu_{\rm m}=\sqrt{D_{\rm m}}v_0$.

The constant obeys
$0.27724911574<s_*<0.27724911592$ \cite[Theorem~1]{gauss}.
The identification of the limit in Theorem~\ref{thm:main} uses the
following inputs. Items 1 to 3 are results proved in the Gaussian
paper \cite{gauss}, item 3 in the localized form that its proof gives
(Lemma~\ref{lem:loc}); that paper, like this one, has not yet been
peer reviewed. Item 4 concerns the computer-assisted steps.
All Gaussian theorem numbers refer to version 1.5 of \cite{gauss}.

\begin{enumerate}
\item We use the scalar identities, the root enclosure and contraction
factor of Gaussian Lemma 4, the corrected pair inequality of
Theorem 5, and the exterior bounds in its Sections 3 and 7.
Theorem 5 enters only through Theorem 8 (item 3).
\item We use the one-way Gaussian transfer of Theorem 6, including
the uniform estimate on the deformation determinant in Lemma 7.
Section~\ref{sec:upper} specifies how the auxiliary law enters.
\item We use \cite[Theorem~8]{gauss} in the localized form of
Lemma~\ref{lem:loc} below. The statement of that theorem does not
bound the strategy coordinates or the ties; its proof does, and
Lemma~\ref{lem:loc} records the consequence. The unrestricted
Gaussian count limit alone does not imply this localization.
\item The computer-assisted steps (Lemma~4 of \cite{gauss} and
Lemma~\ref{lem:shared} here) assume IEEE binary64 arithmetic with
rounding to nearest, gradual underflow, correctly rounded square roots,
no contraction or reassociation, long double with at least 64 significand bits and directed MPFR
endpoints. Their analytic error bounds are proved in
\cite[Sections~7.4--7.6]{gauss} and extended to the present ranges in
Appendices~\ref{sec:local} and~\ref{sec:global}.
Lemma~\ref{lem:shared} is a computer-assisted lemma of this paper,
not a result of \cite{gauss}: here the two multipliers must work for
all row thresholds at once, whereas the Gaussian upper bound by itself
permits the choice to depend on a common threshold.
\end{enumerate}

The next comparison does not use these inputs. In particular the
Jacobian in Section~\ref{sec:det} concerns tangent directions at
fixed Gaussian noise. It is separate from the deformation determinant
in Gaussian Lemma 7.

\subsection{Smoothing and results independent of the Gaussian exponent}

For a support pair $(I,J)$ of common size $k$, put
$c_m=\prod_{l=1}^m\mathbb E\chi_l$, $c_0=1$, where $\chi_l$
is the length of an $l$-dimensional standard Gaussian vector. The
positive sphere's area times the average tangent Jacobian is
\[
 \mathcal A_k=2^{-k}|S^{k-1}|\sqrt k\,c_{k-1}
     =2^{1-k}\sqrt k\,(2\pi)^{(k-1)/2}.
\]
The last identity follows by telescoping the gamma ratios in the
chi means.
Use $\rho=\sqrt{1-t^2}$ with $0<t<1$ and let $\varphi_\rho$ be
the centered Gaussian density with standard deviation $\rho$.
For a unit direction $u$ uniform on the positive sphere of $J$ set
\begin{align*}
 B_t(M;I,J)&=\mathcal A_k\mathbb E_u\int_{\mathbb R}
 \prod_{l\in I}\varphi_\rho(T-tM_lu)
 \prod_{l\notin I}\Phi((T-tM_lu)/\rho)\,dT,\\
 Z_t^1&=\sum_{k=1}^n\sum_{|I|=|J|=k}B_t(A;I,J)B_t(B^\top;J,I),\qquad
 H_{n,t}=n^{-1}\log(1+Z_t^1).
\end{align*}
Here $M_l$ denotes row $l$. An admissible mark $w\in[0,1]$
is a deterministic measurable function of the support pair, the
directions, the ties and the inactive scores, all in unit-direction
units. Holding everything else fixed and varying one inactive score
below its tie, require either identically zero values or ratios
between $e^{-C_*}$ and $e^{C_*}$, uniformly in $n$. This includes
hard restrictions on supports, ties and directions.
Expand inactive probabilities into score densities integrated below
the ties and insert $w$ inside the joint integral. Write
$Z_t^w$ for the resulting mass and $N^w$ for the corresponding weighted
exact count. Theorem~\ref{thm:recover} proves
\[
 \lim_{t\uparrow1}\limsup_n
 \mathbb E|L_n(F)-H_{n,t}(F)|=0
\]
and the analogous marked statement with baseline one on both sides.
This is two-sided recovery in normalized mean. It implies the
double-limit probability bound for every fixed tolerance, even in the
absence of a positive count exponent. Section~\ref{sec:recovery}
also gives an exponential upper tail relative to the actual mean of
$\log N_n$.

\begin{corollary}[Exact comparison for diffuse directions]\label{cor:diff}
Let $b_n\to0$ be any positive sequence. Restrict both unit directions
by $\|u_i\|_\infty\le b_n$ and allow any further common admissible marks.
The laws of $n^{-1}\log(1+N^w)$ under $F$ and $G$ have bounded-Lipschitz
distance tending to zero. This comparison uses none of the inputs
in Section~\ref{sec:inputs}.
\end{corollary}
\begin{proof}
With bounded ties use Theorem~\ref{thm:recover} on each end and
Lemma~\ref{lem:diffrep2} at fixed $t$ between them. Smooth bounded
Lipschitz functions by convolution at fixed width, which bounds the
first three derivatives uniformly over the unit ball of tests.
First send $n\to\infty$, then $t\uparrow1$, then the width to zero.
The exact tie cutoff can be removed by the elementary tie cutoff of
Section~\ref{sec:diffuse2}: the bound
$\mathbb E\sup_{\|u\|\le1}n^{-1}\sum_i|R_iu|\le3$ and Markov's
inequality give a probability $O(1/(\kappa D))$, which is enough for
the bounded-Lipschitz conclusion. Alternatively, a fixed positive support cutoff followed by
Lemma~\ref{lem:spread} bounds ties on all remaining labels.
\end{proof}

\subsection{How the proof works}

A single support may have an arbitrarily narrow success sector.
Bounding each label's success probability from above leaves open
how often the total weight is very small. The proof uses four separate estimates.
\begin{itemize}
\item Section~\ref{sec:spread} needs atomlessness and uniform
integrability of squares to separate the relevant one- and
two-dimensional subspaces. Randomized rounding replaces a global
operator norm bound, which need not hold for heavy-tailed entries.
\item Section~\ref{sec:crossing} uses bounded independent variables
on a small set of coordinates. A maximum over separated directions
and a stopping argument bring a sufficient fraction of the angular
mass near its required score. The mass loss has logarithm of order
the squared displacement.
\item Sections~\ref{sec:fiber} and~\ref{sec:large} use a bounded
density on a compact set. The density need not be smooth or bounded
below, and the set may have empty interior. Analyticity enters in
a finite Fourier approximation or a Gaussian comparison. In small
dimension relative to the log threshold, interpolation along
coordinate fibers starts a continuation to an independent input.
In larger dimension, averaging a separate set of large coefficients
for each test makes Gaussian replacement possible.
\item Sections~\ref{sec:rows} and~\ref{sec:recovery} extract the
bounded component from the given density. Unbounded shifts are
controlled in mean square, before conditioning on their locations.
A floor of $e^{\eta n}$ absorbs exceptional label pairs during
the proof. It can be taken to rate zero at the end.
\end{itemize}
Lemma~\ref{lem:diffrep2} compares the remaining diffuse columns by
summing squared weights against a measure chosen before each row is
exposed. The exceptional coordinates produce a separate threshold at
each receiving action. Section~\ref{sec:upper} handles these thresholds,
Section~\ref{sec:selection} treats selection, and
Section~\ref{sec:strong} proves the deviation bounds.
\subsection{Related work}

Nash's existence theorem \cite{nash} gives a lower bound of one for
the count. Even finding many equilibria on small supports leaves the
exponential rate open. For independent Gaussian payoffs, B\'ar\'any,
Vempala and Vetta \cite[Corollary~12]{bvv} show that with probability
tending to one there is an equilibrium using two actions on each side.
For random zero-sum games with independent entries from a symmetric
law of finite positive variance, Zhou \cite{zhou} obtains Gaussian
fluctuations of the support sizes about $n/2$; there the equilibrium
is unique and no count is involved.
In \cite[Theorems~41 and~48]{first} we obtain concentration of
the count on supports of common size $d$ for each fixed $d\ge2$ (which
also follows from the estimates of \cite{bvv}) and for
$d=\lfloor n^\iota\rfloor$ with $0<\iota<1/2$. For any positive integer
sequence $d_n=o(n)$, all support pairs of size at most $d_n$ together
number only $\sum_{k=1}^{d_n}\binom nk^2=\exp(o(n))$.

Berg and Weigt \cite{bw} and Berg \cite{berg} argued that the first
two moments should determine the large-game behavior. Berg's replica
calculation predicts the typical exponent at independence.
McLennan and Berg \cite[Section~2, p.~270]{mb} report the replica
values, about $0.2773$ for the rate and $30.35$ percent for the support
share, and state that for independent identically distributed entries
they should depend only on the first two moments, provided the second
moment exists and is nonzero. They describe a rigorous analysis of
these typical properties as a mathematical challenge. We prove this
prediction for absolutely continuous laws, given the inputs of
Section~\ref{sec:inputs}. The passage
to Gaussian payoffs in these calculations is a heuristic. In particular,
the central limit theorem for a fixed diffuse strategy leaves open what
happens when the strategy is selected by the same payoffs that determine
its scores.

For Gaussian games, McLennan and Berg \cite{mb} obtain
$n^{-1}\log\mathbb E N_n\to0.281644\ldots$.
The distinction between this rate and a typical count also affects
selection. If $N_n(D)$ counts equilibria with property $D$, the
probabilities under game-first sampling and pooling are respectively
\[
 \mathbb E\!\left[\frac{N_n(D)}{N_n}\right]
 \qquad\text{and}\qquad
 \frac{\mathbb E N_n(D)}{\mathbb E N_n}.
\]
Pooling weights games in proportion to their counts. By conditioning
on row and column sums, we show in \cite[Theorem~2]{first} that
$\Pr\{L_n>0.27909+\varepsilon\}$ decays exponentially for each
$\varepsilon>0$. The symmetric optimization in \cite{second} concerns
the second moment. The sharper typical
rate in \cite{gauss} uses a separate Gaussian argument. Our companion
text \cite{corr} varies the correlation within
each payoff pair. Its local limit theorem for the typical count at small correlations
(\cite{corr}, version~1.4) uses comparisons proved in \cite{gauss},
while its expected-count formula covers the full range. Our text
\cite{conc} treats the same correlated model and proves that the
normalized logarithm of the count concentrates around its mean
uniformly over all correlations in $[-1,1]$, including identical
payoffs and zero sum; it does not prove that the means converge.
Our text \cite{minus} proves with computer assistance that, for
Gaussian payoffs of within-cell correlation $-9/20$, $n^{-1}\log N_n$
converges almost surely to a constant in $(0.1981269210,0.1981269238)$,
and that the same identification holds on an open interval of
correlations about $-9/20$ whose length is not computed.
Our text \cite{dim} proves conditions that any failure of convergence
of the means of $n^{-1}\log N_n$ for these correlated payoffs must satisfy;
it does not prove convergence, and whether the limit exists at every
correlation remains open.

The proof here uses the Lindeberg comparison principle \cite{chat}.
Nakajima and Sun \cite{ns} prove that the threshold and free energy of
Ising perceptrons are universal for subgaussian disorder, using
estimates for the effect of adding one constraint. Sawhney and Sellke
\cite{ss} prove universality of the free energy of spherical spin
glasses under minimal moment assumptions, by separating configurations
with large coordinates. For critical points of spherical $p$-spin
models, Chen, Lu and Sen \cite{cls} prove that the annealed complexity
is universal for strictly subgaussian disorder, while Kim \cite{kim}
gives a bounded law with a smooth density for which the unrestricted
mean count has a larger rate, coming from configurations concentrated
on few coordinates. We compare typical counts, and we treat directions
with large coordinates separately. Ben Arous, Bourgade and McKenna
\cite{bbm} obtain the exponential growth of random determinants without
rotation invariance; the tangent determinants here are controlled at
fixed noise in Section~\ref{sec:det}.
A Nash support imposes both exact ties and
inequalities for unused actions. For independent entries with uniformly
bounded densities, Rudelson and Vershynin \cite[Theorem~1.1]{rv}
give upper density bounds for fixed orthogonal projections. Here the
density may be unbounded. The key lower-tail estimate concerns a sum
of dependent tests over support pairs, all evaluated on the same row.
\section{Uniform removal of the tangent determinants}
\label{sec:det}

At a prescribed unit direction, the Gaussian noises in the score
and its tangent derivatives are independent. This lets us compare the
smoothed expected count with the integral of Section~\ref{sec:result}.
Uniformity over support pairs and tangent spaces is essential, as the
number of support pairs grows exponentially.

Fix $0<t<1$ and $\sigma=\sqrt{1-t^2}$. Let $M$ be either unscaled
input $A$ or $B^\top$, and $Z$ a fresh independent standard Gaussian
matrix. Write $X=tM+\sigma Z$ and
$c_m=\prod_{j=1}^m\mathbb E\chi_j$, with $c_0=1$.
For a $k\times k$ submatrix with row and column sets $I,J$, let
$m=k-1$, let $H$ have orthonormal columns spanning $\mathbf{1}^\perp$
in $\mathbb R^k$, and let $U$ have orthonormal columns spanning
$y^\perp$ for any unit vector $y$ in $\mathbb R^k$. Define
\[
 D_t(M;I,J,y)=
 \frac{\mathbb E_Z|\det(H^\top X_{I,J}U)|}{c_m}.
\]
This is independent of the choice of bases. The determinant of the
empty matrix is one.

\begin{theorem}[Uniform determinant estimate]
\label{thm:det}
Suppose the entries of $M$ are independent, centered, of variance one,
and their squares are uniformly integrable across all indices and sizes.
Then
\[
 \frac1n\sup_{k,I,J,y}\left|\log D_t(M;I,J,y)\right|
 \xrightarrow{\mathbb P}0.
\]
In particular the assertion holds for every law $F$ of
Section~\ref{sec:result}, and for every deterministic hybrid of that law and the
Gaussian law. It requires no Gaussian count theorem.
\end{theorem}

\begin{proof}
We use two elementary facts on projected columns. For a vector $v$ of
independent centered entries of variance one with uniformly integrable
squares, and any deterministic orthogonal projection $P$ of rank $d$,
\[
 \|Pv\|^2/d\longrightarrow1
 \quad\text{in probability, uniformly as }d\longrightarrow\infty.
\]
Indeed, truncate each entry at absolute value $K$ by setting larger
entries to zero, then recenter. For the resulting vector $w$, the
expectation of $\|Pw\|^2/d$ differs from one by $o_K(1)$ as
$K\to\infty$, uniformly. Its variance is $O_K(1/d)$ by expanding the
quadratic form, using independence and $\sum_{ij}P_{ij}^2=d$.
Also $\mathbb E\|P(v-w)\|^2/d=o_K(1)$, proving the assertion by the
triangle inequality. The same calculation works with all variances in
$[0,1]$ for the upper tail only.

For any column $v$ of $X$, restricted to fixed coordinates, conditional
on $M$ the norm $\|Pv\|$ stochastically dominates $\sigma\chi_d$.
This follows from the fact that a centered Gaussian gives maximal
measure to a ball centered at zero, by integrating its density in
concentric layers. For any fixed positive integer $p$, this implies
\begin{equation}\label{eq:detdist}
 \mathbb E(\|Pv\|^2/d)^{-p}\le 1+o_d(1)
 \qquad (d\to\infty).
\end{equation}
Indeed the preceding convergence in probability applies to $v$, and
the inverse variables have uniformly bounded second moments for
$d>4p$ by the chi integral. The expectations on the left are bounded
by constants depending on $p,\sigma$ for every $d>2p$. The bounds
continue to hold given earlier independent columns when these
determine $P$. We also use
$\sqrt{m!}/c_m=\exp(O(\log(m+1)))$, by the gamma formula for the chi
means and Stirling's formula.

\paragraph{Lower bound.}
Choose an integer $\ell>4p+1$. For $m\le\ell$ use
$D_t\ge\sigma^m$ by successive Gaussian column distances given $M$.
For $m>\ell$ put $r=m-\ell+1$, and let $V$ consist of the first $r$
columns of $H^\top X_{I,J}$, in a fixed ordering. Within those $r$
coordinates one can select $r-1=m-\ell$ orthonormal tangent vectors.
Complete them to a basis of $y^\perp$. Conditional on $M$, the Gaussian
noises in all these tangent columns are independent. Integrating the
last $\ell$ columns given the first ones contributes at least
$\sigma^\ell c_\ell$ in expected volume by the shifted chi bound.
The volume of the first $r-1$ columns is at least
$\operatorname{vol}(V)/\|V\|_{\rm F}$, where
$\operatorname{vol}(V)=\sqrt{\det(V^\top V)}$. To see this, complete
the $r-1$ chosen vectors to an orthonormal basis of the first $r$
coordinates. The last added column increases volume by a factor
at most $\|V\|_{\rm F}$. Consequently, simultaneously for every $y$,
\[
 D_t(M;I,J,y)\ge
 W_{I,J}:=\frac{\sigma^\ell c_\ell}{c_m}
 \mathbb E_Z\frac{\operatorname{vol}(V)}{\|V\|_{\rm F}} .
\]
The right-hand side no longer involves $y$. For its inverse moment
work on $\mathcal E=\{\|M\|_{\rm F}\le n^2\}$, of probability
$1-O(n^{-2})$. Jensen and Cauchy--Schwarz give
\[
 \mathbb E[\mathbf{1}_{\mathcal E}W_{I,J}^{-p}]
 \le \left(\frac{c_m}{\sigma^\ell c_\ell}\right)^p
 \left(\mathbb E[\mathbf{1}_{\mathcal E}\|V\|_{\rm F}^{2p}]\right)^{1/2}
 \left(\mathbb E\operatorname{vol}(V)^{-2p}\right)^{1/2}.
\]
The middle factor is polynomial in $n$ since the remaining noise is
Gaussian. The ordinary columns of $V$ are independent. Their successive
distances in Gram--Schmidt are norms of rank $d$ projections of the
original columns, with $d=m,m-1,\ldots,\ell$, because $H$ is an
isometry on its column domain. Iterating \eqref{eq:detdist} gives
\[
 \mathbb E\operatorname{vol}(V)^{-2p}
 \le \left(\prod_{d=\ell}^m d^{-p}\right)e^{o(n)}.
\]
This estimate is uniform in $m\le n$ by summing uniform errors tending
to zero. Since $c_m\le\sqrt{m!}$, the bound on the inverse moment
is $e^{o(n)}$. For any $a>0$ choose $pa>\log 4$. Markov's inequality
and a union bound over at most $4^n$ submatrices exclude every
$D_t<e^{-an}$ with probability tending to one.

\paragraph{Upper bound.}
Truncate and recenter $M$ entrywise as above to obtain $M_K$.
Put $Y=tM_K+\sigma Z$ and $R=t(M-M_K)$. For a fixed positive integer
$q$ and a column $v$ of $Y$ restricted to any fixed coordinates,
\[
 \mathbb E(\|Pv\|^2/d)^q\le1+o_d(1).
\]
Indeed the upper-tail projection estimate applies. For every integer
$b\ge1$ the $2b$-th moment of a unit linear combination is bounded
in terms of $K,b$ by the bounded-variable exponential moment bound
and the Gaussian moment generating function. Writing the projected
squared norm as a sum of $d$ such squares and using Jensen yields
uniform integrability at the required power. Applying Gram--Schmidt to
each square minor $Y_{S,T}$ of size $j$ and then Jensen gives
\[
 \mathbb E_M\left(\mathbb E_Z|\det Y_{S,T}|\right)^{2q}
 \le (j!)^q e^{o(n)},
\]
uniformly in $j\le n$ for fixed $K,q$. Given $b>0$, choose
$2qb>\log 4$. With probability tending to one every such minor,
including the empty one, satisfies
$\mathbb E_Z|\det Y_{S,T}|\le e^{bn}\sqrt{j!}$.

For $u>0$, $K$ can be chosen fixed and sufficiently large that
$\|R\|_{\rm F}\le un$ with probability tending to one. Indeed the
average of the independent squared remainders differs from its mean
by $o_{\mathbb P}(1)$ by truncation and Chebyshev's inequality,
using uniform integrability, and the mean tends uniformly to zero
as $K\to\infty$. On these two events expand any $m$-rowed square
minor of $X=Y+R$ by multilinearity and Laplace expansion. Each
$s$-rowed minor of $R$ has absolute determinant at most
$(un/\sqrt s)^s$ by the arithmetic-geometric mean inequality for
squared singular values. Thus
\begin{align*}
 \frac{\mathbb E_Z|\det X_{S,T}|}{\sqrt{m!}}
 &\le e^{bn}\left(1+\sum_{s=1}^m
 \binom ms^2\left(\frac{un}{\sqrt s}\right)^s
 \sqrt{\frac{(m-s)!}{m!}}\right)\\
 &\le e^{bn}\left(1+\sum_{s=1}^m[C u(n/s)^3]^s\right)
 \le (n+1)e^{bn+C' u^{1/3}n}.
\end{align*}
We used $m!/(m-s)!\ge s!$, $s!\ge(s/e)^s$ and maximization of
$x\log(Cu/x^3)$ over $x>0$. Twice applying Cauchy--Binet to
$H^\top X_{I,J}U$ gives at most $k^2$ minors of size $m$ with
coefficients bounded by one. Dividing by $c_m$ therefore costs
only another polynomial factor relative to this estimate. Taking
$b,u$ arbitrarily small completes the proof.
\end{proof}

\paragraph{Application to the smoothed count.}
Condition on the two inputs $A,B^\top$. The Gaussian score noise in each
fixed direction is independent of the Gaussian tangent noise.
Write $T_t f$ for the conditional expectation of $f$ evaluated at
$t$ times both input operators plus $\sigma$ times independent fresh
standard Gaussian matrices. We give the change of variables explicitly. The active equations are
$X_{I,J}y-T\mathbf 1=0$. In the sphere and tie variables their absolute
Jacobian is $|\det[X_{I,J}U,-\mathbf 1]|=
\sqrt{k}|\det H^\top X_{I,J}U|$. On each chart choose a nonzero
coordinate of $y$ and solve for the $k$ active noise entries in
that column. The absolute Jacobian of this map is the displayed
Jacobian divided by the absolute determinant of the noise block
$(\sigma y_j)I_k$. The area formula counts the solutions with
multiplicity. Partitioning the sphere into charts and integrating
the other noise entries thus gives the pinned score density times
the conditional expected Jacobian. Inactive scores have their
ordinary densities. The same calculation on the two independent
matrices allows any joint nonnegative mark on these scores, the
ties and the directions. This includes $k=1$ with the empty
tangent frame. The positive sphere area and $\sqrt{k}c_{k-1}$
give exactly $\mathcal A_k$.

Consequently $T_tN_n$ is the integral for
$Z_t^1$ with each of its two factors multiplied inside
the direction integral by the corresponding $D_t$. If $a_n$ is the
maximum of the two suprema in Theorem~\ref{thm:det}, divided by
$n$, positivity gives, simultaneously for every $h\ge1$,
\[
 \left|\frac1n\log(h+T_tN_n)
       -\frac1n\log(h+Z_t^1)\right|\le2a_n.
\]
This controls even arbitrary nonnegative restrictions on the support
pairs, directions and thresholds when the same restrictions are applied
on both sides. In particular for $Q=e^{\eta n}+N^w$ choose $h=e^{\eta n}$
and replace the two masses by $T_tN^w$ and $Z_t^w$. For the unrestricted count the difference tends to zero
also in $L^1$ for fixed $t$, since $T_tN_n\le4^n$ and each
one-sided determinant-free factor is at most
$\sqrt k(2\sigma)^{1-k}$ by integrating one active density
over the tie, bounding all others by their maxima and using $\mathcal A_k$. The estimate compares the integral with
a conditional average over perturbed games. Comparing that average
to the original count is a separate question.
\section{Uniform separation with only a second moment}
\label{sec:spread}

Suppose the entries are independent with laws chosen deterministically
from a family of centered, variance-one distributions with uniformly
integrable squares and atomless weak closure. Choices may vary by entry.
Examples are an atomless standardized $X$, its standardized conditional
laws given $|X|\le\sqrt n$ for large $n$, and all their transforms
$Y\mapsto tY+\sqrt{1-t^2}G$ for $0\le t\le1$ with independent standard
normal $G$. Indeed resampling on the discarded event and then
standardizing gives convergence in $L^2$ to $X$. Passing to a subsequence
in the cutoff and in $t$ proves both required properties.
Fix a withheld row $i$ of one matrix $A$.
For a label $a=(I,J)$ with $|I|=|J|=k\ge\delta n$, write
$I_0=I\setminus\{i\}$ and
\[
 V_a=\{v:\operatorname{supp}v\subseteq J,\quad
         A_{I_0}v=z{\bf1}\text{ for some }z\}.
\]
Use the same symbol for an orthonormal frame for this space.
It has dimension one or two almost surely for large $n$, by the
row-difference rank test. Nonzero polynomials in independent atomless
inputs vanish with probability zero by induction on the variables.

\begin{lemma}[Spread and bounded ties]\label{lem:spread}
Fix $\delta,\eta,L>0$. There are $d,r>0$ and $C_0<\infty$,
independent of $n$ and the row choices, with the following properties
on a set of revealed matrices of probability at least $1-e^{-Ln}$
for all sufficiently large $n$.
Every unit $v\in V_a$ has $|z|\le C_0$ and
$\|v_{D^c}\|\ge r$ for every $|D|\le dn$.
For a fixed frame $V$ from any one good realization, all but at most
$e^{\eta n/3}$ large labels of any second good realization
have frames $W$ satisfying
\begin{equation}\label{eq:spread}
 \|(Vx+Wy)_{D^c}\|\ge r(\|x\|^2+\|y\|^2)^{1/2}
 \qquad(x,y\text{ arbitrary},\quad |D|\le dn).
\end{equation}
The realizations may coincide.
\end{lemma}

\begin{proof}
Take $h=\lceil bn\rceil$ for a small $0<b<\delta/10$.
By the second moment bound, a row has norm above $C\sqrt n$ with
probability at most $C^{-2}$. The chance that more than $h/100$
revealed rows have this property is at most $2^n C^{-2h/100}$.
Increase $C$ so this is below $e^{-(L+2)n}$. Call the remaining rows
short. We keep the exact constraints on every row. Short rows are
used only for the following deterministic implication.

For a vector $w$ and any $0<\xi<1$, round each coordinate independently
to one of the two neighboring points of the lattice of spacing
$\xi/\sqrt n$, preserving its mean. For the matrix $B$ of short rows
the expected squared error after applying $B$ is at most
$\xi^2\|B\|_{\rm F}^2/n\le C^2\xi^2 n$. Some rounding $\widehat w$
therefore satisfies
\[
 \|w-\widehat w\|\le\xi,\qquad
 \|B(w-\widehat w)\|\le C\xi\sqrt n.
\]
If $\|w\|\le 3$ and $\|w_{S^c}\|\le\xi$, the possible rounded vectors
number at most
\begin{equation}\label{eq:gridcount}
 e^{C_1n}\xi^{-|S|},
\end{equation}
with $C_1$ absolute. Indeed intersect the grid with balls of radii
$4,2\xi$ on the two blocks. Disjoint lattice cubes and the volume
bound $(C'/\sqrt j)^j$ for a unit $j$-ball give the claim since
$(n/j)^{j/2}\le e^{O(n)}$. Empty blocks cost one.
If $v$ is a unit vector with equal scores on a set $R$ of at least
$h$ revealed rows, its common score belongs to $[-C\sqrt n,C\sqrt n]$
using just one short row. Round that score to a grid of step $\xi$,
at polynomial cost for fixed $\xi$. After rounding $v$, on all but
at most $h/20$ rows of $R$ the rounded scores lie within $K\xi$
of the rounded common score, where $K$ depends only on $C,b$.
Indeed at most $h/100$ rows are long and the squared error controls
the remaining exceptions. The conclusion also holds if $v=v_0+w$
and we round $w$ while approximating $v_0$ to within $\xi/\sqrt n$
in norm, increasing $K$ if needed.

For deterministic $a$ with $1/2\le\|a\|\le2$, the supremum $q(\xi)$
of the probability that a fresh row dotted with $a$ lies within
$K\xi$ of any specified real number tends to zero as $\xi\downarrow0$.
For a contradiction pass to a sequence. If a coefficient stays
bounded away from zero, condition on the others and use the uniform
decay of interval masses as their lengths go to zero. Indeed tightness
would force centers of intervals carrying nonvanishing mass to stay
bounded, giving an atom in a subsequential weak limit.
Otherwise Lindeberg's theorem applies after
normalization, since the squares of the row laws are uniformly
integrable. The normal limit has continuous distribution function.
Further, whenever $\|a_{D^c}\|\ge r_0>0$ for every $|D|\le d_0 n$
with fixed $d_0>0$, the same probability is at most
$C_2\xi$ for each fixed $\xi$ and all sufficiently large $n$,
where $C_2$ depends on $K,r_0$. Condition on the coordinates
with the largest $\lfloor d_0n\rfloor$ coefficients. The remaining
coefficients are $O(n^{-1/2})$ with total squared norm at least
$r_0^2$, so the same normal approximation is uniform by subsequences.
All probabilities here are for unconditioned rows.

We apply these bounds in stages. The union over all choices of
labels, coordinate subsets, row subsets and exceptional rows costs
at most $e^{C_3n}$ for an absolute constant, enlarged to absorb
\eqref{eq:gridcount}'s exponential factor. Additional fixed-mesh
polynomials are $e^{o(n)}$. At a specified grid point and specified
score, the probabilities on distinct rows multiply. The short-row
event is never imposed as a probabilistic conditioning.
\begin{enumerate}
\item First exclude $\|v_{S^c}\|\le\xi_0$ for any unit $v\in V_a$
and $|S|\le d_0n$. The probability apart from the long-row exception
is at most
\[
 e^{C_3n+o(n)} \xi_0^{-d_0 n} q(\xi_0)^{\delta n/2}.
\]
Choose $\xi_0<1/4$ sufficiently small, then $d_0>0$ sufficiently
small, to make this less than $e^{-(L+2)n}$.
\item Now take $|S|=k-\lfloor h/2\rfloor$, $S\subseteq J$,
and a fixed finer $\xi<\xi_0/4$. A violation gives a rounded
vector retaining norm at least $\xi_0/2$ off every set of size
$d_0 n$ or less. The bound per size is at most
\[
 e^{C_3n+o(n)}\xi^{-|S|}(C_2\xi)^{k-1-h/20}.
\]
The exponent of $\xi$ is at least $h/3$ for large $n$, so we can
choose $\xi$ to obtain the same failure bound after summing over
sizes. Thus every subset of $J$ of size at least $\lfloor h/2\rfloor$
carries norm greater than $\xi$.
\item For $|z|>C_0$, use any fixed mesh less than $1/4$, now on
all coordinates. If $C_0$ is large enough, every tested row would
have a dot product larger than $C_0/2$ in modulus. Its probability is
at most $16/C_0^2$ by Chebyshev. There are at least $\delta n/2$
tested rows, so increasing $C_0$ gives the same failure exponent.
\end{enumerate}

For the near-neighbor estimate in a single realization, let $v\in V_a$
and $v'\in V_{a'}$ be unit vectors with
$\|(v'-v)_{D^c}\|\le\zeta$ for some $|D|\le dn$. Choose
$d<\min(b/8,d_0/4)$ and $\zeta<\min(\xi,\xi_0/8)$.
A difference of at least $h$ columns in either direction is
impossible by the second stage. Suppose $R$ consists of $h$ rows
of $I'_0\setminus I_0$. Condition only on $A_{I_0}$, using the first
stage property for $V_a$. Approximate $v$ by a $\zeta/\sqrt n$-net
of its unit sphere, of polynomial size. Round $w=v'-v$ at mesh
$\zeta/\sqrt n$ using \eqref{eq:gridcount} with $S=D$.
The candidate sum of the two approximations has norm in $[1/2,2]$
and retains norm at least $\xi_0/2$ off any set of size $d_0n/2$,
since the union of that set with $D$ has size below $d_0n$ and the
rounded correction off $D$ has norm at most $2\zeta$.
The fresh rows $R$ are independent of the net. The probability bound
after summing is therefore
\[
 e^{C_3n+o(n)}\zeta^{-dn}(C_2\zeta)^{h-h/20},
\]
which is less than $e^{-(L+2)n}$ for sufficiently small $\zeta$.
The reversed difference follows by exchanging labels. Hence the
number of neighbors of any label is at most
$2(\sum_{j\le2h}\binom nj)^2$.

Finally normalize a violation of \eqref{eq:spread} by
$\|x\|^2+\|y\|^2=1$. The first stage forces $\|y\|$ bounded below
when $r$ is sufficiently small. Accordingly a unit vector of $W$
is within $\zeta/4$ off $D$ of a vector in a fixed bounded ball in
$V$. Use a $\zeta/4$-net of that ball. For each net point and each
$D$ the assigned labels are mutual neighbors within the second
realization, by the triangle inequality. Choose $b$ initially so
small that the neighbor bound times $\sum_{j\le dn}\binom nj$
has exponential rate strictly less than $\eta/3$ for $d\le b/8$.
The fixed net size has zero rate. This proves the claim.
\end{proof}

In particular the endpoints of the half-lines and the norms of the
sector vertices in the projected row tests are bounded by $C_0$.
For a sector the vertex norm is the supremum of the absolute common
score over unit vectors in its two-dimensional space. No upper
spectral estimate on the full matrix was used.

\begin{corollary}[Independent coordinate masks]\label{cor:maskspread}
Let $T=V$ or $T=[V\ W]$ satisfy the corresponding conclusion of
Lemma~\ref{lem:spread}. Independently retain each coordinate with
probability $p>0$, obtaining $J'$. There are $c,d',r'>0$, depending
only on $p,d,r$, such that except with probability $e^{-cn}$,
\[
 \|(Tx)_{J'\setminus D}\|\ge r'\|x\|
 \qquad\text{for all }x,\quad |D|\le d'n .
\]
In this assertion $T$ is fixed before the mask is drawn. The statement
does not assert simultaneous success on exponentially many frames.
\end{corollary}
\begin{proof}
Delete first the rows of $T$ with norm larger than $C/\sqrt n$.
As $\|T\|_{\rm F}^2\le4$, for large fixed $C$ there are at most
$dn$ of these. On the remaining rows the Gram matrix dominates
$r^2 I$. After masking, its expectation dominates $pr^2 I$.
Each entry is a sum of independent terms of absolute value at most
$C^2/n$. Hoeffding's inequality and the fixed dimension at most
four show that the masked Gram matrix dominates $pr^2 I/2$
with exponentially high probability. Further removal of any $d'n$
rows costs at most $C^2d'$ in operator norm. Take $d'$ small enough
and $r'=r\sqrt p/2$, then restore any initially deleted rows that
the mask retained and $D$ did not delete.
\end{proof}
\section{Reaching many displaced targets on a small mask}
\label{sec:crossing}

One independent group of bounded coordinates will absorb shifts
of order $\sqrt u$ at a cost of at most $u/4$ in log mass. The
remaining coordinates will only need to handle shifts of order
$\log u$. The first step needs neither a density nor analyticity.

\begin{lemma}[Maximum on a separated family]\label{lem:width}
Let $Y_j$ be independent copies of a centered variable of positive
variance with $|Y_j|\le R$. Let $v_1,\ldots,v_m$ in $\mathbb R^n$
have norms at most one, with
\[
 \|(v_i-v_k)_{D^c}\|\ge r_0
 \quad(i\ne k,\ |D|\le d_0 n).
\]
For constants $a,c>0$ depending only on $r_0,d_0$ and the input law,
if $m$ is sufficiently large and $\log m\le an$, then
\[
 \Pr\left\{\max_i v_i\cdot Y\le c\sqrt{\log m}\right\}
 \le 2e^{-c\sqrt{\log m}}.
\]
\end{lemma}

\begin{proof}
Choose independent fair signs $\varepsilon_j$ coupled coordinatewise
by $\mathbb E[\varepsilon_j\mid Y_j]=Y_j/R$. Then
$\mathbb E[Y_j\mid\varepsilon_j]=\varepsilon_j\mathbb E Y_j^2/R$.
By convexity the expected maximum for $Y$ is at least
$\mathbb E Y_j^2/R$ times that for the signs.

Clip every coefficient at $\pm A/\sqrt n$, with $2/A^2<d_0$, and
denote the new vectors by $w_i$. This can only decrease the expected
sign maximum. Indeed, conditioning on the other signs, twice the
conditional mean is $\max_{i,k}(b_i+b_k+|z_i-z_k|)$ for offsets
$b_i$ and coefficients $z_i$ in this coordinate. Clipping contracts
all the differences. Each pair of vectors was altered on at most
$2n/A^2$ coordinates in total, so $\|w_i-w_k\|\ge r_0$.

For independent standard Gaussian coordinates $G$,
$\mathbb E\max_i w_i\cdot G\ge c_0\sqrt{\log m}$ with $c_0>0$.
Here is the comparison. For $\lambda>0$ put
$F_\lambda(z)=\lambda^{-1}\log\sum_{i=1}^m e^{\lambda z_i}$.
Interpolate between independent centered Gaussian vectors $Z_0,Z_1$
using $\sqrt{1-t}Z_0+\sqrt t Z_1$, where $Z_0$ has independent
coordinates of variance $r_0^2/2$ and $Z_{1,i}=w_i\cdot G$.
By Gaussian integration by parts the derivative of the expected
$F_\lambda$ is
\[
 \frac{\lambda}{4}\mathbb E\sum_{i,k}\pi_i\pi_k
 \big\{\mathbb E(Z_{1,i}-Z_{1,k})^2-
               \mathbb E(Z_{0,i}-Z_{0,k})^2\big\}\ge0,
\]
with $\pi_i$ the normalized exponential weights at the interpolated
vector. Let $\lambda\to\infty$. The independent maximum exceeds
$(r_0/2)\sqrt{\log m}$ with probability tending to one by the
normal tail bound, and its negative part has bounded expectation.

Now substitute signs for Gaussian inputs one coordinate at a time
in $F_\lambda((w_i\cdot G)_i)$. A third derivative in one coordinate
is $\lambda^2$ times the third centered moment of its coefficients
under the weights $\pi_i$, hence is bounded in absolute value by
$8\lambda^2 A^3/n^{3/2}$. Taylor expansion through order two and
matching moments give total error at most $C\lambda^2 A^3/\sqrt n$.
The maximum differs from $F_\lambda$ by at most $(\log m)/\lambda$.
Choose $\lambda=K\sqrt{\log m}$ with $K$ sufficiently large, and
then $a$ sufficiently small. This proves that the mean of
$H=\max_i v_i\cdot Y$ is at least $c_1\sqrt{\log m}$.

For a lower tail let $H_j$ be the minimum of the same maximum
when just coordinate $j$ varies in $[-R,R]$. At any maximizer $i$
for $H$ we have $0\le H-H_j\le2R|v_{ij}|$, so
$\sum_j(H-H_j)^2\le4R^2$. The product variance bound gives, for
$0<\theta\le1$,
\[
 \operatorname{Var}(e^{-\theta H/2})
 \le \sum_j\mathbb E(e^{-\theta H/2}-e^{-\theta H_j/2})^2
 \le C_R\theta^2\mathbb E e^{-\theta H}.
\]
For the first inequality, expand the centered variable in successive
martingale differences. The term using $H_j$ has zero difference
when exposing coordinate $j$, and conditional expectation differences
are orthogonal projections in $L^2$. The second inequality uses
$H-H_j\le2R$. Thus
$L(\theta)=\log\mathbb E e^{-\theta(H-\mathbb E H)}$ obeys
$L(\theta)\le 2L(\theta/2)+2C_R\theta^2$ for small $\theta$.
Iteration using $L'(0)=0$ gives $L(\theta)\le4C_R\theta^2$.
Fix a small $\theta>0$ and apply Markov's inequality, decreasing
$c$ as necessary.
\end{proof}

\begin{lemma}[Weighted crossings]\label{lem:crossing}
Use a finite measure $\mu$ on labels with attached frames $V$ and
unit directions $y$ in those frames. Suppose $\mu$ has mass at
most $M_*$, where $M_*\ge e^{\eta n}$, each frame has the single
spread bound, and for each frame the mass of partners violating
\eqref{eq:spread} is at most $2e^{\eta n/3}$.
Independently retain each coordinate with a fixed probability
$q>0$, obtaining a mask $J$. After seeing $J$ and any additional
data, choose a submeasure $\mu_0\le\mu$, a target $b$ for each
of its elements, and $\lambda\in[1/4,2]$. Then draw $Y$ as in
Lemma~\ref{lem:width}, independently of all these choices.
There are constants $c_2,\tau>0$ such that, for $u$ large with
$u\le\tau n$, except on an event of joint probability
$O_K(u^{-K})$ for every fixed $K$, the following implication holds.
If $\mu_0$ has mass at least $M_*/2$ and $|b|\le c_2\sqrt u$
throughout this submeasure, then
\[
 \mu_0\{|\lambda y_J\cdot Y_J-b|\le\log u\}
     \ge M_*e^{-u/4}.
\]
The additional data and the submeasure may depend on the mask.
The original $\mu$ must be fixed before drawing it.
\end{lemma}

\begin{proof}
When the hypotheses of the implication hold, draw
$m=\lceil e^{u/8}\rceil$ independent elements from the normalized
$\mu_0$, before drawing $Y$. Otherwise the argument has no failure
event. The chance that some pair fails the original separation is
at most $C m^2 e^{-2\eta n/3}$. For originally separated pairs,
Corollary~\ref{cor:maskspread} ensures the same separation with some
smaller fixed constants after masking, except with probability
$e^{-c_3 n}$ per fixed pair. Although the sampling can depend on
$J$, its two-point law on the event of interest is dominated by
$4\mu\otimes\mu/M_*^2$. Integrating this bound before the union over
pairs shows that failure costs at most $4m^2 e^{-c_3 n}$ here.
Both errors are exponentially small in $n$ for sufficiently small
$\tau$.

Orient each sampled $y$ by the sign of its target (use $+1$ at
zero), set its coordinates off $J$ to zero, and call the result
$v_i$. The masked separation gives the assumptions of
Lemma~\ref{lem:width} for every choice of signs, since
\eqref{eq:spread} permits both signs. Decrease $\tau$ so that
$\log m\le an$. Each oriented target $|b_i|/\lambda$ is at most
$4c_2\sqrt u$, below $c\sqrt{\log m}$ for small $c_2$.
Except with probability $O(e^{-c_4\sqrt u})$, some partial sum
$\sum_{j\le k}v_{ij}Y_j$ therefore reaches its target. Include
the empty partial sum. At the first crossing choose the smallest
index crossing then. The overshoot is at most $R$. Given the
stopping time, selected index and history, the remaining sum uses
independent centered inputs and has coefficient norm at most one.
Hoeffding's inequality bounds the probability that its absolute
value exceeds $(\log u)/2-R$ by $O(e^{-c_5(\log u)^2})$. Hence
some sampled element meets the required final tolerance outside
the stated exceptions.

Finally, if the mass conclusion fails, then conditional on the
mask, the additional data and the full $Y$, the probability that
any sampled element meets the tolerance is at most
$2m e^{-u/4}$. The samples are conditionally independent of $Y$
given the pre-sampling data. For large $u$ the conditional chance
of missing all such elements in this case is at least $1/2$.
The preceding joint failure bounds thus prove the assertion.
\end{proof}
\section{A small-value estimate by interpolation on coordinate fibers}
\label{sec:fiber}

The analytic path here joins two independent inputs by their straight
segment. Its intermediate laws may differ from the original law.
To start the continuation we first infer small derivatives from a
set of small values. This uses only an upper bound on a one-dimensional
density. Its support need not contain an interval.

\begin{lemma}[Continuation from fibers]\label{lem:fiber}
Let $Y$ have independent coordinates, each distributed as a fixed
centered variable of positive variance, bounded density and compact
support. The dimension is at most $n$. Let $Y'$ be an independent
copy. Write $u\to\infty$, $u\le C n$, $m=\lfloor u^{1/4}\rfloor$
and $\log n\le u^{1/8}$. Suppose a real entire function $P$ on
these coordinates satisfies
\begin{align}
 \sup_{x\in\mathbb R^{\dim Y}}|\partial^\alpha P(x)|
   &\le n^{C(1+|\alpha|)}\qquad (|\alpha|\le 6m),\label{eq:fder}\\
 \sup_{\operatorname{dist}(s,[0,1])<a}
 \mathbb E|P((1-s)Y+sY')|^2&\le e^{o(m)},\qquad
 \mathbb E P(Y)\ge e^{-o(m)} .\label{eq:fstrip}
\end{align}
Here $a>0$ is fixed, $s$ may be complex and $P$ is real on real inputs.
For every fixed $K>0$,
$\Pr\{|P(Y)|\le e^{-u/2}\}\le u^{-K}$ eventually.
The conclusion is uniform for common bounds in these assumptions.
\end{lemma}

\begin{proof}
Put $p=u^{-K}$ and suppose the indicated set $E_0$ has probability
at least $p$. We construct nested subsets $E_j$ for $0\le j\le m$,
losing at most $p/(2m)$ in probability at each step, on which all
partial derivatives of order $j$ are bounded by $e^{-v_j}$. Start at
$v_0=u/2$. Write $L=4m$, $R$ for a fixed bound on $|Y_i|$, and $D$
for a bound on the coordinate densities. Choose
$h=n^{-C_1}e^{-v_j/L}$ with $C_1$ large in terms of \eqref{eq:fder}.
For each coordinate $i$ partition $[-R,R]$ into at most $C_R/h$
intervals of length at most $h$. Conditional on the other coordinates,
discard from $E_j$ those cells of its fiber of conditional mass less
than $p h/(2C_R mn)$. The cost after the union over coordinates is at
most $p/(2m)$. Use the original $E_j$ for all these tests.

At any remaining point $x$ and for each coordinate direction, that
cell of the fiber contains $L$ points of $E_j$ separated by at least
$c p h/(mnL)$. Indeed the Lebesgue measure in the cell is at least
$p h/(2DC_R mn)$ and one can successively remove intervals of twice
the required separation. For each $|\alpha|=j$ take the univariate
Taylor polynomial of degree $L-1$ of $\partial^\alpha P$ along this
coordinate about $x$. At the nodes it has modulus at most
$2e^{-v_j}$ by \eqref{eq:fder} and the choice of $h$. The derivative
at $x$ of each Lagrange basis polynomial has modulus at most
$L h^{-1}(C mnL/p)^{L}$ by the product rule. Consequently we may take
\[
 v_{j+1}=(1-1/L)v_j-C_2 L\log(C_2 mnL/p).
\]
The same surviving set works for every derivative. Since
$m^2\log(C_2 mnL/p)=o(u)$, all $v_j\ge u/4$ for large $u$.
Thus $E_m$ has probability at least $p/2$.

Set $H(s)=P((1-s)Y+sY')$. For $Y\in E_m$, all derivatives at zero
through order $m$ are bounded by
$e^{-u/4}(1+2Rn)^m\le e^{-u/5}$. By the submean inequality in disks
and integration of \eqref{eq:fstrip}, the supremum of $|H|$ in the
tube of radius $a/2$ about $[0,1]$ is at most $e^{\epsilon m}$
except on a set of probability at most $e^{-2\epsilon m+o(m)}$.
Fix $b<\min(a/16,1/8)$. Outside this exception the Taylor series
at zero, with Cauchy estimates on radius $4b$ for the tail, gives
$\sup_{|s|\le b}|H(s)|\le e^{-m/2}$ for small fixed $\epsilon$.
Apply the three-circles inequality with radii $b,2b,4b$ at successive
centers along the segment, stepping by at most $b$. Each step replaces
a log bound $-c m$ by $(-c+\epsilon)m/2$. There are at most
$1+1/b$ steps, so a sufficiently small fixed $\epsilon$ gives
$|P(Y')|\le e^{-c' m}$ for some $c'>0$.
Yet by \eqref{eq:fstrip} and Cauchy--Schwarz the independent event
$P(Y')\ge\mathbb E P(Y')/2$ has probability $e^{-o(m)}$ or greater.
Its intersection with $Y\in E_m$ cannot fit inside the exceptional
set. This contradiction proves the lemma.
\end{proof}

\subsection{Application to a row of projected tests}

Use a finite measure $\nu$ on the large good labels, allowing the
integration over the other rows. Let $V$ have one or two orthonormal
columns and satisfy the spread bound of Lemma~\ref{lem:spread}.
Assume for each $V$ the $\nu$-mass of $W$ violating
\eqref{eq:spread} is at most $e^{\eta n/3}$. Restrict each frame
to the same coordinate set $S$, with $|S^c|\le dn/4$. For a scale
$1/4\le t\le2$ write $D_V=tV_S$. For $B\ge 0$ let $w_V$ be a measurable test with values in $[0,1]$
supported in the projected ball of radius $B+5$. Write
$p_V=\int w_V(x)\,dx$. Set
\[
 g(Y)=e^{\eta n}+\int w_V(D_V^\top Y)\,d\nu(V),\qquad
 M=e^{\eta n}+\int p_V\,d\nu(V).
\]
All assertions concern the labels as indexed, even when several have
the same frame.

\begin{proposition}[Row bound for $\log n\le u^{1/8}$]\label{prop:fiberrow}
Suppose $Y$ on $S$ has the law of Lemma~\ref{lem:fiber}. For
$\log n\le u^{1/8}$, $u\le\tau n$ and $B^2\le u^{1/8}$,
\[
 \Pr\{g(Y)\le e^{-u}M\}=O_K(u^{-K})
\]
for every fixed $K>0$ and sufficiently small fixed $\tau>0$.
\end{proposition}

\begin{proof}
Here are the density estimates needed for this statement. In one
frame or a separated pair write $D$ for $D_V$ or $[D_V\ D_W]$,
of column dimension $l\le4$. All such matrices have operator
norm at most four. The norm of $Dz$ remains at least $c\|z\|$ after
removing any $dn/2$ rows. In particular for every real $z$, at least
$c n$ coordinates satisfy $|(Dz)_j|\ge c\|z\|/\sqrt n$.
For $\varphi$ the characteristic function of $Y_j$,
\begin{equation}\label{eq:fhigh}
 \int_{\|z\|\ge c_0\sqrt n}
    \prod_j |\varphi((Dz)_j)|\,dz\le C e^{-c_2 n}
\end{equation}
for every fixed $c_0>0$. To see this, extract two disjoint sets of
$l$ rows with absolute determinants at least $c n^{-l/2}$, by
Cauchy--Binet applied twice using the deletion bound. Each set
supplies an $L^2$ product of factors with norm at most $C n^{l/4}$
by change of variables and Plancherel. Among the remaining factors
linearly many are uniformly below one in modulus on this frequency
range, by absolute continuity and the Riemann--Lebesgue lemma.
Cauchy--Schwarz proves \eqref{eq:fhigh}. At $\|z\|\le c_0\sqrt n$
with $c_0$ small, the product is bounded by $e^{-c\|z\|^2}$ by
deleting the coordinates with $|(Dz)_j|$ above a small constant
and using the variance expansion on the others.

For a single frame the density of $D_V^\top Y$ at every point $x$
with $\|x\|\le C+u^{1/16}$ is at least
$ce^{-C'(1+\|x\|^2)}$. For detail, first keep just the rows of
$D_V$ of norm at most $C_3/\sqrt n$ with $C_3$ large. They still
satisfy the deletion bound with a smaller fixed fraction. The
remaining independent contribution lies in a fixed ball with
probability at least $1/2$ by its second moment. For the retained
sum $Z$, write $\Lambda(\lambda)=\log\mathbb E e^{\lambda\cdot Z}$.
On balls of radius $O(1+u^{1/16})$ its Hessian lies between
$cI$ and $CI$ because the individual tilt parameters are $o(1)$.
Thus $\nabla\Lambda(\lambda)=x$ has a solution with
$\|\lambda\|\le C'(1+\|x\|)$ by minimizing
$\Lambda(\lambda)-\lambda\cdot x$ on a sufficiently large such ball.
This includes enlarging the spatial range by the previous fixed ball.
At that tilt the centered sum has density at zero bounded below by
a positive constant. Indeed the tilted bounded densities have uniformly
bounded $L^2$ norms and converge to the original density in $L^1$
as the one-coordinate tilt vanishes. Thus \eqref{eq:fhigh} and
the low-frequency bound persist for the centered product. On compact
frequency sets its difference from the Gaussian characteristic
function with matching covariance tends uniformly to zero by Taylor
expansion and the $O(n^{-1/2})$ coefficient bound. Fourier inversion
proves the density claim at the tilted mean. Undoing the tilt costs
at most $e^{C(1+\|x\|^2)}$ by the bound on $\lambda$, proving the
stated lower bound after convolution. Integrating against the tests gives
$\mathbb E g/M\ge e^{-C(1+u^{1/8})}$.

Define $P$ by dividing $g$ by $M$ and
replacing each test by its inverse Fourier integral on
$\|z\|\le c_0\sqrt n$, retaining the baseline exactly.
Each transform is bounded by $p_V$, so $P$ is real entire and
satisfies \eqref{eq:fder}. Moreover
\begin{equation}\label{eq:fapprox}
 \mathbb E|P(Y)-g(Y)/M|^2\le C e^{-c_4 n}.
\end{equation}
For a separated pair use the joint density inversion against the
two tests. Restricting the inversion to the frequency
ball for either or both tests costs only
$C n^2 e^{-c_2n}p_V p_W$ by \eqref{eq:fhigh}. This computes all
four terms after expansion of the error product. For exceptional
pairs bound the second test pointwise by one or its approximation
by $C n p_W\le C'n^2$. The expected absolute first test and
its approximation are bounded by $C n^2 p_V$ by the single-frame
upper density bound and the frequency volume. The omitted cost
is therefore at most $C n^4 e^{\eta n/3}/M$ after normalization,
giving \eqref{eq:fapprox}.

Finally consider the expectation in \eqref{eq:fstrip}. In the
Fourier integral for a separated pair at a complex $s$ the random
phase has independent components from $Y,Y'$. For real frequencies
$x,y$ in their respective balls put $a_j=(D_Vx)_j$,
$b_j=(D_W y)_j$, $R^2=\|x\|^2+\|y\|^2$.
Conjugation of the second factor gives coefficients
\[
 (1-s)a_j-(1-\overline s)b_j,\qquad
 s a_j-\overline s b_j .
\]
For $s$ within distance $a$ of
$[0,1]$, the real coefficients have sum of squares at least
$\tfrac12\sum_j (a_j-b_j)^2$, also on every subset, and the
imaginary parts have total squared norm at most $C a^2 R^2$.
For a bounded centered real input with positive variance,
$|\varphi(v+iw)|\le\exp(-c v^2+C w^2)$ when both arguments are
small, by Taylor expansion of the log. Everywhere the bound
$e^{C w^2}$ follows from the exponential moment. For small fixed
$c_0$, the indices with $|a_j|+|b_j|$ larger than a sufficiently
small constant number at most $dn/2$, since their squared sum is
$O(R^2)$. The spread bound on the other indices and sufficiently
small $a$ give a product bound $e^{-cR^2}$. Thus the separated
terms contribute at most $C n^2$ after normalization. On exceptional
pairs the unrestricted bound costs $e^{C a^2 n}$ times a polynomial
before the exceptional factor $e^{\eta n/3}/M$, so decrease $a$
once more. The baseline is handled separately by the squared
triangle inequality. Consequently \eqref{eq:fstrip} follows from
$\log n\le u^{1/8}$, the marginal lower bound and \eqref{eq:fapprox}.
Lemma~\ref{lem:fiber} and Markov applied to \eqref{eq:fapprox}
prove the proposition for $\tau<c_4/4$.
\end{proof}
\section{Many coordinates and very small individual effects}
\label{sec:large}

We now prove the complementary estimate for $\log n>u^{1/8}$.
At this scale it is unnecessary to approximate the original row to
accuracy $e^{-u}$. We test a larger small-value event. Its scale leaves
room both for a smooth approximation and for comparison with Gaussian
coordinates. Large coefficients of individual tests require a separate
step even when no single coordinate has much influence on the sum.

\begin{proposition}[Row bound in all dimensions]\label{prop:all}
Use the assumptions and notation of Proposition~\ref{prop:fiberrow},
except for its restriction on $\log n$. For any fixed $C_0$ suppose
$B\le C_0\log u$. Then, for all large $u\le\tau n$,
\[
 \Pr\{g(Y)\le M e^{-u}\}\le C_K u^{-K}
\]
for every fixed $K$. All constants may depend on the common density,
spread, support and floor bounds.
\end{proposition}

\subsection{A Gaussian estimate with a growing second moment}

The following estimate allows the second moment to grow slowly. Let $v\to\infty$, $v=o(n)$, and let $F(G)\ge0$ have mean one,
where $F$ is a function on $\mathbb R^N$ for some $N$ and $G$ is a
standard Gaussian vector in $\mathbb R^N$; the constants below do not
depend on $N$. Suppose the rotation
kernel $\mathbb E F(G)F(G\cos s+G'\sin s)$, with $G'$ independent,
has a periodic holomorphic approximant on a fixed strip of width $a$
about the real line with modulus at most $e^A$, real-axis error at
most $e^{-cn}$, and $A=C(\log v)^2$. Then
\begin{equation}\label{eq:gausslow}
 \Pr\{F(G)\le e^{-v}\}\le C_K v^{-K}
\end{equation}
for every fixed $K$.

Here are details of the growth allowance. Write $Z(s)=F(G\cos s+G'\sin s)$.
For its degree-$n$ Fourier truncation $P$, stationarity and a contour
shift give, for a thinner fixed strip,
\[
 \sup_{s\in\mathbb R}\mathbb E|Z(s)-P(s)|^2\le e^{-c'n},
 \qquad \mathbb E\sup_{|\operatorname{Im}s|\le a'}|P(s)|^2\le C'e^A.
\]
Indeed the expected squared Fourier coefficients equal the Fourier
coefficients of the kernel, bounded by $e^{A-a|j|/2}+e^{-cn}$.
For the first estimate subtract the retained sum from the value at
zero, comparing both with the approximant. For the second sum the
coefficient norms with weights $e^{a'|j|}$, taking $2a'<\min(a/2,c)$.

For every fixed $J$, the event
\[
 Z(0)\ge 1/4,\qquad
 \frac{|\{s\in[0,2\pi]:Z(s)\le e^{-v}\}|}{2\pi}
     \ge \exp[-J(\log v)^2]
\]
has probability at most $e^{-c''\sqrt v}$ for large $v$.
Outside an exception of that size the strip supremum of $P$ is at
most $e^{\sqrt v}$ and the error is below $e^{-v}$ at zero and off a set
of at most half the indicated measure, by Markov.
Partition the period into fixed intervals of length $h<a'/8$. On one
of them $|P|\le e^{-b}$ initially for $b=v/2$ on a fraction
$q\ge\tfrac12 e^{-J(\log v)^2}$. Take
$m=\lfloor b/(C_J(\log v)^2)\rfloor$ nodes separated by $hq/(3m)$.
On that interval and the next, Lagrange interpolation and the Hermite remainder formula
bound $|P|$ by
\[
 m(6m/q)^m e^{-b}+ \tfrac87\, e^{\sqrt v}\bigl(2h/(a'-h)\bigr)^m .
\]
Here we used the Hermite remainder formula on the circle of radius $a'$
about the midpoint, and $2h/(a'-h)<2/7$.
For $C_J$ large and $b\ge v^{4/5}$ this is at most
$\exp[-b/(2C_J(\log v)^2)]$. Repeat a fixed number of times around the
circle. Every intermediate exponent exceeds $v^{4/5}$ eventually.
This contradicts the value at zero.

To pass from this circle statement to \eqref{eq:gausslow}, draw
$d=\lceil\exp[6A+6(K+1)\log v]\rceil$ independent Gaussian vectors
$H_j$. For uniform $x$ on $S^{d-1}$ put $Y(x)=F(\sum_j x_jH_j)$
and denote sphere averages by bars. The Hermite expansion of $F-1$
gives $|\operatorname{Cov}(Y(x),Y(y))|\le
 |x\cdot y|\operatorname{Var}(F)$, since degree $j\ge1$ contributes
its squared norm times $(x\cdot y)^j$. Hence
$\operatorname{Var}(\overline Y)\le2e^A/\sqrt d$ and
$\mathbb E\overline{Y^2}\le2e^A$.
Except with probability $O(v^{-K})$, $\overline Y\ge1/2$ and
$\overline{Y^2}\le 2e^A v^{K+1}$. Then at least
$e^{-A}v^{-K-1}/32$ of the sphere has $Y\ge1/4$.

If also the low fraction were at least $v^{-K}$, choose a random
orthonormal pair $(x,y)$. Given any $x$, the expected low fraction
on $x\cos s+y\sin s$ is at least $c v^{-K}/\sqrt d$ since the
uniform sphere's polar angle density is bounded by $C\sqrt d$,
whereas the circle gives a uniform angle on $[0,\pi]$. This density
bound follows by integrating $\sin^{d-2}s$ on an interval of length
$1/\sqrt d$ about $\pi/2$. The chance of at least half that fraction
is at least half the same lower bound. Including the requirement
$Y(x)\ge1/4$ costs at most another factor $32 e^A v^{K+1}$ in
the reciprocal probability. Thus the conditional chance of the
preceding circle event is at least $e^{-C_K'(\log v)^2}$ for some
fixed choice of $J$. Unconditionally this circle has the law of $Z$.
The exponential bound on the circle event and averaging the low
fraction prove \eqref{eq:gausslow}.

\subsection{From bounded inputs to a Gaussian remainder}

\begin{proof}[Proof of Proposition~\ref{prop:all}]
For $\log n\le u^{1/8}$ use Proposition~\ref{prop:fiberrow}.
Otherwise put $v=u^{1/16}$, so $\log n>v^2$.
Write $L=g/M$ and $d\pi(V)=p_V\,d\nu(V)/M$, a subprobability.
Ignore tests with zero Lebesgue integral, which vanish almost surely
by the one-frame estimate. We keep the constant baseline in every
sum below. Use
\[
 h=e^{-10v},\qquad a_0=e^{-200v},\qquad \theta=e^{-2000v}.
\]
Replace $w_V$ by $w_V^h$, its convolution with a centered Gaussian
of standard deviation $h$ in its own dimension. The normalized sum
$L_h$ satisfies
\[
 \mathbb E|L_h-L|^2\le C h+C e^{-c n}.
\]
For separated pairs the joint density inverted on frequencies of
norm at most $c_0\sqrt n$ has bounded first derivatives, by the
low-frequency bound in Section~\ref{sec:fiber}. The discarded part
has supremum $O(e^{-cn})$ by \eqref{eq:fhigh}. Translating either
test by an independent Gaussian vector therefore changes the joint
expectation by at most $C(h+e^{-cn})p_Vp_W$. Expand the square.
For nonseparated pairs use one test bounded by one and the other
of expectation at most $C p_V$, and the neighbor bound.

Let $d_{Vj}$ be the norm of row $j$ of $D_V$, so that
$\sum_j d_{Vj}^2\le8$. Keep the common set
\[
 J=\{j:\int d_{Vj}^2\,d\pi(V)>\theta\},
 \qquad |J|\le 8/\theta .
\]
For each test separately, average over fresh independent bounded
inputs on $S_V=\{j\notin J:d_{Vj}>a_0\}$ in place of those coordinates.
Denote the resulting normalized sum by $L'_h$. These averages are
taken inside the integral. In particular $|S_V|\le 8/a_0^2$ and
$|J|+2\sup|S_V|=o(n)$. We claim
\begin{equation}\label{eq:spikedelete}
 \mathbb E|L_h-L'_h|^2\le C h^{-3}a_0^{-2}\sqrt\theta .
\end{equation}
Let $\Delta_V$ be the difference of the test and its average.
It has mean zero conditional on the coordinates off $S_V$ and
$\mathbb E|\Delta_V|\le C p_V$ by the single-frame density bound.
In $\mathbb E\Delta_V\Delta_W$, subtract from $\Delta_W$ its value
when all inputs on $S_V$ are set to zero. The change in $\Delta_W$
is at most $C p_W h^{-3}\sum_{j\in S_V}d_{Wj}$ by boundedness of the
inputs and the Gaussian derivative bound. Integrating first in $W$
gives \eqref{eq:spikedelete}, by Cauchy--Schwarz on $\pi$ and the
definition of $J$. This step removes large individual coefficients
that a bound on the average leverage alone would miss.

Replace the coordinates outside $J$ in $L'_h$ by independent centered normals with the variance of $Y_1$,
obtaining $L''_h$. For a smooth cutoff $\psi$ equal to one below
$3e^{-2v}$ and zero above $4e^{-2v}$, with derivatives of orders
$k=1,2,3$ bounded by $C e^{2kv}$ and $0\le\psi\le1$, we have
\[
 |\mathbb E\psi(L'_h)-\mathbb E\psi(L''_h)|
 \le C e^{6v} h^{-9} a_0 .
\]
Indeed with $b_{Vj}=d_{Vj}{\bf1}_{j\notin J\cup S_V}$,
each $k$th entry derivative of $L'_h$ outside $J$ is at most
$C h^{-2-k}\int b_{Vj}^k\,d\pi$. The chain rule and H\"older
bound the third derivative of the composition by
$C e^{6v}h^{-9}\int b_{Vj}^3\,d\pi$, uniformly in the input.
The sum over $j$ uses $\sum_j b_{Vj}^3\le8a_0$.
Taylor expansion through order two cancels the first two moments,
and both input laws have bounded third absolute moment. Together
with the two square-error estimates this gives
\[
 \Pr\{L\le e^{-u}\}\le \Pr\{L''_h\le4e^{-2v}\}+C e^{-c v}.
\]

Condition on the bounded inputs on $J$. Regard each fresh input
average on $S_V$ as part of the measure on tests. Drop terms where
the total projected shift from $J$ and $S_V$ exceeds $C'\log v$ in
norm. With probability $1-O_K(v^{-K})$ the retained reference mass
including the floor is at least $M/2$, by subgaussianity of the
bounded centered sums, Fubini and Markov. For each fixed such conditioning,
write $L_0$ for the retained normalized function of the remaining
Gaussian coordinates, so $L''_h\ge L_0$. Every one-frame covariance
is bounded above and bounded away from zero, by deletion of
$J\cup S_V$. Including the small mollifier variance, the density
on the test ball is at least $e^{-C(\log v)^2}$, as
$B\le16 C_0\log v$. Thus $m_0=\mathbb E_G L_0\ge
e^{-C(\log v)^2}$.

For a separated pair of frames the joint covariance on a Gaussian
rotation through angle $s$ has off-diagonal block $\cos s$ times
the cross Gram matrix of the remaining coefficients times $\operatorname{Var}(Y_1)$, extended by
zeros on each deleted set. For every real $s$ it is uniformly
positive definite. Indeed restrict the quadratic form to the
common remaining coordinates and use the two signs of
\eqref{eq:spread}, then add positive semidefinite contributions.
This persists for the real part of the inverse on a sufficiently
narrow complex strip by a uniform perturbation bound. The conditional
means are fixed real shifts. The Gaussian density there has bounded
modulus uniformly in the spatial point, with the determinant root
continued from positive values. Integrating the two tests gives
an analytic bound $C p_V p_W$. Single terms against the floor are
constant. Nonseparated pairs on the real line cost $O(e^{-c n})$
after normalization, by the same neighbor estimate as above.
For $L_0/m_0$ this gives the hypotheses of \eqref{eq:gausslow}
with $A=C(\log v)^2$. Since $4e^{-2v}/m_0\le e^{-v}$ eventually,
the conclusion follows by taking arbitrarily high powers of $v$.
\end{proof}
\section{How a single row affects the logarithm}\label{sec:rows}

Fix $\eta>0$. Recall the admissible marks of Section~\ref{sec:result}.
For a label $(I,J)$ the weight is in $[0,1]$ and may use the strategies,
the ties and the individual unused scores in unit-direction units.
When one unused score varies below its tie, either the weight is
identically zero or the ratio between any two values lies in
$[e^{-C_*},e^{C_*}]$. This includes hard cuts on supports, ties and
directions. Put $Q=e^{\eta n}+N^w$, where $N^w$ is the weighted exact
count. Let $X$ be the common standardized payoff entry.
We also allow $X_n=X^{[n]}$, the law of $X$ conditioned on
$|X|\le\sqrt n$ and then centered and divided by its conditional
standard deviation $s_n$. This is a technical device for the
summable lower-tail estimate. Otherwise $X_n=X$ and $s_n=1$.
In either case $s_n\to1$.
\subsection{Reference measure for a withheld row}

Expose all but one row of an operator. Allow an independent mixing
measure on the exposed data as in the telescoping argument below.
Call a support large if $k\ge\delta n$, choosing $\delta$ so the
other labels number at most $e^{\eta n/8}$. Use Lemma~\ref{lem:spread}
with $L=14$. Assume for now that the conditional mixing mass of bad
data is at most $e^{-7n}$. Let $g(x)$ be the mixed value of $Q$ at
row $x$. There is a contribution bounded pointwise by
$e^{\eta n/8}+4^n e^{-7n}$ from small labels and bad data.
The other terms are integrals of one- and two-dimensional tests
$w_V(V^\top x)$ against the label counting measure times the mixing
measure, denoted by $\nu$. In particular $\nu$ has total mass at most
$4^n$ and the exceptional neighbor estimate in Section~\ref{sec:fiber}
holds by first fixing the other realization.

For clarity, fix the support and the exposed data. The opposite
matrix fixes one player's unit direction and the requirements on
its own scores. If the withheld action is inactive, the relevant
opponent direction is a fixed unit vector $y$ on its support.
The test is a half-line $x\cdot y<T$, with bounded $T$, weighted
within fixed factors of its value $p_V$ at $T-1$. An impossible
test has $p_V=0$. If the action is active, the exposed indifference
equations leave a plane. Positivity and unused inequalities select
an arc of the circle, since they are homogeneous linear inequalities
after eliminating the common tie. Its length is at most $\pi/2$
by nonnegativity. For a unit vector $y$ of this arc, write
$y=V e(\theta)$ with $e(\theta)=(\cos\theta,\sin\theta)$.
There is a bounded vertex $b$ in the plane, representing the linear
functional giving the common score on the exposed active rows.
The withheld equality is precisely
\[
 V^\top x=b+r e^\perp(\theta),\qquad r\in\mathbb R .
\]
The Jacobian is $|r|$. Outside null sets the label's weight is a
function $a(\theta)$ alone since all scores and directions are
determined by that angle and the exposed data. Put
$p_V=\int a(\theta)\,d\theta$. Any additional hard direction
restriction is included in this angular weight. In both cases we
write
\[
 M_*=e^{\eta n}+\int p_V\,d\nu(V).
\]
For half-lines and sectors $p_V$ is a weight, not the Lebesgue integral of the test, which is infinite.
The tests built in the proof of \eqref{eq:mainprob} have finite Lebesgue integrals, and there $p_V$
again denotes that integral, as in Sections~\ref{sec:fiber} and~\ref{sec:large}.
For a fresh standard Gaussian row $G$, integration on a bounded
interval or annulus and a Gaussian tail bound give
$cM_*\le\mathbb E_G g(G)\le CM_*$. All estimates are relative to
these reference masses, including for arbitrarily short arcs.
An absolute error per label would be inadequate.

\subsection{The bounded part of an arbitrary density}

Choose a bounded measurable region where the density of $X$ is bounded, of
probability $p$ as close to one as needed, by truncating both the
argument and the density. The law conditioned on this region has
positive variance. Let $Y$ be that bounded variable recentered.
Its density is bounded. For a row $R$ of iid copies of $X_n$ use
independent choices of this component in each coordinate.
For the conditional law the region is eventually entirely retained
and its mass is at least $p$. Thin that component back to mass
exactly $p$ if necessary, putting the excess in the residual law.
With $S$ the set of selected coordinates, write
\begin{equation}\label{eq:split}
 R=U+\beta_n{\bf1}_S Y,\qquad \beta_n=1/s_n.
\end{equation}
Here the coordinates of the vector $Y$ are iid and independent of
$(S,U)$. On $S$ put the conditional component mean, in the current
units, into $U$. Elsewhere put the residual draw itself into $U$.
Unconditionally the $U_j$ are independent and centered, with uniformly
integrable squares, as also follows from conditional Jensen. One
must include the component mean in this shift.
Choose $1-p$ so small that
$\Pr\{|S^c|>dn/8\}\le 2^n(1-p)^{dn/8}\le e^{-12n}$.
Thus one mask works for every good label and separated pair.
The exceptional mask costs a negligible amount even against $16^n$.

Write $R_t=tR+\sqrt{1-t^2}G$, $1/2\le t\le1$, and use
$U_t=tU+\sqrt{1-t^2}G$. Condition on the mask and shifts, leaving
the bounded variables free. The scale $t\beta_n$ eventually belongs to
$[1/4,2]$. In a squared difference of $g(R_t)$ and $g(R)$ we use the same
$R$ throughout, with a single $G$ shared by the two factors of
$g(R_t)^2$. A square of a conditional noise average instead uses
independent fresh Gaussians given $R$.

\begin{lemma}[Row continuity in mean]\label{lem:continuity}
Uniformly on the good conditioning data,
\[
 \mathbb E g(R_t)\le C M_*,\qquad
 \lim_{t\uparrow1}\limsup_{n\to\infty}
     \frac{\mathbb E|g(R_t)-g(R)|}{M_*}=0 .
\]
In particular the same second statement holds with $g(R_t)$ replaced
by its conditional average over the fresh noise.
\end{lemma}
\begin{proof}
For one good frame the centered bounded-component projection has
a density bounded by $C e^{-c\|z\|^2}$. To verify the tail as well
as the bound, partition the retained coordinates into two groups,
each with a fixed lower Gram bound that persists under deletion of
a small fixed fraction of coordinates. Indeed first use rows of
the frame of norm at most $C'/\sqrt n$ for a large $C'$. They
retain a lower Gram bound by spread. A fair independent split of
these rows divides each Gram entry within $o(1)$ of its half in
probability, by the variance bound $O(1/n)$. Some split thus
works. Deleting $d'n$ rows changes the Gram norm on these small
rows by at most $d'(C')^2$. Add all other coordinates to either
group. Each partial sum has bounded density by the proof of
\eqref{eq:fhigh}, and subgaussian tails by bounded centered inputs.
In the convolution at $z$ one of the two vectors has norm at least
$\|z\|/2$. This proves the assertion.

For a given shift $a=V^\top U_t$, the conditional expectation of
a sector is at most $C p_V(1+\|a\|)$ by integration of
$|r|e^{-c\|b+r e^\perp-a\|^2}$ on each line. A half-line costs at
most $C p_V$. The projected shifts have uniformly bounded second
moments before conditioning. Consequently the part of each test
outside $\|V^\top R_t\|\le D$ costs $o_D(1)p_V$ in mean on good masks,
uniformly. For $\|a\|>D/2$ use the preceding estimate and the second
moment. Otherwise the Gaussian envelope gives exponential decay in
$D^2$ times a linear factor. This proves the first assertion and
allows us to keep $D$ fixed for the second.

For two separated frames, after conditioning on the good mask and
both shifts, the joint projection of the common bounded row has the
density from \eqref{eq:fhigh} with both scales initially $\beta_n$.
Up to a uniform $O(e^{-cn})$ in supremum norm this density has
bounded first derivatives, by integrating the low-frequency bound
against the norm of the frequency. The effect of changing one or
both scales to $t\beta_n$ is ordinary dilation in at most four
coordinates. Translating by the corresponding shifts, the difference
between joint densities on the two fixed balls is bounded in mean
by $C_D(1-t+\sqrt{1-t^2}+e^{-cn})$. Indeed the change of an inverse
argument is at most $C[(1-t)(D+\|V^\top U\|)+
\sqrt{1-t^2}\|V^\top G\|]$ on that block. The projected moments
are bounded before conditioning. The tests on these balls have
integrals at most $C_D p_V,C_D p_W$. Expanding the squared difference
of the two truncated sums, the separated contribution divided by
$M_*^2$ is therefore $O_D(1-t+\sqrt{1-t^2}+e^{-cn})$. Other pairs
cost at most $C_D e^{\eta n/3}/M_*$ by bounding one test by one
and integrating the other. Small labels, bad data and bad masks
are negligible as above. Cauchy--Schwarz and then removal of the
fixed ball prove the second assertion.
\end{proof}

\section{Two-sided recovery for a finite second moment}\label{sec:recovery}

\subsection{The quadratic cost of arbitrary shifts}

We now apply Lemma~\ref{lem:crossing} to the mixed function $g$
of Section~\ref{sec:rows}. Form a measure $\mu$ on labeled directions.
A half-line contributes $p_V$ at its unit normal. A sector contributes
$a(\theta)\,d\theta$ at the direction $y=V e(\theta)$.
Include the mixing measure $\nu$ in both cases. Its total mass is
$M_*-e^{\eta n}$ and its frame marginal is at most $2\nu$, since $p_V\le\pi/2$ for every test.
Directions can be tagged even when they coincide.

\begin{lemma}[Logarithmic uniform integrability]\label{lem:neg}
Uniformly in the good conditioning data and $1/2\le t\le1$,
the variables
\[
 \log(g(R_t)/M_*),\qquad
 \log(\mathbb E_G g(R_t)/M_*)
\]
are uniformly integrable. If $\mathbb E|X|^{2q}<\infty$ for some
$q\ge1$, their absolute $q$th moments are bounded. For $X^{[n]}$ and
directions restricted on both sides by $\|y\|_\infty\le C/\sqrt n$,
all fixed log moments are bounded even if $X$ has no higher moment.
\end{lemma}

\begin{proof}
The positive parts follow from the mean bound of
Lemma~\ref{lem:continuity}. For the negative part define
\[
 D_t=\frac1{M_*}\int |y\cdot U_t|^2\,d\mu(y).
\]
These variables are uniformly integrable. Indeed the entries of $U_t$
are independent, centered and have uniformly integrable squares.
For a unit linear form, truncate at $K$ and recenter.
The discarded part has variance at most
$\sup\mathbb E[(U_t)_j^2{\bf1}_{|(U_t)_j|>K}]$.
The retained form has fourth moment bounded by $C_K$.
For an event of probability $p$ its squared contribution integrated
on the event is at most $\sqrt{C_K p}$. Average over the same fixed
measure and then send $p\to0$ and $K\to\infty$.
When $\mathbb E|X|^{2q}<\infty$, Jensen gives
$\mathbb E D_t^q\le C_q$. To see the required linear form bound,
subtract an independent copy by conditional Jensen and insert
independent random signs by symmetry. The conditional sign sum has
a Gaussian tail at the scale of the square root of the sum of its
squared coefficients, by $\cosh x\le e^{x^2/2}$. Apply Jensen with
weights $y_j^2$ to the resulting $q$th power.

For the last claim of the lemma, every tested direction is capped.
Under $X^{[n]}$ each summand $y_jU_j$ is bounded by a fixed constant
and the variance sum is bounded. Its centered sum has a common
exponential tail by Bernstein's inequality. This gives every fixed
moment of $D_t$ by Jensen, also after adding the fresh Gaussian term.

For each sufficiently large $u\le\tau n$ we prove
\begin{equation}\label{eq:mainprob}
 \Pr\{g(R_t)<M_*e^{-u}\}
 \le \Pr\{D_t>c_1 u\}+ C_K u^{-K}
\end{equation}
with $c_1,\tau>0$ fixed and every fixed $K$. If $e^{\eta n}\ge
M_* e^{-u/4}$ the left side is zero. Otherwise $\mu$ has mass
at least $3M_*/4$. Take an extra independent thinning of $S$ to a
set $J$ of probability $q_0$ per retained coordinate, for fixed
$q_0>0$ sufficiently small. Equivalently choose the categories
$J,S\setminus J,S^c$ independently by coordinate with probabilities
$pq_0,p(1-q_0),1-p$. The first set is an iid mask independent of
the tests before the shift cut. Its dependence on the shifts will
not be ignored. With probability $1-O(e^{-c n})$,
$|S^c|,|J|\le dn/8$. The remaining block $S\setminus J$ can then
be used in Proposition~\ref{prop:all}.

For a half-line take target $b_y=T-y\cdot U_t$, and for a sector take
$b_y=e(\theta)\cdot b-y\cdot U_t$ for its bounded vertex $b$.
If $D_t\le c_1 u$ with $c_1$ sufficiently small, at least $M_*/2$
of the mass satisfies $|b_y|\le c_2\sqrt u$, with the small constant
$c_2$ of Lemma~\ref{lem:crossing}. This follows by Markov in $\mu$,
since the endpoints are uniformly bounded. The cut is made after
the mask and shifts but before revealing $Y_J$. That lemma gives,
except with probability $O_K(u^{-K})$ in the joint draw,
at least $M_*e^{-u/4}$ of retained mass with
\[
 |t\beta_n y_J\cdot Y_J-b_y|\le \log u .
\]
This is an aggregate assertion. A probability estimate valid for a
single prescribed direction would not justify it.

Freeze the first block and put $z=V^\top(U_t+t\beta_n{\bf1}_J Y)$ for each
test. The remaining variable in its projection is
$t\beta_n V_{S\setminus J}^\top Y_{S\setminus J}$. For a retained half-line,
keep just $[T-2,T-1]$ in the original projection, with weight
$e^{-C_*}p_V$, and translate by the shift. For a retained sector
angle put $m=(z-b)\cdot e^\perp(\theta)$. Keep the signed radii
\[
 r=m+\operatorname{sgn}_+(m)\,s,\qquad 1\le s\le2,
\]
using the positive sign at zero. Reduce the weight to
$a(\theta)/|r|\le a(\theta)$. The polar Jacobian cancels the
denominator, so the Lebesgue integral of this test equals the retained
angular mass. The translated points $b+r e^\perp(\theta)-z$ have
norm at most $\log u+2$ by the crossing bound. Even an arbitrarily
large shift along the ray is harmless. This is the reason only a
single scalar target was used per direction.

The resulting tests are bounded by the original ones pointwise,
have mass including the floor at least $cM_* e^{-u/4}$, and lie in
the ball required by Proposition~\ref{prop:all}. That proposition
at $u/2$, conditionally on everything but the remaining bounded
variables, proves \eqref{eq:mainprob}. The choice of $\tau$ may
be decreased to meet all the bounds.

The positive floor and the bound on the number of labels give
$(-\log(g/M_*))_+\le C n$ deterministically. Integrate
\eqref{eq:mainprob} up to $\tau n$ and use monotonicity to $Cn$.
The remaining first moment is bounded by
$C n(\Pr\{D_t>c_1\tau n\}+C_K(\tau n)^{-K})=o(1)$ uniformly
by uniform integrability. The same integration for the $q$th
moment uses $\mathbb E D_t^q$ and $K>q$. For the conditional average,
apply Jensen to $(-\log x)_+$ and its positive excess above each
fixed threshold, or to its $q$th power. This proves the lemma.
\end{proof}

\subsection{From a single row to the whole game}

\begin{theorem}[Recovery without a count hypothesis]\label{thm:recover}
For every fixed absolutely continuous, centered, variance-one payoff
law and every allowed sequence of weights,
\[
 \lim_{t\uparrow1}\limsup_{n\to\infty}
 n^{-1}\mathbb E\left|\log(1+N^w)-\log(1+Z_t^w)\right|=0.
\]
Here $Z_t^w$ denotes the weighted determinant-free integral without
the baseline. In particular the full counts satisfy
$\lim_{t\uparrow1}\limsup_n\mathbb E|L_n-H_{n,t}|=0$.
The assertion also holds for $X^{[n]}$ from Section~\ref{sec:rows}.
\end{theorem}
\begin{proof}
Recall that $T_t$ averages the matrices at $t$ times the input plus
$\sqrt{1-t^2}$ times fresh independent standard Gaussian matrices.
Apply its row operators successively to $Q=e^{\eta n}+N^w$.
At one step condition on all original rows except the current row.
The previous noises induce the mixture in Section~\ref{sec:rows}.
Unconditionally the other rows are independent with the indicated
hybrid laws. Thus the conditional bad mass exceeds $e^{-7n}$ with
probability at most $e^{-7n}$ by Lemma~\ref{lem:spread} and Markov.
The log cost on such data is $O(n)$ by the floor.

On good data both $g(R)/M_*$ and $\mathbb E_Gg(R_t)/M_*$
have uniformly integrable logarithms by Lemma~\ref{lem:neg}.
Their mean absolute difference tends to zero in the required double
limit by Lemma~\ref{lem:continuity}. For each fixed $b>0$ the map
$x\mapsto\log\max(x,b)$ is $1/b$-Lipschitz. Apply it and then
send $b\downarrow0$ by the two uniform integrability bounds. This
controls the absolute log difference in both directions, including
spurious smoothed mass. Sum the $2n$ steps and divide by $n$. We get
\[
 \lim_{t\uparrow1}\limsup_n n^{-1}
 \mathbb E|\log Q-\log T_tQ|=0.
\]

At every fixed $t<1$, Theorem~\ref{thm:det} removes the two
tangent determinants simultaneously on all supports and directions.
Its proof uses uniform integrability of the squared entries. To recall
the exact identity, the active equations in a unit direction and tie
have Jacobian $\sqrt k$ times the absolute determinant between
the direction tangent space and the complement of the constant
vector. The area formula integrates the two score densities with
these Jacobians. Given the input, the fresh tangent noise is independent
of all recorded scores at the specified direction. Thus the estimate
is unaffected by the marks, and positivity bounds the absolute log
error by the sum of the two uniform determinant errors. The normalized
error tends to zero in probability and also in mean. Indeed the
exact convolution is at most $4^n$ before adding the floor and each
unmarked one-side integral is at most
$\sqrt k(2\sqrt{1-t^2})^{1-k}$. Consequently the normalized logs
with the floor are bounded at fixed $t$.
This gives the assertion with $e^{\eta n}$ on both sides.
Changing the baseline to one costs at most $\eta$ on each side in
normalized log. Let $\eta\downarrow0$ last. For the full count
$N_n\ge1$ and $\log(1+N_n)-\log N_n\le\log2$.
\end{proof}

\subsection{Concentration and an independent probability upgrade}

\begin{proposition}[Moments of the floored logarithm]\label{prop:mom}
For any admissible marks and $\eta>0$, put $Q=e^{\eta n}+N^w$.
The centered $n^{-1}\log Q$ tends to zero in $L^1$, also with
baseline one. If $\mathbb E|X|^{4p}<\infty$ for a positive integer
$p$, then
\[
 \mathbb E|\log Q-\mathbb E\log Q|^{2p}
       \le C_{p,\eta} n^p .
\]
This moment bound also holds under $X^{[n]}$ at all fixed orders
for directions capped by $C/\sqrt n$.
\end{proposition}
\begin{proof}
For fixed $\eta$ the centered $\log Q$ divided by $n$ tends to zero
in $L^1$. Reveal the rows in order. The conditional average of
$\log M_*$ has zero martingale increment at the current row because
it depends only on the others. Use the point-mass version of
Lemma~\ref{lem:neg}, assigning $M_*=e^{\eta n}$ on the exceptional
data. The differences of $\log Q$ are uniformly integrable by
conditional Jensen, since exceptional costs $O(n)$ occur with
exponentially small probability. Truncate these differences at a fixed
level and recenter conditionally. The bounded differences sum to
$O(\sqrt n)$ in $L^2$ with constant depending on the truncation.
The omitted sum has arbitrarily small $L^1$ norm after division by
$n$ as the level increases. Send $\eta$ down to zero for $\log(1+N^w)$.

For the moment bound use Lemma~\ref{lem:neg} with $q=2p$.
Each martingale difference has bounded $2p$-norm, by the same
subtraction and conditional Jensen. If $B_p$ is the largest
$2p$-norm of a partial sum of these differences, expand the $2p$th
power at each step. The term linear in the new difference has
expectation zero. H\"older bounds the other increments in expectation
by $C_{p,\eta}(1+B_p^{2p-2})$. Summing gives
$B_p^{2p}\le C_{p,\eta}n(1+B_p^{2p-2})$, hence $B_p=O_{p,\eta}(\sqrt n)$.
The same argument uses the capped conclusion of Lemma~\ref{lem:neg}.
\end{proof}

\begin{proposition}[Upper tail and probability upgrade]\label{prop:logtail}
For the full count we have for every $a>0$, for all large $n$,
\begin{equation}\label{eq:upperprob}
 \Pr\{\log N_n\ge \mathbb E\log N_n+an\}\le e^{-c_a n}.
\end{equation}
In particular a probability $e^{-o(n)}$ of at least $e^{sn}$
equilibria implies a probability tending to one of at least
$e^{(s-a)n}$ for every $a>0$. If the hypothesis holds along a
subsequence of sizes, the conclusions hold along the same subsequence.
\end{proposition}
\begin{proof}
Let $R_\epsilon$ refresh each entire row independently with
probability $\epsilon$, from the original law. This preserves each
marginal. At a step of the same telescoping argument the normalized
function $f=g/M_*$ changes to $(1-\epsilon)f+\epsilon\mathbb E_R f$.
The mean lies between two fixed positive constants on good data by
Lemmas~\ref{lem:continuity} and~\ref{lem:neg} and Jensen.
The log of the new value lies between the old log and the log of
the mean. The cutoff argument in the proof of Theorem~\ref{thm:recover} (the
map $x\mapsto\log\max(x,b)$) gives
$\lim_{\epsilon\downarrow0}\limsup_n n^{-1}\mathbb E|
\log R_\epsilon Q-\log Q|=0$. Conditional on the other rows,
$R_\epsilon Q/\mathbb E_i R_\epsilon Q$ has mean one and is at
least $\epsilon$, where $\mathbb E_i$ integrates row $i$.
Its log has a bounded conditional exponential moment of its absolute
value for each fixed $\epsilon$. Subtract the log denominator in
the martingale difference as before. Jensen and Cauchy--Schwarz
give the same moment bound, at a smaller exponent, for the centered
difference given the past. Thus the conditional moment generating
function is at most $e^{C_\epsilon\theta^2}$ near zero by Taylor
expansion. Iteration gives exponential concentration of
$Y=\log R_\epsilon Q$ at every fixed linear deviation.

First choose $\eta<a/10$ and then $\epsilon$ small so
$\mathbb E Y\le\mathbb E\log N_n+an/3$. If the event in
\eqref{eq:upperprob} has probability $p>0$, its refreshed conditional
probability is at least $p/2$ on a set of probability at least $p/2$.
There $Y\ge\mathbb E\log N_n+an+\log(p/2)$.
Either $p/2<e^{-an/3}$ or the upper concentration of $Y$ applies.
This proves \eqref{eq:upperprob}. Under the lower probability
hypothesis, the bound forces $\mathbb E L_n\ge s-a/2$ eventually.
The centered $L^1$ assertion of Proposition~\ref{prop:mom} gives
the probability upgrade.
\end{proof}
\section{Smoothed comparison with only two moments}\label{sec:diffuse2}

The replacement cost will be summed against a probability
measure obtained \emph{before} exposing a row. A large entry can
make a log likelihood very negative. For the later union over
exceptional coordinate sets it suffices to control its upper
deviation exponentially.

\subsection{A whole-row replacement estimate}

For this subsection the entries are independent, centered, of variance one,
and their squares are uniformly integrable. Include the standard normal
among the possible entry laws and set
\[
 q(K)=\sup_X\mathbb E[X^2{\bf1}_{|X|>K}].
\]
For a fresh row $R$, any deterministic $u$ with $\|u\|\le1$, and any
event $A$ of probability $a$, we have
\begin{equation}\label{eq:projui2}
 \mathbb E[(Ru)^2{\bf1}_A]
 \le 2q(K)+2\sqrt{3+4K^2}\sqrt a .
\end{equation}
Indeed, truncate the entries at absolute value $K$, setting larger entries
to zero, and recenter. The discarded centered part has projected second
moment at most $q(K)$. For the truncated part the entries have absolute
value at most $2K$ and variance at most one, hence the projected fourth
moment is at most $3+4K^2$ by independence. Apply Cauchy--Schwarz.
In particular all the projected squares are uniformly integrable. This
remains true after averaging over any probability measure on $u$ independent
of $R$, conditionally on the measure. For an event depending on the row
use \eqref{eq:projui2} with the \emph{same} event inside that average.

Fix $0<t<1$, $0\le\varepsilon\le1/2$ and a tie cutoff $|T_i|\le D$.
In the integral of Section~\ref{sec:result} replace the density
of each score $v$, given the row's scalar input $z$, by
\[
 b_{t,\varepsilon}(v,z)
 =(1-\varepsilon)\varphi_{\sqrt{1-t^2}}(v-tz)+\varepsilon\varphi(v).
\]
Use this density at the active tie and integrate it below the inactive
tie. This is independent \emph{whole-row} refreshment. At
$\varepsilon=0$ it gives exactly the original integral. Write
$H_{n,t,\varepsilon}$ for the unrestricted normalized log with baseline
one. Unless refreshment is explicitly indicated, take $\varepsilon=0$.
Let $Z$ be the partition integral with baseline $h\ge1$. Allow deterministic
support, direction and tie restrictions. Allow a weight in $[0,1]$
whose ratio under changing one inactive score below its tie lies in
$[e^{-C_*},e^{C_*}]$, or is zero at both points. The entire half-line
below the tie is available for that score. A designated set of columns on
each side has $|u_j|\le b_n$ for every direction in the integral, where
$b_n\to0$. Write $Z'$ for the same function after replacing those columns
by independent standard normal entries.

\begin{lemma}[Finite-variance replacement]\label{lem:diffrep2}
For every smooth test $\psi$ with bounded first three derivatives,
\[
 \mathbb E\psi(n^{-1}\log Z)-\mathbb E\psi(n^{-1}\log Z')\longrightarrow0 .
\]
The identity is allowed, since it has bounded derivatives and the
normalized logs are bounded at fixed $t$ and $D$. For each $a>0$ and all sufficiently large $n$,
\[
 \Pr\{\log Z-\mathbb E\log Z>an\}\le e^{-c_a n},\qquad
 n^{-1}\mathbb E|\log Z-\mathbb E\log Z|\longrightarrow0 .
\]
The estimates are uniform over the deterministic restrictions, designated
columns and intermediate arrays. All constants may depend on $t,D,C_*$
and the common tail bound.
\end{lemma}

\begin{proof}
Condition on all rows but one. Remove that row's likelihood, using
the reference score $T_i-1$ in the weight when inactive. Dividing by
the resulting $Z_0$ gives a probability measure $\pi$, including the
baseline atom. Thus $\log Z=\log Z_0+L$, with $L=\log\pi b(Ru)$.
Here $b$ depends on the integration point. It is the active mixture
density or the inactive half-line integral of the mixture with the weight
ratio included, and is one at the baseline. On that atom take $u=0$.
Uniformly,
\[
 e^{-C(1+z^2)}\le b(z)\le C,\qquad
 |b^{(k)}(z)|\le C\quad (1\le k\le3).
\]
For inactive rows, differentiate the density under the integral and use
the absolute integral of each derivative on the full line. The lower
bound follows by retaining just a unit interval below the tie.
Put $Y=\pi[(Ru)^2]$. Then $\mathbb E_R Y\le1$ and
\[
 -C(1+Y)\le L\le C
\]
by Jensen. This is a conditional uniform-integrability bound by
\eqref{eq:projui2}.

For $\delta\in(0,1)$ replace $L$ by
$L_\delta=\log(\delta+\pi b(Ru))$. If $M\ge1$, the mean absolute
change is at most
\begin{equation}\label{eq:regularcost2}
 \delta e^{C(1+M)}
 +C\left(M^{-1}+q(K)+\sqrt{3+4K^2}/\sqrt M\right).
\end{equation}
Indeed split at $Y=M$ and use \eqref{eq:projui2} on $\{Y>M\}$.
The measure $\pi$ stays fixed throughout the replacements \emph{within}
the row. The derivatives of order $k=2,3$ in entry $j$ of
$\psi((\log Z_0+L_\delta)/n)$ are bounded in absolute value by
\[
 C_\psi n^{-1}\delta^{-k}\pi |u_j|^k ,
\]
by the chain rule and H\"older's inequality on $\pi$. Expand at entry
zero to order two. Using the smaller of the second- and third-derivative
bounds, the remainder at entry $x$ is at most
\[
 C_\psi n^{-1}\delta^{-3}\pi(u_j^2)\,x^2\min(1,b_n|x|).
\]
The terms through order two cancel in expectation by independence and
moment matching. For every $R_0\ge1$ the expected factor after
$\pi(u_j^2)$, excluding constants, is at most
$b_n R_0+q(R_0)$. Summing uses $\sum_j\pi(u_j^2)\le1$. Regularize only
at the two endpoints of this row comparison. Over all $2n$ rows the
total error is bounded by a constant times \eqref{eq:regularcost2} plus
\[
 C_\psi\delta^{-3}\{b_n R_0+q(R_0)\}.
\]
For fixed $K,M,\delta,R_0$ first let $n\to\infty$, then $R_0\to\infty$,
$\delta\downarrow0$, $M\to\infty$ and $K\to\infty$. The estimate permits
even a cap tending to zero arbitrarily slowly. For fixed positive
$\varepsilon$ the refresh term already bounds $\pi b$ below by
$c_{D,C_*}\varepsilon$. One may omit regularization and take the
total error to be $C_\psi\varepsilon^{-3}(b_nR_0+q(R_0))$ directly.

For concentration reveal independent rows in order. If $\mathcal F_j$
is the information through step $j$, its martingale increment is
\[
 D_j=\mathbb E[L\mid\mathcal F_j]-\mathbb E[L\mid\mathcal F_{j-1}],
\]
since $\log Z_0$ integrates out the same way in both terms.
The second expectation is deterministically bounded in absolute value
by the conditional row estimates. Thus $D_j$ is uniformly bounded above.
Its absolute value is uniformly integrable conditionally on the past.
Indeed conditional Jensen for $(|x|-a)_+$ transfers the row tail bound
to the first expectation, and the second is bounded.
Consequently, as $\theta\downarrow0$,
\[
 \mathbb E[e^{\theta D_j}\mid\mathcal F_{j-1}]\le 1+o(\theta)
\]
uniformly. To see this, subtract $1+\theta D_j$ and split at $D_j=-B$.
On the lower tail the remainder is at most $\theta |D_j|$ and elsewhere
it is $O_B(\theta^2)$. Iteration at a sufficiently small fixed $\theta>0$
and Markov give the exponential upper tail. The centered variable has
equal positive and negative first moments, and the sum of the increments
is bounded above by a constant times $n$. The upper-tail estimate therefore
also gives the asserted $L^1$ convergence.
\end{proof}

\subsection{A quantitative bound under subgaussian tails}

\begin{proposition}\label{prop:subg}
Under the hypotheses of Lemma~\ref{lem:diffrep2} at
$\varepsilon=0$, suppose in addition that all entries have a common
subgaussian bound. For fixed $t,D,C_*$ the absolute replacement
error for the test $\psi$ is at most $C_\psi n b_n^3$.
Both upper and lower deviations of $\log Z$ from its mean by
$a n$, for fixed $a>0$, have probability at most $2e^{-c_a n}$.
\end{proposition}
\begin{proof}
Write $\sigma=\sqrt{1-t^2}$. Fix all rows but one. Drop its factor and set its inactive score to $T_i-1$ in the mark when applicable. Divide by the resulting positive integral $Z_0$. This gives a probability $\pi$ independent of the fresh row, including the baseline. The ratio $Z/Z_0$ is $\pi b$ with the remaining one-row mark ratio included in $b$. Uniformly in the frozen variables,
\[
 c e^{-C(1+z^2)}\le b(z)\le C,\qquad
 |b^{(j)}(z)|\le C(1+|z|^j)b(z)\quad(1\le j\le3).
\]
For the inactive factor, differentiate the Gaussian density under the integral. The first three absolute moments of the standardized noise, given its upper truncation at $x$, are at most $C(1+|x|^3)$ with the corresponding power for each order. This follows by integration by parts and the normal Mills bound. The mark ratio costs only a constant. The active formula follows by differentiation directly. All differentiations here can also be justified by bounded derivatives of the Gaussian kernels at fixed $t$.

At any hybrid, including a row with one entry multiplied by a fixed number in $[0,1]$, a sufficiently small fixed $c_0>0$ gives $\mathbb E_R\pi e^{c_0z^2}\le C$ by subgaussianity and $\|u\|=1$. Thus $Y=\pi z^2$ has a uniform exponential tail and $\log(\pi b)\ge-C(1+Y)$ by Jensen. The tilted moments $\pi[(1+|z|^j)b]/\pi b$ have uniformly bounded moments of every fixed order, in the randomness of the row. Indeed for $r\ge1$, outside an event of probability $Ce^{-cr^2}$, one has
\[
 Y\le c_1r^2,\qquad
 \pi[(1+|z|^j){\bf1}_{|z|>r}]\le C e^{-c_2r^2}.
\]
Use Markov for the second estimate, then choose $c_1$ small enough that $Cc_1<c_2$. Splitting at $r$ bounds the tilted moment by $C(1+r^j)$ there. This step controls large scores without a uniform bound on the largest score over all directions.

The third derivative of $\psi(n^{-1}\log Z)$ in an entry of a designated column is consequently bounded in row $L^2$ by $C b_n^3/n$. Indeed each differentiation of a kernel supplies a coordinate of $u$, and the log derivatives are sums of products of the just bounded ratios. Expand at entry zero to order two. The first two moments cancel by independence. Cauchy--Schwarz for the integral remainder uses the uniform sixth moment of the replaced entry and the derivative estimate along the scaled entry. Summing over at most $2n^2$ entries proves the first assertion. In particular the identity function is allowed. Smooth mollification of a bounded Lipschitz test at a fixed width, followed by decreasing the width, gives bounded-Lipschitz comparison when $nb_n^3\to0$.

For concentration, $|\log Z-\log Z_0|$ has a uniform conditional exponential moment at a sufficiently small parameter by the estimate on $Y$. Reveal the $2n$ independent rows in order. The contribution of $\log Z_0$ to its own martingale difference vanishes. Conditional Jensen and the triangle inequality give a uniform exponential moment of each difference given its past. Conditional centering and Taylor's formula therefore give conditional moment generating functions bounded by $e^{C\theta^2}$ for $|\theta|\le c$. Iteration and exponential Markov prove the claim.
\end{proof}

\subsection{Cutoffs and the lower bound}

For $k<\kappa n$ the unrestricted smoothed mass has upper rate
tending to zero as $\kappa\downarrow0$ at fixed $t$, by the
maximum-density bound of Section~\ref{sec:det}. For $k\ge\kappa n$
and $z=Ru$, Chebyshev and a split at $|tz|=|T|/2$ give
\[
 \mathbb E b_{t,\varepsilon}(T,z)\le C_t/(1+T^2).
\]
At each fixed direction the active rows are independent. To discard
$|T|>D$, integrate one active density over the whole line and bound the
other $k-1$ expected densities by $C_t/(1+D^2)$. The prefactors,
other side and number of labels together cost only $e^{O_t(n)}$.
Thus the discarded mass has arbitrarily negative upper rate in
probability for $D$ sufficiently large. We need no untruncated matrix
norm estimate.

For the exact count there is also an elementary uniform tie cutoff.
For the rows $R_i$ of either operator and independent random signs
$\epsilon_i$,
\[
 \mathbb E\sup_{\|u\|\le1} n^{-1}\sum_i|R_i u|
 \le 1+2n^{-1}\mathbb E\Big\|\sum_i\epsilon_i R_i\Big\|\le3.
\]
Indeed subtract the population mean, bounded by one, introduce an
independent copy of the rows, and use the sign symmetry of the
differences. The contraction of the sign average under absolute value
follows one coordinate at a time. Averaging a supremum over the last
sign gives half the supremum over two directions of the sum of the
other terms plus the difference of the two last values. This difference
is bounded by the absolute difference of the original linear values,
and exchanging the two directions removes that absolute value in the
supremum. Finally apply Cauchy--Schwarz and independence of the signs.
For $k\ge\kappa n$ an exact tie is bounded by $1/\kappa$
times the displayed random supremum. Smaller supports cost at most
$2\mathsf h(\kappa)+o(1)$ in the normalized log with baseline one,
where $\mathsf h$ is binary entropy. This proves the needed cutoff by
sending $D\to\infty$ and then $\kappa\downarrow0$.

The lower bound uses the following localized form of
\cite[Theorem~8]{gauss}, which is item 3 of Section~\ref{sec:inputs}.

\begin{lemma}[Localized form of {\cite[Theorem~8]{gauss}}]\label{lem:loc}
For every $a>0$ there are constants $C_a,D_a$ such that, with
probability tending to one, an $n$ by $n$ game with independent
standard Gaussian payoffs has at least $e^{(s_*-a)n}$ equilibria
whose unit directions satisfy $\|u_i\|_\infty\le C_a/\sqrt n$ and
whose ties satisfy $|T_i|\le D_a$ for $i=1,2$.
\end{lemma}
\begin{proof}
Follow the proof of \cite[Theorem~8]{gauss} with $\epsilon=a$; its
hypotheses are supplied by \cite[Lemma~4 and Theorem~5]{gauss}. There
the bounded site law has both free coordinates in a fixed interval
$[\alpha,\beta]\subset(0,\infty)$ (property~1 of its Section~6.1).
Payoffs are divided by $\sqrt n$ and each counted equilibrium is
scaled so that both tied scores equal the fixed tie $\nu>0$. Its weight
is positive only if every strategy weight lies in the support of the
corresponding site law, which for large $n$ is contained in
$[\alpha/2,2\beta]$, since these supports arise from the fixed one by
factors tending uniformly to one. The common support fraction is
$p_b+o(1)$. Hence $\|x_j\|^2/n\ge p_b\alpha^2/8$ and
$\|x_j\|_\infty\le2\beta$, so $u_j=x_j/\|x_j\|$ satisfies
$\|u_j\|_\infty\le C_a/\sqrt n$ with $C_a=2\beta(8/(p_b\alpha^2))^{1/2}$.
In unit-direction units with unscaled payoffs the tie is
$T_i=\sqrt n\,\nu/\|x_j\|\in(0,D_a]$ with $D_a=\nu(8/(p_b\alpha^2))^{1/2}$.
The proof shows that the weighted count exceeds $b_ne^{-n\delta}$ with
probability tending to one in the auxiliary law, while each weight is
at most $e^{-n(s_b-2\delta-o(1))}$ and $s_b-4\delta>s_*-a$.
Since $b_n\asymp n^{-1/2}$, the number of retained equilibria is at least
$b_ne^{-n\delta}e^{n(s_b-2\delta-o(1))}\ge e^{(s_*-a)n}$ for large $n$. So at least
$e^{(s_*-a)n}$ such localized equilibria exist with probability tending
to one in the auxiliary law. This is an event of the two payoff
matrices alone, and \cite[Theorem~6]{gauss} transfers it to ordinary
Gaussian games.
\end{proof}

\begin{proposition}[Diffuse lower bound at fixed noise]\label{prop:lower}
Assume the localized Gaussian lower input of Section~\ref{sec:inputs}
(Lemma~\ref{lem:loc}).
For every $0<t<1$, each $a>0$, and every independent centered
variance-one array with uniformly integrable squares,
\[
 \Pr\{H_{n,t}\ge s_*-a\}\longrightarrow1.
\]
The same bound holds when the integral is restricted to directions
capped by $C/\sqrt n$ and ties bounded by $D$, for sufficiently large
$C,D$ depending on $a$. The refreshed integral has the corresponding lower rate
$s_*-a+2\log(1-\varepsilon)$.
\end{proposition}
\begin{proof}
It suffices to consider $0<a<s_*$. With error $a/3$ use
Lemma~\ref{lem:loc}, which records the compact construction from the
proof of Gaussian Theorem 8.
Free positive weights in a fixed compact subset of $(0,\infty)$
occupy a positive fraction of the coordinates. Their Euclidean
norm is therefore between fixed multiples of $\sqrt n$. In our
units the individual entries are bounded by $C/\sqrt n$ and the
ties are bounded by $D$.

For independent Gaussian operators $G$, perturbation to
$tG+\sqrt{1-t^2}G'$ preserves the joint law. Markov applied to
the conditional probability of failure shows that, with probability
tending to one over $G$, this conditional success probability is at
least $1/2$. Thus the conditional mean restricted count is at least
$e^{(s_*-a/3)n}/2$ there. Remove both determinants by
Theorem~\ref{thm:det} at this fixed $t$ and add one. The normalized
log is bounded at fixed $t$, so its mean is at least
$s_*-a/3-o(1)$. Lemma~\ref{lem:diffrep2} transfers the mean and
gives concentration for the target array. Finally the term with
no refreshed rows has probability $(1-\varepsilon)^{2n}$, giving
the stated loss, also with the baseline.
\end{proof}
\section{An upper bound with row-dependent thresholds}\label{sec:upper}

A direction with one coordinate of order one need not have a Gaussian score. After conditioning on all its large coordinates, their contribution is a vector of offsets, one per receiving action. The two scalar multipliers in the Gaussian upper bound must now work for every offset at once. A bound that first optimizes the multipliers at each individual threshold does not imply this assertion.

\begin{theorem}[Smoothed exponent]\label{thm:bulk2}
Assume the Gaussian inputs in Section~\ref{sec:inputs}, including
the compact lower construction with transfer (Lemma~\ref{lem:loc}), and the certified
bounds in Sections~\ref{sec:local} and~\ref{sec:global}.
For two independent payoff operators with iid entries of a fixed
atomless law $F$ of mean zero and variance one, and every $a>0$,
\[
 \lim_{t\uparrow1}\limsup_{n\to\infty}
 \Pr\{|H_{n,t}(F)-s_*|>a\}=0 .
\]
\end{theorem}

The lower bound is Proposition~\ref{prop:lower}.
We prove the upper bound here. It uses the transfer theorem of
\cite{gauss} on the columns that have already been replaced by
Gaussian entries. The upper bound for the ordinary Gaussian count
alone would give no control over arbitrary offsets.

\subsection{The common multipliers}

Use the unit second moment normalization of
Section~\ref{sec:inputs} and \cite[Section~7]{gauss}. Set
$B_*=\sqrt{q_0/q_1}$, $D_*=1-B_*^2$, $T_*=\sqrt{q_1\mu}$,
$A_*=D_*T_*$, $z_*=B_*+A_*$, $\nu_*=\nu_{\rm m}/\sqrt{q_1}$ and $\lambda_*=q_1\lambda_{\rm m}$. Here $q_0,q_1,\mu,\lambda_{\rm m},\nu_{\rm m}$ are in unit mean units. For $d,\lambda,p>0$ define
\[
 K_p(c,h,d,v,\lambda)=\Phi((v-c)/\sqrt d)
 +\sqrt p\,\varphi_{\sqrt d}(v-c)\int_0^\infty e^{-\lambda x^2/2+hx}\,dx .
\]
Let $Z,H$ be independent standard normals. A star on a site expression uses
$(c,h,d,v,\lambda,p)=(B_*Z,T_*H,D_*,\nu_*,\lambda_*,p_*)$.
Write
\[
 M=(\partial_h\log K)_*/B_*,\qquad Q_0=-(\partial_c\log K)_*/T_* .
\]
The scalar identities give $\mathbb E M^2=\mathbb E Q_0^2=1$, $\mathbb E Q_0=0$, $\mathbb E HM=A_*/B_*$ and $2\mathbb E(\log K)_*=s_*$. The letter $Q_0$ here denotes a field, distinct from a count with a floor.

For $d=1-w^2$, $c=wZ+drQ_0$ and $h=T_*H+s(M+H)$ set
\begin{align*}
 C(s,w,y,\lambda,r)&=\lambda/2-sz_*-s^2-T_*y-(w+y-z_*)^2/4+(y+dr)^2/(2d),\\
 U_p(s,w,y,v,\lambda,r)&= C(s,w,y,\lambda,r)+\mathbb E\log K_p(c,h,d,v,\lambda)-p/2.
\end{align*}
With $P$ the active fraction of $K_{p_*}$ at these arguments, put $I=[\sqrt{.25},\sqrt{.38}]$,
$L(a)=((a-\sqrt{p_*})^2-\operatorname{dist}(a,I)^2)/2$ and
\begin{equation}\label{eq:U}
 U=C+\mathbb E\log K_{p_*}-p_*/2+L(\mathbb E P/\sqrt{p_*}).
\end{equation}
The tangent to $\log K_p$ in $\sqrt p$, followed by optimizing a quadratic on $I$, gives $U_p\le U$ for $p\in[.25,.38]$.

\begin{lemma}[A common choice for every tie, computer-assisted]\label{lem:shared}
For every $(s,w,y)$ satisfying
\[
 -.71\le s\le .46,\quad 0\le w\le .88,\quad |y|\le .71,\qquad
 |y-(A_*/B_*)w|\le\sqrt{1-w^2},
\]
there exist $\lambda>0$ and $r\in\mathbb R$ such that
\[
 U(s,w,y,v,\lambda,r)\le s_*/2\qquad\text{for every real }v.
\]
The inequality is strict unless $(s,w,y,v)=(0,B_*,A_*,\nu_*)$.
At the central triple the choice is $(\lambda_*,0)$.
\end{lemma}

\begin{proof}
Section~\ref{sec:global} certifies one pair of multipliers per triple
on the outer boxes for the full real threshold line. In the deferred
region take the affine choices in the transformed triple coordinates
of Section~\ref{sec:local}. The inner part of Section~\ref{sec:global}
uses those same choices on both tails, and puts the remaining points
inside the local cube. Strict concavity of the local majorant and
stationarity at the center give the bound there with equality only
at the center. This exhausts the domain with the required order of
quantifiers.
\end{proof}

In particular if $v$ has any distribution independent of $(Z,H)$, the same choice can be used inside its expectation. For $U_p$ equality in that averaged bound requires the central triple, $v=\nu_*$ almost surely and $p=p_*$. The last claim follows from the tangent bound at the center, which subtracts $(\sqrt p-\sqrt{p_*})^2/2$ since $\mathbb E P=p_*$ there.

\subsection{Partitions of directions and replacement}

Work at fixed $0<t<1$ with $\sigma^2=1-t^2$. By the cutoff
estimates of Section~\ref{sec:diffuse2} we may restrict to $k\ge\delta n$ and $|T_i|\le D$ on both
sides, with $\delta=\delta(t)>0$ sufficiently small and $D=D(t)$
sufficiently large. Choose them to put the discarded rate below $.2771$.
For each positive unit direction $u_i$ on side $i$, split according to
the set $E_i$ of coordinates larger than $b_n=n^{-2/5}$. Its size is
at most $n^{4/5}$. Thus there are $e^{o(n)}$ pairs of sets. Call the
other coordinates the bulk.

Fix one deterministic pair. On the operator receiving scores at $i$
replace all columns off $E_j$, $j=3-i$, by independent Gaussian
columns. This includes columns where the corresponding coordinate is
zero. Retain the original entries on $E_j$. By
Lemma~\ref{lem:diffrep2} the expected normalized log of this piece
with baseline one changes by $o(1)$ uniformly. The normalized logs
are bounded at fixed $t,D$ by the maximum-density estimate. Hence an
upper rate in probability for every deterministic sequence of
Gaussian-bulk pieces gives a uniform upper rate on their means, by
taking a subsequence of any violating maximizers. The exponential
upper tail in the original model from the same lemma allows a union
bound on all pieces. Summing them costs another $o(1)$ in rate.
We use positive upper rates throughout, so the added baselines
are harmless. For any requested positive slack this argument is
applied at each fixed $t$ sufficiently near one, with $n$ going to
infinity first.

\subsection{Splitting the two directions}

In the chosen piece take $n$ sufficiently large that $k>n^{4/5}+2$. On side $i$ write $I_i$ for the support, $E_i\subset I_i$ for that set, $m_i=|E_i|$, and
\[
 u_i=a_i+c_i x_i/\sqrt n,\qquad
 \operatorname{supp}a_i\subset E_i,\quad
 c_i=\sqrt{1-\|a_i\|^2},\quad
 \|x_i\|=\sqrt n,\quad \operatorname{supp}x_i=I_i\setminus E_i .
\]
Lower-dimensional boundaries have zero measure. Denote the exceptional columns on the edge receiving scores at $i$ by $D_{ij}$, $j=3-i$, and complete the independent Gaussian bulk to a full independent standard Gaussian matrix $G_{ij}$. Write
\begin{equation}\label{eq:offset}
 h_i^0=tD_{ij}a_j,\quad l_i=\sqrt{\sigma^2+t^2c_j^2},\quad
 \tau_i=tc_j/l_i,\quad v_{i,l}=(T_i-h^0_{i,l})/l_i .
\end{equation}
Here $l$ as a subscript indexes rows. Given the input, in the shifted and divided units the score vector has law
\[
 \tau_i G_{ij}x_j/\sqrt n+\sqrt{1-\tau_i^2}\,g_i,
\]
where $g_i$ has independent standard normal coordinates. Pin its active scores to $v_{i,l}$ and integrate inactive ones below those thresholds. Every active density supplies $l_i^{-1}$. For a shifted score $q$, the original recorded score is $h^0_{i,l}+l_i q$.

We record precisely the volume factors. The uniform positive sphere gives the density
\[
 \frac{2^{m_i}\Gamma(k/2)}{\pi^{m_i/2}\Gamma((k-m_i)/2)}
 c_i^{k-m_i-2}\,da_i
\]
on the allowed positive ball, with independent uniform bulk direction conditional on $a_i$. For $m_i=0$ this means a unit mass. The prefactor and its reciprocal are $e^{o(n)}$ for $k\ge\delta n$ since $m_i\log n=o(n)$. For fixed $t$ the factors from the two sides satisfy
\[
 c_j^{k-m_j-2} l_i^{-k}\le l_i^{-m_j-2}\le \sigma^{-m_j-2}=e^{o(n)}
\]
since $c_j\le l_i$. The remaining integration domains in $a_i$ have volume at most one. Thus the active density scale costs only $e^{o(n)}$. In unit bulk probability measure the remaining prefactor is $\mathcal A_k$ on each side. When using surface area on the positive sphere of radius $\sqrt n$ on $k-m_i$ coordinates, it becomes
\begin{equation}\label{eq:area}
 \frac{\mathcal A_k}{2^{-(k-m_i)}|S^{k-m_i-1}|n^{(k-m_i-1)/2}}
 =\exp\{n p(\log p-1)/2+o(n)\},\qquad p=k/n,
\end{equation}
by Stirling, uniformly for $k\ge\delta n$.

\subsection{Exterior estimates before conditioning}

We may drop all marks bounded by one. First average over the Gaussian bulk. Its shifted scores including the fresh noise are independent standard normals for every fixed direction. On a side with threshold vector $v_l$, summing the size-$k$ supports with the prefactor $\mathcal A_k$ costs at most
\[
 e^{o(n)}e^{-zk}\prod_{l=1}^n\left[\Phi(v_l)+\tfrac12 e^{z-v_l^2/2}\right],
 \qquad z\in\mathbb R.
\]
Indeed $\mathcal A_k\prod_{l\in I_i}\varphi(v_l)$ equals $2\sqrt{k/(2\pi)}\prod_{l\in I_i}[e^{-v_l^2/2}/2]$. The directions have unit probability and the coefficient domain may be enlarged to the full ball for every support. Dropping the restrictions $E_i\subset I_i$ in this upper bound is harmless after this enlargement. The row factor is maximized at $v_l=\sqrt{2/\pi}e^{-z}$. Hence the same binary entropy tilt bounds as in \cite[Section~7.2]{gauss} apply to all offsets. Writing $b=\sqrt{2/\pi}$ and
$J_z(v)=2\log(\Phi(v)+e^{z-v^2/2}/2)$, the two sides together
cost at most $J_z(be^{-z})-2zp+o(1)$ in rate. At $(z,p)=(-.1,.26)$
and $(.1,.36)$ this bound is below $.27701$ and improves beyond the
respective endpoints.

We may also impose $n^{-1}\sum_l x_{i,l}\le.492$ at the cost of an exterior rate below $.27627+o(1)$. Indeed the bulk direction is uniform before restrictions. Its coordinate sum divided by $n$ is distributed as $\sqrt{(k-m_i)/n}$ times the mean absolute normal divided by its root mean square on $k-m_i$ sites. The direction bound of \cite[Sections~3.2 and~7.2]{gauss} gives a cost at least $.246\sqrt p-(b/2+.035/4)p-o(1)$ in the exponent for exceeding $.492$. Using $z=.09$ on both sides therefore gives the upper rate
\[
 J_z(be^{-z})-2zp-.246\sqrt p+(b/2+.035/4)p+o(1).
\]
The main term is convex in $p\in[.26,.36]$, with both endpoint
values below $.27627$. We use the rational comparisons in
\cite[Section~7.2, \texttt{exterior.py}]{gauss}. Markov gives a joint exterior bound of rate $.2771$ in probability.

For atomless standardized inputs of finite variance, a fixed $l_0>0$ can be imposed on both $l_i$ for all $t$ sufficiently close to one. Here is the uniform small-ball fact needed for this assertion. For iid copies $X_j$ of such an input,
\[
 \lim_{r\downarrow0}\ \sup_{\|a\|=1,z\in\mathbb R}
 \Pr\{|\textstyle\sum a_jX_j-z|\le r\}=0
\]
over all finite lengths. Otherwise pass to a sequence. If some coefficient stays away from zero, conditioning on the others contradicts atomlessness and the uniform continuity of the distribution function. Otherwise the elementary triangular-array central limit theorem applies by the variance normalization and the Lindeberg condition, giving uniform convergence of distribution functions to the continuous normal law. This proves the fact. If $l_i$ is small, $t\|a_j\|$ is bounded below since $t^2\|a_j\|^2=1-l_i^2$. Thus $\mathbb E\exp(-v_{i,l}^2/2)$ tends to zero uniformly in $T_i$ as $l_i\downarrow0$, by splitting at $|v_{i,l}|=l_i^{-1/2}$. Average over the exceptional columns for fixed coefficients before integrating them. The $k\ge.26n$ active factors on this side are independent, so even the crude $4^n$ label bound gives a negative rate for small enough $l_0$. For large $|T_i|$ use
\[
 \mathbb E e^{-v_{i,l}^2/2}
 \le \Pr\{|t(D_{ij}a_j)_l|>|T_i|/2\}
       +e^{-T_i^2/8}\le 4/T_i^2+e^{-T_i^2/8}
\]
by Chebyshev and $l_i\le1$. This excludes $|T_i|>D_0$ at negative
rate for some fixed $D_0$. In these estimates the original cutoff $D(t)$ is finite for each $t$ and its integration length contributes zero rate. This order of operations gives compact ranges independent of $t$ near one. Take $\sigma<l_0/2$ from now on. In particular $\tau_i\to1$ uniformly on the retained ranges.

\subsection{Gaussian transfer on the remaining columns}

We use the matrix-only implication of \cite[Theorem~6]{gauss}
for the two completed matrices $G_{ij}/\sqrt n$. In that theorem take
$u=M$, $v=-Q_0$ and $\kappa=1$. The required maps are smooth,
grow at most linearly, and have first derivatives of at most quadratic
growth and second derivatives of at most polynomial growth. Indeed,
logarithmic derivatives of the site integral are moments and cumulants
of the two truncated Gaussian branches. A moment of order $j$ is
bounded by $C_j(1+|Z|^j+|H|^j)$ by the normal tail ratio, and the
mixture is a convex combination. The two unit second moments were
given above. The remaining hypothesis
\[
 \sqrt{\mathbb E v_Z^2\,\mathbb E u_H^2}
       +\mathbb E\max(v_H^2,u_Z^2)<1
\]
is the scalar stability input of \cite[Lemma~4, Section~7.3]{gauss}
since $v_H=u_Z$ by equality of mixed derivatives.

In the auxiliary law use independent standard normal fields $(Z_i,H_i)$ and their coordinatewise transforms $U_i=M_i/\langle M_i^2\rangle^{1/2}$ and $Q_i=Q_{0,i}/\langle Q_{0,i}^2\rangle^{1/2}$, with brackets denoting empirical means. Write $P_a=I-aa^\top/n$ for a vector of norm $\sqrt n$, and put
$d_j^{\rm ax}=\langle (\partial_H M)_j\rangle/\langle M_j^2\rangle^{1/2}$.
In this law replace $G_{ij}/\sqrt n$ by
\[
 \frac{(Z_i-d_j^{\rm ax}Q_i)U_j^\top}{n}
 -\frac{Q_i(P_{U_j}H_j)^\top}{n}
 +P_{Q_i}\frac{\widetilde G_{ij}}{\sqrt n}P_{U_j},
\]
where the two $\widetilde G_{ij}$ have iid standard Gaussian entries
and are independent of one another and of the fields. The quoted
theorem says that an event of the matrices alone having probability
tending to one in this auxiliary law also has probability tending to
one under the ordinary independent Gaussian law. This remains true
after adjoining the independent exceptional columns. Indeed, average
a failure indicator over those columns first. Its conditional probability
tends to zero in auxiliary probability by Markov, hence in ordinary
probability by transfer, and in mean by boundedness. We ultimately
transfer a bound on the retained integral, which is a function of the
matrices alone. The preceding exterior cuts use only the integration
variables and exceptional columns.

Define overlaps
\[
 b_i=\langle U_i x_i\rangle,\qquad e_i=\langle H_i x_i\rangle,
 \qquad s_i=(b_i+e_i-z_*)/2 .
\]
Since $M>0$ and $\mathbb E M=1/\sqrt{q_0}>.847$, with high probability
$m=\langle U_i\rangle>.847$. Writing $c=\langle x_i\rangle\le.492$,
Cauchy--Schwarz on centered vectors gives
$0\le b_i\le mc+\sqrt{(1-m^2)(1-c^2)}<.88$. The larger root mean square of the positive and negative parts of $H_i$ tends to $1/\sqrt2$, giving $|e_i|\le.71$. Since $.688<z_*<.691$, we get $-.71\le s_i\le.46$. Also
\[
 |e_i-(A_*/B_*)b_i|\le\sqrt{1-b_i^2}+o(1),
\]
by removing the projection onto $U_i$ and using $\langle H_iU_i\rangle\to A_*/B_*$. All limiting triples $(s_i,b_j,e_j)$ are in Lemma~\ref{lem:shared}.

Fix a side and abbreviate $s=s_i,w=b_j,y=e_j$, $\tau=\tau_i$. From the displayed auxiliary matrix law, the normalized score vector including smoothing has conditional mean and covariance
\[
 \tau w Z_i-\tau\widetilde y Q_i,\qquad
 d_t I-\tau^2(1-w^2) Q_i Q_i^\top/n,\qquad d_t=1-\tau^2w^2,
\]
where $\widetilde y=y+w(d_j^{\rm ax}-\langle H_jU_j\rangle)=y+o(1)$
uniformly, by the law of large numbers and Gaussian integration by parts. For any fixed $r$, compare this law to independent normals with means $\tau w Z_i+d_t r Q_i$ and variance $d_t$. Only the scalar coordinate along $Q_i/\sqrt n$ changes after centering. Maximizing the ratio of the two one-dimensional Gaussian densities gives the pointwise bound
\begin{equation}\label{eq:ratio}
 \sqrt{\frac{d_t}{1-\tau^2}}\,
 \exp\left\{\frac{n(\tau\widetilde y+d_t r)^2}{2\tau^2(1-w^2)}\right\}.
\end{equation}
It applies to the pinned densities and to every nonnegative inactive integral. For fixed $t<1$ the prefactor is bounded independently of $n$. As $t\uparrow1$ the exponent divided by $n$ approaches $(y+dr)^2/(2d)$ on the retained set. The conditional regression here is entirely within the Gaussian model.

\subsection{The product bound and uniformity of its limits}\label{sec:product}

Use \eqref{eq:area}. On side $i$ tilt the bulk surface by $\exp\sum_l(-\lambda x_{i,l}^2/2+h_lx_{i,l})$ with $h_l=T_*H_{i,l}+s(U_{i,l}+H_{i,l})$. Restoring it costs $\lambda/2-T_*e_i-s(b_i+e_i)$ per site. Add the cancelling terms $\mathcal P(b_i,e_i)-\mathcal P(w,y)$ with $\mathcal P(b,e)=T_*e+(b+e-z_*)^2/4$. Indeed $b_i+e_i=z_*+2s$ and
$\mathcal P(b_i,e_i)=T_*e_i+s^2$, giving
$\lambda/2-sz_*-s^2-T_*y-(w+y-z_*)^2/4$. The remaining term comes from \eqref{eq:ratio} in the limit. Dilate the bulk sphere by a radial factor in $[1,1+1/n]$ to bound the tilted surface integral by $e^{o(n)}$ times the positive Lebesgue integral. The tilt changes by $O(1)$ as $\|h\|=O(\sqrt n)$, and the radial thickness is $1/\sqrt n$. Restoring $\sqrt p$ per active site costs $p^{-k/2}$, reducing the exponent in \eqref{eq:area} to $-p/2$. Dropping the exact support-size constraint in the ensuing positive sum gives at ordinary sites the factors
\[
 K_p(\tau w Z_{i,l}+d_t r Q_{i,l},h_l,d_t,v_{i,l},\lambda).
\]
At the $m_i$ exceptional strategy sites the active factor has no free strategy integral. Dividing by the displayed factor costs at most $C(1+|h_l|)$ per such site, since the ray integral over $[0,1/(1+|h_l|)]$ is at least $c/(1+|h_l|)$. These factors cost only $e^{o(n)}$. All support restrictions kept until this step have only been enlarged in nonnegative integrals.

To justify freezing the parameters in this calculation, work with
any fixed finite list of positive $\lambda$ and real $r$. The list
needed at a given slack will be obtained below. Before dilating the
spheres or summing supports, bin all overlaps, ties and coefficient
vectors, and freeze the score means, variances and thresholds at a
deterministic representative of each cell. Restore the tilt and
evaluate \eqref{eq:ratio} with the same binned parameters. The
correction in $\widetilde y$ contributes $o(n)$ in the log uniformly
on typical fields. For each cell apply the product bound to the
enlarged domain with frozen score factors. Only after obtaining
this bound choose the best multiplier pair from the list on each
side. The following estimates justify this procedure.

\paragraph{Polynomial meshes.}
With probability tending to one $\|D_{ij}\|_{\rm F}\le n^2$
by the second moment. On this event each component of $D_{ij}a_j$
is at most $n^2$ in absolute value, and changes by at most $n^2$
times the Euclidean mesh. The Gaussian fields and their normalized
site transforms are at most $n$ in absolute value with high probability
up to fixed constants. Use mesh $n^{-12}$ for the vectors $a_j$, the
overlaps, ties, scales $c_j,l_i,\tau_i$ and the empirical normalizing
factors of the fields. Treat the scales as additional parameters on
their compact ranges, so no division by $c_j$ is needed. The number
of net points is at most $\exp(O(n^{4/5}\log n))$. Binning the two
empirical normalizers as separate parameters near one avoids multiplying
a slow law-of-large-numbers error by a large shift.
All score arguments at retained points are $O(n^2)$ and vary by
$O(n^2 n^{-12})$ on each cell. By the normal Mills bound, log derivatives
of the Gaussian densities and half-line probabilities have at most
quadratic growth on the retained variance range. The same holds for
the strategy tilt integrals. For bounded Lipschitz test tilts use
the positive inactive slack as variable and apply the first two
truncated Gaussian moment bounds, changed by at most a constant
factor by the bounded tilt. Thus the variations in the log products
are $o(n)$, including before the support sum. This argument works for
any fixed finite list of the multipliers supplied by the compactness
step below.

\paragraph{One-sided empirical estimates.}
For a deterministic net point each one-site log factor $Y_r$ in
the product bound satisfies
\[
 -C(1+Z_r^2+H_r^2+|(D_{ij}a_j)_r|^2)
 \le Y_r\le C(1+Z_r^2+H_r^2).
\]
Here $Z_r,H_r$ are the two independent Gaussian fields. Indeed the
inactive term is at most one before a bounded tilt. The active density
is bounded by its maximum and the positive strategy integral is bounded
by the full Gaussian integral. The lower bound follows from the inactive
term and the normal tail estimate, using $l_i\ge l_0$.
The constants are uniform on the
compact parameter ranges with positive variance and positive strategy
multiplier bounded below. The right side has an exponential moment
at a small fixed parameter. The left side in absolute value is uniformly
integrable by \eqref{eq:projui2}. For any prescribed slack, clip $Y_r$
\emph{below} at $-B$ with $B$ fixed large. This increases the expectation
by less than the slack uniformly. The clipped variables are independent
over rows and have a common bound on a two-sided exponential moment.
Centering and exponential Markov give an upper-deviation probability
$e^{-cn}$ for their average at fixed positive slack, which bounds the
upper deviation for the original average with the clipping error
included. This is enough to take a union over the net. There is no need
for exponential integrability of the squared shifts.

The one-row threshold laws are tight and have uniformly integrable
squares by \eqref{eq:projui2} and $l_i\ge l_0$. Their weak closure
therefore preserves second moments. The expected log products are
continuous on this closure and the compact scalar ranges, by truncation
and the two displayed bounds.

\paragraph{Limiting laws and the finite multiplier list.}
For any sequence of net points from occupied cells, pass to
subsequences along which the scalar parameters converge and the
threshold laws converge weakly. In the limit $n\to\infty$ followed
by $t\uparrow1$, each side of the conditional first moment bound
has rate at most its corresponding expression
\begin{equation}\label{eq:averaged}
 \mathbb E_{V_i} U_p(s_i,b_j,e_j,V_i,\lambda_i,r_i),\qquad
 V_i\ \text{a weak limit of }(T_i-t\textstyle\sum_l a_{j,l}X_l)/l_i ,
\end{equation}
where the $X_l$ are iid with law $F$ and independent of the Gaussian
site fields. The prelimit expectation is computed at a deterministic
net point. The simultaneous upper estimates justify using this
expectation even for a point chosen after seeing the columns.
The empirical field normalizers converge to one, and $\tau_i\to1$.
In particular the limiting rate uses exactly the last term of $C$
from \eqref{eq:ratio}. Conditional independence of the two residual
Gaussian matrices makes the rate bound on the pair the sum of the
two expressions.

For every limit point the two triples are in the domain of
Lemma~\ref{lem:shared}, so a separate multiplier pair on each side
bounds that sum by $s_*$. At fixed positive slack, the same two
pairs work on an open neighborhood by the continuity just proved.
The compact set of possible limiting scalar parameters and threshold
laws has a finite subcover. Its multipliers furnish the fixed list
used in the estimates. The prelimit parameter tuples on typical
fields lie in these neighborhoods for all $t$ sufficiently near one
and $n$ sufficiently large depending on $t$. Otherwise we could
take $t\uparrow1$, choose dimensions tending to infinity along the
violations with vanishing field errors, and extract a contradictory
limit. In these comparisons the tolerances in the law of large numbers
and in the net estimate are chosen within the fixed slack.

Conditional Markov's inequality now gives the desired upper bound
with probability tending to one in the auxiliary law. Apply the
one-way transfer to the retained integral, add the exterior terms,
and use the replacement and summation argument for the original
pieces. As $.2771<s_*$, this proves
\[
 \lim_{t\uparrow1}\limsup_n\Pr\{H_{n,t}(F)>s_*+a\}=0
 \qquad(a>0).
\]
Together with Proposition~\ref{prop:lower} this proves
Theorem~\ref{thm:bulk2}.

For later use, equality in the limiting bound with the common
multipliers requires the central triples, $p=p_*$ and $V_i=\nu_*$
almost surely on both sides. The prelimit threshold variance is
$t^2\|a_j\|^2/l_i^2$, so convergence of second moments forces
$\|a_j\|\to0$, $c_j,l_i\to1$ and $T_i\to\nu_*$. On a closed set
excluding these equality conditions the same finite-cover argument
gives a strict gap.
\subsection{Robustness to independent Gaussian row refreshment}

\begin{corollary}\label{cor:refresh}
Under the hypotheses of Theorem~\ref{thm:bulk2}, for each $a>0$,
\[
 \lim_{(t,\varepsilon)\to(1,0)}\limsup_{n\to\infty}
 \Pr\{|H_{n,t,\varepsilon}-s_*|>a\}=0 .
\]
The parameter $t$ is always less than one. Refreshment here is the
mixture of score densities in Section~\ref{sec:diffuse2}, distinct
from resampling a row from $F$ in Proposition~\ref{prop:logtail}.
The corollary is not used in the rest of the paper; it records that
the smoothed rate is stable under this refreshment.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:lower} gives the lower bound. For the upper
bound use the same cuts and partition of directions.
Factor $l_i^{-1}$ from every active density as in \eqref{eq:offset}.
Thus an active refreshed row contributes $l_i\varphi(T_i)$ inside
the remaining factor, preserving the spherical cancellation.
The row factor in the exterior support sum becomes
\begin{align*}
 &(1-\varepsilon)\{\Phi(v_{i,l})+e^{z-v_{i,l}^2/2}/2\}
 +\varepsilon\{\Phi(T_i)+l_i e^{z-T_i^2/2}/2\}\\
 &\hspace{15mm}\le\sup_{v\in\mathbb R}
       \{\Phi(v)+e^{z-v^2/2}/2\}.
\end{align*}
This retains both exterior support and direction bounds.
The additional active term in the small-$l_i$ cut is at most $l_i$
in these units, and for the large-$|T_i|$ cut it decays as
$e^{-T_i^2/2}$.

In the auxiliary Gaussian model condition on the subset of
refreshed rows. Apply the pointwise density ratio
\eqref{eq:ratio} to the full vector of shifted scores before
refreshment. Integrate out the coordinates that will be discarded.
The same single ratio then bounds the retained marginal densities,
including pinned coordinates. Multiply by independent standard
normal densities on the refreshed sites in original units, then
average over the subsets. At a regular site with
$\mu=\tau_i w Z_{i,l}+d_t rQ_{i,l}$ this gives the factor
\begin{align*}
 &(1-\varepsilon)K_p(\mu,h_l,d_t,v_{i,l},\lambda)\\
 &\quad+\varepsilon\left\{\Phi(T_i)+
 \sqrt p\,l_i\varphi(T_i)\int_0^\infty e^{-\lambda x^2/2+h_lx}\,dx\right\}.
\end{align*}
At exceptional strategy sites omit the ray integral at the same
subexponential cost as before. Log derivatives of a positive
mixture at fixed mixing proportions are convex combinations of
the component log derivatives. The polynomial meshes therefore
still suffice. The bounds for clipping below in
Section~\ref{sec:product} are uniform because $1-\varepsilon\ge1/2$.
Consequently uniform integrability and truncation give the same
limiting expected logs as $\varepsilon\downarrow0$. This argument
needs no uniform small relative error at extreme offsets.
The finite subcover, conditional Markov and transfer steps give
the stated joint limit.
\end{proof}
\section{The exact count and a uniformly selected equilibrium}
\label{sec:selection}

\subsection{Closing the count argument}

Assume the inputs of Section~\ref{sec:inputs}.
For every fixed absolutely continuous, centered, variance-one law
$F$ and $a>0$,
\[
 \Pr\{|L_n-s_*|>2a\}\le
 a^{-1}\mathbb E|L_n-H_{n,t}|+\Pr\{|H_{n,t}-s_*|>a\}.
\]
Take the upper limit in $n$ and then let $t\uparrow1$.
Theorem~\ref{thm:recover} controls the first term without a hypothesis
on the count exponent. Theorem~\ref{thm:bulk2} controls the second.
The bound $0\le L_n\le\log 4$ gives convergence of the means and in every
finite $L^q$, $q\ge1$. Section~\ref{sec:strong} proves summable deviation
bounds. In particular the floor used for recovery does not require
a lower bound from the selection argument below.

\subsection{The limiting law}

Draw independent standard normals $Z,H$. Use the scalar constants
of Section~\ref{sec:inputs} in the normalization of
Section~\ref{sec:upper}. The two branches of the measure on triples
of activity, strategy weight and score are
\begin{align*}
 (1,x,\nu_*),\quad x>0 &\qquad
 \sqrt{p_*}\,\varphi_{\sqrt{D_*}}(\nu_*-B_*Z)
       e^{-\lambda_* x^2/2+T_*Hx}\,dx,\\
 (0,0,q),\quad q<\nu_* &\qquad
 \varphi_{\sqrt{D_*}}(q-B_*Z)\,dq.
\end{align*}
Divide by the combined mass $K_{p_*}(B_*Z,T_*H,D_*,\nu_*,\lambda_*)$
at each realization of the fields and then average the resulting
probability law over $(Z,H)$. Denote this mixture by $\mu_*$.
The scalar identities give activity probability $p_*$, weight mean
$1/\sqrt{q_1}$ and weight second moment one. The score second
moment is finite by the truncated normal moment bound at each $Z$.
For an equilibrium let $\mu_{n,i}$ put mass $1/n$ at each of the triples
\[
 (\mathbf1_{l\in I_i},\sqrt n\,u_{i,l},(C_i u_j)_l),
 \qquad 1\le l\le n,\qquad j=3-i .
\]

\begin{theorem}[Selection under the same inputs]\label{thm:select}
For each finite list of bounded functions $f$ Lipschitz in the two
real arguments on each activity branch, and each $a>0$, there are
$c,\gamma>0$ with the following property. Except on a set of games
of probability at most $e^{-\gamma n}$ for all large $n$, at most
$e^{(s_*-c)n}$ equilibria violate any of
\[
 |k/n-p_*|<a,\qquad |T_i-\nu_*|<a,\qquad
 |\mu_{n,i}f-\mu_* f|<a\quad (i=1,2).
\]
The exceptional fraction in a typical game is exponentially small.
When a game is drawn first and then an equilibrium is sampled uniformly
from it, the empirical laws converge weakly to $\mu_*$ and the strategy
marginals converge in quadratic Wasserstein distance. In probability,
\begin{align*}
 k/n&\longrightarrow p_*\simeq .30350612,\qquad
 \max_l u_{i,l}\longrightarrow0,\\
 n\|\sigma_i\|_2^2&\longrightarrow q_1\simeq5.20492091,\qquad
 \sqrt n\max_l(C_i\sigma_j)_l
   \longrightarrow \nu_{\rm m}\simeq1.89503035 .
\end{align*}
These convergences also hold almost surely under any coupling across
sizes with this sampling rule at each size.
\end{theorem}

\begin{proof}
We prove a strict upper bound on the rate of the marked smoothed
integral and then use recovery. All weights imposed on the original
integral are at most one, so the exterior estimates of
Section~\ref{sec:upper} still hold.

\paragraph{Equality in the limiting upper bound.}
Use the compact limiting parameters of \eqref{eq:averaged}, retaining
the ties $T_i$, the norms $\|a_j\|$ of the exceptional components
and the scales $c_j,l_i$. At each limiting point choose the two
pairs of multipliers supplied by Lemma~\ref{lem:shared}.
Equality in the sum requires equality on both sides. By
\eqref{eq:U} and the strict part of the lemma each triple
$(s_i,b_j,e_j)$ must be $(0,B_*,A_*)$ and the threshold law
on either side must be concentrated at $\nu_*$. At these parameters
the tangent bound subtracts $(\sqrt p-\sqrt{p_*})^2/2$ on each
side, forcing $p=p_*$. The prelimit threshold in \eqref{eq:offset}
has mean $T_i/l_i$ and variance $t^2\|a_j\|^2/l_i^2$.
Uniform integrability of its square gives convergence of both
moments along the subsequence. Hence $\|a_j\|\to0$, $c_j,l_i\to1$,
$T_i\to\nu_*$ and the one-row offset tends to zero in second
moment. None of the closed exceptional sets for support or tie
contains an equality point. For each point of those sets use its
multipliers on a neighborhood where the sum is strictly below $s_*$.
A finite subcover yields a uniform positive gap. The corresponding
hard restrictions are allowed throughout replacement and recovery.

\paragraph{A test on one side.}
Let $A_f=\mu_{n,i} f$, using the recorded scores in the integral,
and put $b=\mu_* f+a$. For $\xi>0$ use
\[
 W_\xi=\exp\{-\xi n(b-A_f)_+\}.
\]
This equals one on $A_f\ge b$. Varying one inactive score below
its tie changes the log weight by at most $2\xi\|f\|_\infty$.
In the conditional first moment calculation one can bound $W_\xi$
either by one or by $e^{\xi n(A_f-b)}$. The latter bound incurs
$-\xi b$ in rate and factors into individual site tilts.
It is applied after the row comparison. The pointwise density
bound \eqref{eq:ratio} is valid under either nonnegative integrand.

More explicitly, abbreviate $o=h^0_{i,l}$, $v=v_{i,l}$,
$m=\tau_i w Z_{i,l}+d_t r Q_{i,l}$, $h=h_l$ and $d'=d_t$
as in Section~\ref{sec:product}. At an ordinary site the tilted
factor is
\begin{align*}
 K^{(\xi)}={}&
 \int_{-\infty}^v \varphi_{\sqrt{d'}}(q-m)
      e^{\xi f(0,0,o+l_i q)}\,dq\\
 &+\sqrt p\,\varphi_{\sqrt{d'}}(v-m)
   \int_0^\infty e^{-\lambda x^2/2+hx+\xi f(1,c_i x,T_i)}\,dx .
\end{align*}
The inactive score is in the original units, and the active strategy
weight is $c_i x$ after splitting the direction. At exceptional
strategy sites the active weight is $\sqrt n\,a_{i,l}$.
Boundedness of $f$ changes the cost of omitting the free strategy
integral by at most a fixed factor per such site, still $e^{o(n)}$
in total. Radial dilation by a factor in $[1,1+1/n]$ changes the
sum of the active tests by $O(1)$ since $\sum_l x_{i,l}\le n$.

For the mesh estimate take the positive inactive slack $z=v-q$
as integration variable, giving score $T_i-l_i z$. Changes of the
test in the exponent are bounded by its Lipschitz constant times
the changes of $T_i,l_i$ with weights $1,z$. On the active branch
the corresponding weights for $T_i,c_i$ are $1,x$. The first and
second truncated normal moments controlling the log derivatives
in Section~\ref{sec:product} increase by at most
$e^{2\xi\|f\|_\infty}$ under these tilts. Thus the same polynomial
mesh gives $o(1)$ errors in rate, including before the support sum.
One may integrate the derivative bounds along a segment using absolute
continuity for the Lipschitz tests. Moreover
$|\log K^{(\xi)}-\log K^{(0)}|\le\xi\|f\|_\infty$.
The one-sided empirical estimate by clipping below, its union over
the mesh and continuity of the limiting expectations therefore
hold with these factors as well. The offset and threshold are
related by $o=T_i-l_i v$, so the same compact set of laws suffices.

At an equality point use the central multipliers $(\lambda_*,0)$.
The tilted sum in rate differs from the untilted one by
$\mathbb E\log(K^{(\xi)}/K^{(0)})-\xi b$ on the marked side.
Its derivative at zero is $\mu_*f-b=-a$ by the defining normalization
of $\mu_*$ and bounded differentiation. A fixed small positive $\xi$
gives a strict gap there and on a neighborhood by continuity.
On the compact complement use $W_\xi\le1$ and finitely many choices
of the untilted multipliers as above. This uses a single weight
throughout the comparison.

\paragraph{Returning to exact equilibria.}
Conditional Markov, the Gaussian transfer and the comparison over
the exceptional column sets in the proof of Theorem~\ref{thm:bulk2}
now give, for each of these weights $w$ and some $0<g<s_*/4$,
\[
 \lim_{t\uparrow1}\limsup_n
 \Pr\{n^{-1}\log(1+Z_t^w)>s_*-2g\}=0 .
\]
The mesh and the union over sets are taken at fixed $t$ first.
For the exact logarithm with baseline one at threshold $s_*-g$,
add the probability that the absolute normalized recovery error
exceeds $g$ and apply Theorem~\ref{thm:recover}. This proves an
upper bound of $s_*-g$ on the limiting upper mean of
$n^{-1}\log(1+N^w)$ by boundedness.

The proof of \eqref{eq:upperprob} applies to $\log(1+N^w)$.
Indeed set $Q=e^{\eta n}+N^w$ with $\eta<g/20$. The difference
of the two logs is between zero and $\eta n$. The same row
estimates make the change of mean under sufficiently small fixed
row refreshment less than $gn/20$ for large $n$. The refreshed
log has exponential concentration at linear scale. If the event
$\log(1+N^w)\ge(s_*-g/2)n$ has probability $p'>0$, its conditional
probability after refreshment is at least $p'/2$ on a set of
probability at least $p'/2$, by stationarity. There the refreshed
log of $Q$ is at least $(s_*-g/2)n+\log(p'/2)$.
Either $p'/2<e^{-gn/10}$ or this exceeds its mean by at least
$gn/5$ for large $n$. Thus $p'$ is exponentially small.
Each exceptional label contributes one to its weighted count.
Use $-f$ for the opposite tail, take the finite union over tests,
signs and players and decrease the count gap to absorb fixed factors.

\paragraph{Sampling within a game.}
On $N_n\ge e^{(s_*-c/2)n}$ the fraction of exceptions is at most
$e^{-cn/2}$ on the good game event. The complementary count event
has probability tending to zero, and is summable by
Section~\ref{sec:strong}. Hence the conclusions for the listed
tests hold almost surely by Borel--Cantelli. Use a countable
convergence-determining family and a countable sequence of tolerances
for weak convergence. Pooling equilibria across games would weight
the game law in proportion to $N_n$.

The coordinate $x=\sqrt n\,u_{i,l}$ has second moment one under
both the empirical and the limiting laws. Testing $x^2\wedge R^2$
first gives control of the missing second moment as $R\to\infty$.
Indeed $x^2\mathbf1_{x>2R}\le(4/3)(x^2-R^2)_+$.
Clipping and compact approximation yield quadratic Wasserstein
convergence of the strategy marginal. A coordinate $u_{i,l}\ge a$
would alone contribute at least $a^2-R^2/n$ to the missing moment,
so the maximal coordinate vanishes. With
$\bar x_i=n^{-1}\sum_l\sqrt n\,u_{i,l}\to1/\sqrt{q_1}$, we have
\[
 n\|\sigma_i\|^2=1/\bar x_i^2,\qquad
 \sqrt n\max_l(C_i\sigma_j)_l=T_i/\bar x_j .
\]
This proves the stated constants. In unit mean units the empirical
triples have real coordinates $n\sigma_{i,l}$ and
$\sqrt n(C_i\sigma_j)_l$. These divide the preceding coordinates
by $\bar x_i,\bar x_j$ respectively. Tightness and convergence of
the two means give the corresponding weak limit
$(J,\sqrt{q_1}x,\sqrt{q_1}q)$ for $(J,x,q)\sim\mu_*$.
\end{proof}

\subsection{Transportation distance and the lower tail of unused scores}
\label{sec:w2}

For the measures $\mu_{n,i}$ and $\mu_*$ of
Theorem~\ref{thm:select}, use Euclidean distance on the triples.
Let $W_p$ denote the infimum of the $L^p$ norm of the distance
over couplings. We retain the hypotheses of that theorem.
\begin{proposition}\label{prop:wp}
For every $d>0$ there is $c>0$ such that, with probability tending
to one, at most $e^{(s_*-c)n}$ equilibria satisfy
$\max_i W_1(\mu_{n,i},\mu_*)>d$. If
$\mathbb E(X_-)^4<\infty$, where $X_-=\max(-X,0)$, this holds
also for $W_2$. There is no further condition on the upper tail.
Both assertions extend to the triples in unit mean units with the
correspondingly rescaled limit.
\end{proposition}

\begin{proof}
We call a conclusion typical if, for the chosen fixed tolerances, it
holds outside at most $e^{(s_*-c)n}$ equilibria with probability tending
to one for some $c>0$. A finite conjunction preserves typicality.
The strategy coordinate has second moment exactly one for both the
empirical measure and $\mu_*$. Testing $x^2\wedge L^2$ therefore makes
the typical cost in squared distance of clipping that coordinate at $L$
arbitrarily small. The limiting score has finite second moment by the
Gaussian formula. We only need to control the empirical score tail.
In fact after clipping, convergence in $W_p$ at any fixed accuracy
uses only finitely many bounded Lipschitz tests. Take a Lipschitz
partition of unity on the compact box subordinate to balls of arbitrarily
small radius and transport each part to its center. The unmatched
discrete mass is bounded by the sum of the errors in those tests.

Fix one side and abbreviate $M=C_i$, $u=u_j$. For $W_1$, for every
fixed $\delta>0$ and $r>0$ we have with probability tending to one
\[
 \sup_{\|v\|=1,\ |S|\le\delta n}
 \frac1n\sum_{l\in S}|(Mv)_l|\le 2\sqrt\delta+r .
\]
Indeed decompose $M$ entrywise into a bounded centered truncation at
absolute level $K$ and the centered remainder. For fixed $K$ the
first part has operator norm at most $(2+o_{\Pr}(1))\sqrt n$
by \cite[Theorem~3.1]{ybk}, so Cauchy--Schwarz suffices.
The entry law is fixed and has a finite fourth moment, so the almost sure
limit of \cite[Theorem~3.1]{ybk}, applied to the leading blocks of an
infinite array, gives the stated bound with probability tending to one for every
coupling. The expected
supremum for the second part is at most three times its entry standard
deviation by the sign argument in Section~\ref{sec:diffuse2}. Markov's
inequality followed by $K\to\infty$ proves the display. For fixed
$\delta$ a bounded Lipschitz majorant of $\mathbf1_{|q|>L}$ with $L$
large makes the set of such scores typically of size at most $\delta n$.
This proves the $W_1$ claim.

For $W_2$, put $b=\nu_*/2>0$. We may restrict to $b\le T_i\le 2\nu_*$
by selection. For a deterministic set $S$ of $m$ rows, count the
candidate equilibria with this restriction, all of $S$ unused and
the inequalities on $S$ omitted. Their number $D_S$ and all their
directions are determined before revealing these rows. This follows
by solving the active equations for each support pair as usual.
For each candidate the chance of passing each omitted test is at least
$h=b^2/(1+b^2)>0$ by the one-sided variance inequality, since its
projected score is centered with variance one. Given the exposed
data the expected number of successes is at least $h^m D_S$, by
row independence for each fixed candidate. As the number is at most
$D_S$, with conditional probability at least $h^m/2$ there are at
least $h^m D_S/2$ successes. Each is an actual equilibrium.

For any $a>0$, the convergence of $n^{-1}\mathbb E\log N_n$ and
\eqref{eq:upperprob} give
$\Pr\{N_n\ge e^{(s_*+a)n}\}\le e^{-\gamma_a n}$
for some $\gamma_a>0$ and all large $n$. For $\delta$ small enough
that $\delta|\log h|<a/2$, and $m\le\delta n$, we obtain
\[
 \Pr\{D_S>e^{(s_*+2a)n}\}\le 2h^{-m}e^{-\gamma_a n}.
\]
Choose $\delta<1/2$ so that
$\mathsf h(\delta)+\delta|\log h|<\gamma_a$, where $\mathsf h$ is
binary entropy. The candidate bound holds simultaneously for all
these sets with probability tending to one.

Now write $M=Y+R$ entrywise, taking
$Y_{lk}=\max(M_{lk},-K)-\mathbb E\max(X,-K)$.
For fixed $K$ there is $A_K<\infty$ with
$\log\mathbb E e^{-zY_{11}}\le A_K z^2$ for $z\ge0$.
Use the second-order Taylor bound for $z\le1$, since $Y_{11}$ is
bounded below and has finite variance, and the lower bound alone for
$z>1$. Nonnegativity and unit norm of $u$ give the same estimate
for $(Yu)_l$ in a fresh row. Thus for some $\alpha_K>0$,
$\mathbb E\exp(\alpha_K((Yu)_l)_-^2)\le2$ uniformly, by integrating
the resulting Gaussian tail.

Fix $\rho>0$. For each $S$ count candidates with
$\sum_{l\in S}((Yu)_l)_-^2>\rho n$, setting this count to zero
when $D_S> e^{(s_*+2a)n}$. Conditional on all other rows its
expectation is at most
\[
 e^{(s_*+2a-\alpha_K\rho)n}2^m .
\]
Take $2a<\alpha_K\rho/4$, then choose $\delta$ as above with
$\mathsf h(\delta)+\delta\log 2<\alpha_K\rho/4$ as well.
Summing and applying Markov's inequality, then using the simultaneous
candidate bound, shows that typically every subset $S$ of at most
$\delta n$ unused rows has negative $Y$ score energy at most $\rho n$.

The entries of $R$ are centered with finite fourth moment under the
stated one-sided hypothesis, and their variance $v_K$ tends to zero.
By \cite[Theorem~3.1]{ybk},
$\|R\|_{\rm op}^2/n\to4v_K$ in probability at fixed $K$.
The entry law is fixed and has a finite fourth moment, so the almost sure
limit of \cite[Theorem~3.1]{ybk}, applied to the leading blocks of an
infinite array, gives the stated convergence in probability for every
coupling.
For large fixed $L>2\nu_*$, the set $S$ of scores below $-L$
typically has size at most $\delta n$ by the same bounded tests.
All are unused, and no score exceeds $L$. Thus typically
\[
 \frac1n\sum_{l\in S}|(Mu)_l|^2
 \le 2\rho+2\|R\|_{\rm op}^2/n .
\]
Choose $K$ large and $\rho$ small first, then $a,\delta,L$ and
finally $n$. This proves the required clipping bound. The argument
never conditions on the success of the omitted tests.

Finally the two rescaling factors are reciprocals of the empirical
strategy means in unit direction units, one from each side. They are
typically arbitrarily close to $\sqrt{q_1}$ by the $W_1$ result.
Apply these bounded dilations to the couplings and use the finite
moments of the limiting law for the change in factors.
\end{proof}
\begin{corollary}\label{cor:wpweak}
For $1<p\le2$ the conclusion of Proposition~\ref{prop:wp} in $W_p$
holds if $x^{2p}\Pr\{X_->x\}\to0$. If this expression is only bounded,
the game-first empirical law still converges in $W_p$ in probability.
In particular a standardized Student law with $2<\nu\le4$ degrees of
freedom admits every $1<p<\nu/2$ for the first conclusion and
$p=\nu/2$ for the latter.
\end{corollary}
\begin{proof}
Keep the decomposition $M=Y+R$ in the proof above. On the set $S$
the normalized $\ell_p$ norm of the negative part of $Yu$ is bounded
by the normalized $\ell_2$ norm by H\"older, both using divisor $n$.
We give the modified estimate for $Ru$.

Fix $K$ and put $b_n=\sqrt n/\log n$,
$G_{lk}=R_{lk}\mathbf1_{|R_{lk}|>b_n}$ and $D=R-G+\mathbb EG$.
The upper tail of $|R_{11}|$ is $O(x^{-2p})$, with little $o$ in
the first case. The centering costs
$\|\mathbb EG\|_{\rm op}/\sqrt n=O(\sqrt n\,b_n^{1-2p})=o(1)$.
For the centered truncated part,
\[
 \frac{\|D\|_{\rm op}}{\sqrt n}\le 3\sqrt{2v_K}+o_{\Pr}(1).
\]
Indeed apply \cite[Corollary~3.12 and Remark~3.13]{bvh} with parameter
$1/2$ to the symmetric dilation with off-diagonal blocks $D,D^\top$
and zero diagonal blocks. Its independent upper triangle entries are
centered, bounded by $2b_n$ and have row variance sums at most $nv_K$.
The probability of exceeding $3\sqrt{2nv_K}$ by
$t=\sqrt n/(\log n)^{1/4}$ is at most
$2n\exp(-c t^2/b_n^2)=o(1)$. Thus the normalized $\ell_p$ cost
of these two parts is arbitrarily small for large fixed $K$.

With high probability each row and column of $G$ has fewer than $B$
nonzero entries, for any fixed integer $B>1/(p-1)$. A union bound
costs at most $2n(O(nb_n^{-2p}))^B=o(1)$. Also the set $J$ of its
nonzero columns has size $o_{\Pr}(n)$ by the first moment bound.
If $p=2$ then
\[
 n^{-1/2}\|Gu\|_2\le B n^{-1/2}\max_{lk}|G_{lk}|\,\|u_J\|_2 .
\]
The coefficient is $o_{\Pr}(1)$ in the first case and $O_{\Pr}(1)$
in the second by the union bound. For $p<2$, put $q=2/(2-p)$ and
$d=pq>2p$. H\"older over the nonzero pairs gives
\[
 \frac{\|Gu\|_p^p}{n}
 \le \frac{B^{p-1}}n\sum_{G_{lk}\ne0}|G_{lk}|^p |u_k|^p
 \le B^{p-1+p/2}
 \left(n^{-q}\sum_{lk}|G_{lk}|^d\right)^{1/q}\|u_J\|_2^p .
\]
The parenthesized quantity is tight. Indeed cutting all entries
at $H n^{1/p}$ misses an event of probability at most $O(H^{-2p})$,
and the truncated expectation is at most
$O(n^{2-q}(Hn^{1/p})^{d-2p})=O(H^{d-2p})$ by tail integration.
Under the little $o$ hypothesis both bounds tend to zero for fixed
$H$, so the parenthesized quantity is $o_{\Pr}(1)$.

In the first case use $\|u_J\|_2\le1$ to finish the previous proof.
In the second case, under game-first selection,
$\|u_J\|_2\to0$ in probability. Indeed for any fixed $L$,
\[
 \|u_J\|_2^2\le L^2 |J|/n+
 1-\frac1n\sum_k (n u_k^2\wedge L^2).
\]
Use bounded tests and then send $L$ to infinity. Thus even the tight
random coefficients times the indicated powers of $\|u_J\|_2$ tend
to zero in probability, which suffices for this conclusion.
\end{proof}
\section{Almost sure convergence by excluding exceptional columns}
\label{sec:strong}

\begin{theorem}[Deviation probabilities]\label{thm:strong}
Assume the inputs of Section~\ref{sec:inputs}.
For each fixed absolutely continuous law of mean zero and variance
one, every $a>0$ and every positive integer $p$,
\[
 \Pr\{L_n\le s_*-a\}=O_{a,p}(n^{-p}),\qquad
 \Pr\{L_n\ge s_*+a\}\le e^{-c_a n}
 \quad\text{for all sufficiently large }n .
\]
The constants may depend on the law. Consequently $L_n\to s_*$
almost surely under every coupling across dimensions, and in every
finite $L^q$ with $q\ge1$.
\end{theorem}

\begin{proof}
Theorems~\ref{thm:recover} and~\ref{thm:bulk2} imply convergence
in probability by the triangle inequality, first taking $n\to\infty$
and then sending $t\uparrow1$. Since
$0\le L_n\le\log4$, this gives convergence in every indicated $L^q$.
The exponential upper bound follows from \eqref{eq:upperprob}
with half the slack. For the lower bound it suffices to take
$0<a<s_*$.

\paragraph{Conditioning on columns.}
In each of the two operators $A,B^\top$ mark a column if any of
its $n$ entries has absolute value above $\sqrt n$. Its marking
probability is
\[
 p_n=1-\Pr\{|X|\le\sqrt n\}^n
 \le n\Pr\{|X|>\sqrt n\}=o(1).
\]
Write $h_n=\min(\sqrt n,\log(1/p_n))$, using $+\infty$ for the
logarithm at $p_n=0$, and $m_n=\lceil n/h_n\rceil=o(n)$.
For all large $n$ the probability that either operator has more
than $m_n$ marked columns is at most
\[
 2\binom n{m_n}p_n^{m_n}
 \le 2(e h_n e^{-h_n})^{m_n}\le 2e^{-n/2}.
\]
On the complementary event, condition on both sets of marked indices
and retain the first $N=n-m_n$ unmarked columns in each operator,
in their original order. Let $J_2$ be the retained indices for $A$
and $J_1$ those for $B^\top$. These are the allowed actions for each
player. Within the retained columns \emph{all} $n$ rows remain,
including actions outside the allowed sets. Conditional on the index
sets, these entries are independent with law $(X\mid |X|\le\sqrt n)$,
since the unmarked event is a product event within a column.

Center and standardize all retained entries by the same deterministic
affine map, and complete each operator to a square with fresh independent
copies of this standardized law $X^{[n]}$ in unused columns. For a
strategy supported on $J_i$, its opponent's scores in this completed
game differ from the original ones by a common positive scaling and
an additive constant, irrespective of the opponent's action. Thus
every equilibrium of the completed game whose two supports lie in
$J_1,J_2$ is an equilibrium of the original game. The completion
does not affect this restricted count.

\paragraph{The mean restricted logarithm.}
In the completed game let $N^w$ count equilibria with those supports
and with both unit directions capped by $C/\sqrt n$ in absolute
coordinate value and both ties bounded in absolute value by $D$.
These are deterministic restrictions given the two index sets.
We claim, for suitable fixed $C,D$ and all sufficiently large $n$,
\begin{equation}\label{eq:restrictedmean}
 \frac1n\mathbb E\log(1+N^w)\ge s_*-a/3 .
\end{equation}
All estimates are for the completed product law and are uniform in
the sets, which are equivalent under relabeling players' actions.

Fix the localized Gaussian lower bound of Lemma~\ref{lem:loc} at
accuracy $a/12$, with cap $C'/\sqrt N$
and tie bound $D$ for a game of size $N$. Set $C=2C'$ so that
$C'/\sqrt N\le C/\sqrt n$ for large $n$. At each fixed $0<t<1$,
the determinant-free integral restricted to these smaller caps and
ties in an $N$-action standard Gaussian game, with baseline one,
has expected logarithm at least $(s_*-a/12-o(1))N$. Indeed the
perturbed game has the same law, so its conditional probability of
the compact count bound is at least $1/2$ with probability tending
to one. The conditional mean of the restricted count has the same
lower rate. Removing the tangent determinants changes the log with
baseline one by $o(N)$ in mean at fixed $t$, as in the proof of
Theorem~\ref{thm:recover}. That logarithm is nonnegative.

Restore the $2m_n$ unused actions as inactive rows while keeping the
same restricted integral. Its active factors, support constants and
unit spheres are unchanged because they depend only on the supports.
The ratio of the resulting integral with baseline one to the smaller
one is
\[
 \int\prod_{\ell=1}^{2m_n}
 \Phi\left(\frac{T_\ell-tR_\ell u_\ell}{\sqrt{1-t^2}}\right)\,d\pi .
\]
Here $\pi$ is the probability obtained by normalizing the smaller
integral including its baseline, $R_\ell$ is the new row restricted
to the opponent's $N$ allowed columns, and $T_\ell,u_\ell$ are the
appropriate tie and opponent direction at the integration point.
All factors are one on the baseline atom. Given the smaller game,
$\pi$ is independent of the new Gaussian rows. The log of each
factor is at least $-C_{t,D}(1+|R_\ell u_\ell|^2)$ by integrating the
Gaussian score density on a unit interval below the tie. Jensen and
the unit norms bound the expected log loss by $2m_n\cdot 2C_{t,D}=o(n)$
at fixed $t$. Enlarging the caps to $C/\sqrt n$ preserves this lower
bound.

Lemma~\ref{lem:diffrep2} for the identity observable now gives
\[
 \liminf_n n^{-1}\mathbb E\log(1+Z_t^w)\ge s_*-a/12
\]
under $X^{[n]}$, using the cap on all columns and uniform
integrability of the squared entries. Apply the triangular version
of Theorem~\ref{thm:recover} and then let $t\uparrow1$ to prove
\eqref{eq:restrictedmean}. No uniformity in $t$ of the loss for
restoring the rows is needed.

\paragraph{Concentration in the completed game.}
Take $0<\eta<\min(a/4,s_*/4)$ and $Q=e^{\eta n}+N^w$.
The restricted directions satisfy the cap required by
Proposition~\ref{prop:mom}, so the centered $\log Q$ has
$2p$-norm $O_{p,a}(\sqrt n)$ for each fixed positive integer $p$.
No higher moments of the original entries are needed here.
By \eqref{eq:restrictedmean}, $\mathbb E\log Q\ge(s_*-a/3)n$.
On $N^w\le e^{(s_*-a)n}$, however,
\[
 \log Q\le \log2+n\max(\eta,s_*-a)\le (s_*-a/2)n
\]
for large $n$. Markov's inequality for the centered $2p$th moment
bounds this probability by $O_{a,p}(n^{-p})$.
Integrate over the marked indices, using the original count's
domination and the exponentially small marking exception.
This proves the lower deviation bound. Summability for $p=2$
and Borel--Cantelli on a countable sequence of tolerances prove
the almost sure assertion without assumptions on the coupling.
\end{proof}

\begin{corollary}[A stretched exponential lower tail]\label{cor:stretched}
Under the localized lower input of Section~\ref{sec:inputs}, for every fixed $a>0$ and all
sufficiently large $n$,
\[
 \Pr\{L_n\le s_*-a\}\le \exp(-c_a n^{1/17}).
\]
\end{corollary}
\begin{proof}
Use the same conditioning and restricted completed game as in
Theorem~\ref{thm:strong}. Only a single large cutoff $u=n^{8/17}$
is needed. Put $v=u/2$. We record the dependence of the row proof
at this scale.

In Lemma~\ref{lem:fiber} at parameter $v$, take $p=\exp(-v^{1/8})$
in place of the inverse power. The bound $\log n\le v^{1/8}$ holds
eventually. With $m=\lfloor v^{1/4}\rfloor$ the derivative loss
$m^2\log(CmnL/p)=O(v^{5/8})$ is still $o(v)$, and $p=e^{-o(m)}$,
so the final contradiction still applies. Proposition~\ref{prop:fiberrow}
therefore has exceptional probability $O(e^{-c v^{1/8}})$, since
the Fourier approximation error after Markov costs $O(e^{-c'n+2v})$.

In Lemma~\ref{lem:crossing} use tolerance $B=v^{1/16}/4$ in place
of $\log u$. The stopping-time overshoot argument fails with probability
at most $O(e^{-cB^2})$, and all other errors there are
$O(e^{-c\sqrt u}+e^{-c'n})$. In the proof of Lemma~\ref{lem:neg}
at $t=1$ the translated tests now have radius at most $B+2$.
Use the preceding fiber bound at $v$, since $B^2\le v^{1/8}$.
The shift exception satisfies
$\Pr\{D_1>c_1u\}\le C e^{-c\sqrt u}$ by the capped Bernstein bound.
Indeed the part of $D_1$ with $|y\cdot U|^2>c_1u/2$ has expectation
$O(e^{-c\sqrt u})$ by integrating the tail, and the rest is at
most $c_1u/2$. The log upper tail follows by Markov from
Lemma~\ref{lem:continuity}. Including the exceptional exposed data,
we have for each row
\[
 \Pr\{|L_i|>u\}\le C e^{-c u^{1/8}},\qquad
 L_i=\log Q-\log M_{*,i},\qquad |L_i|\le Cn .
\]

Let $D_i'$ be the Doob difference of $\log Q$ at row $i$.
Since $\log M_{*,i}$ has zero increment there, conditional Jensen
gives $\mathbb E(|D_i'|-2u)_+\le 2\mathbb E(|L_i|-u)_+$.
Clip the differences at $\pm2u$ and recenter given the past.
The expected absolute sum of the errors is at most
$Cn^2 e^{-cu^{1/8}}$, including the recentering. The new differences
have absolute value at most $4u$, so the Azuma--Hoeffding inequality
bounds their lower tail at a fixed linear deviation by
$\exp(-c_a n/u^2)$. Apply Markov to the errors at half the deviation.
Both $u^{1/8}$ and $n/u^2$ equal $n^{1/17}$. Absorb the polynomial
prefactor by decreasing the constant and add the exponentially small
column exception as in Theorem~\ref{thm:strong}.
\end{proof}

\begin{corollary}[Moments of the full log count]\label{cor:variance}
Under the inputs of Theorem~\ref{thm:main}, if
$\mathbb E|X|^{4p}<\infty$ for a positive integer $p$, then
$\mathbb E|\log N_n-\mathbb E\log N_n|^{2p}=O_{p,F}(n^p)$.
In particular $\operatorname{Var}(\log N_n)=O_F(n)$ under a
finite fourth moment.
\end{corollary}
\begin{proof}
Fix $0<\eta<s_*/3$. Outside the event $L_n\le 2\eta$ the
floor changes the log by at most $e^{-\eta n}$. On that event it
costs $O(n)$, while Corollary~\ref{cor:stretched} gives probability
$O(\exp(-c n^{1/17}))$. Apply Proposition~\ref{prop:mom} with unit marks
and use the triangle inequality after centering.
\end{proof}
\section{Stress tests and verification scope}
\label{sec:checks}

\subsection{Bounded and subgaussian examples}

The general result includes fixed sums of independent polynomial
transforms of bounded uniforms with a nonzero uniform or Gaussian
summand, analytic transforms with derivative bounded away from zero
on a compact interval, and subgaussian shifts with independent
nondegenerate Gaussian noise. In each case absolute continuity
follows by conditioning or change of variables. In the last case
one may also allow a random positive Gaussian standard deviation
bounded above and away from zero and dependent on the random mean,
with an independent Gaussian innovation. After normalization these
laws also satisfy Proposition~\ref{prop:subg}.

Besides $U$ uniform on $[-\sqrt3,\sqrt3]$, take independent $U,U'$
with that law, a standard normal $G$, and $B$ Bernoulli of parameter
$.1$. Three tests inside the theorem are
\[
 \frac{U+(U')^2-1}{\sqrt{1.8}},\qquad
 \frac{3(B-.1)+.2G}{\sqrt{.85}},\qquad
 \frac{U+.2(U^2-1)}{\sqrt{1.032}} .
\]
The first and third use $\mathbb E U^4=9/5$ and symmetry.
The third map has derivative bounded away from zero. The middle law
is smooth, asymmetric and sharply separated into two components.
All three are fixed as $n$ grows. Given the inputs of Section~\ref{sec:inputs}, the argument gives the same
high-probability rate for each. Replacing an entry by
one with the same first two moments can still change a single
large-coordinate score by order one. This is why the unrestricted
entrywise Taylor estimate alone is insufficient.

\paragraph{An independent check at two actions.}
Let $\sigma=\sqrt{1-t^2}$. For one operator with columns indexed by $j$, put
$d_j=t(M_{1j}-M_{2j})/\sqrt2$ and $p_j=\Phi(d_j/\sigma)$.
The probability that its two differences have opposite signs in
the noisy game is $p_1(1-p_2)+(1-p_1)p_2$. Multiplying these two
probabilities across players gives the mixed contribution. The
four pure contributions follow from the same column probabilities.
An independent integration over $\theta\in[0,\pi/2]$ uses
$m=d_1\cos\theta+d_2\sin\theta$ and the integrand
$\varphi_\sigma(m)\mathbb E|m'+\sigma G|$. Replacing the last factor
by $\sqrt{2/\pi}$ and adding one after summation gives the
determinant-free expression. For zero input the two total quantities
are $T_tN=1.25$ and $1+Z_t^1=2+.25/(1-t^2)$.
Thus the finite-dimensional integrals can differ substantially.
The diagnostic script used five fixed inputs and four parameters,
including the endpoint check $t=0$. All 40 one-side and 20 two-side
comparisons passed. The largest observed two-side difference between
the direct and determinant-weighted formulas was below $6\cdot10^{-14}$.
These are floating-point checks only.

\subsection{Fixed laws with widely different tails}

The quantity controlling the replacement cost is the unscaled
entry tail $Q(B)=\mathbb E[X^2{\bf1}_{|X|>B}]$. The following
tests probe the slow decrease of this quantity. Each distribution
is specified once, independently of $n$.

\paragraph{Skewness and missing moments.}
If $X=E-1$ for a mean-one exponential $E$, $Q(B)=
e^{-B-1}(B^2+2B+2)$ for $B\ge1$. If $X$ is a Student variable
with $\nu>2$ degrees of freedom multiplied by
$\sqrt{(\nu-2)/\nu}$, its density is proportional to
$(1+x^2/(\nu-2))^{-(\nu+1)/2}$. Substitution into the second
moment integral gives
\[
 Q(B)= I_{(\nu-2)/(\nu-2+B^2)}
        ((\nu-2)/2,3/2),
\]
where $I$ denotes the regularized incomplete beta function.
This is of order $B^{2-\nu}$ as $B\to\infty$. Throughout
$2<\nu<3$ the absolute third moment is infinite, so a replacement
estimate proportional to that moment would be vacuous.

\paragraph{A smooth two-scale test.}
Use Gaussian standard deviations one and $10^3$, with respective
probabilities $1-10^{-6}$ and $10^{-6}$, and center zero. Scale by
the reciprocal square root of the variance $1-10^{-6}+1$.
Nearly half the original variance is carried by the rare component.

\paragraph{One fixed law with infinitely many scales.}
Put mass $p_j=4^{-j}/j^2$ on Gaussian standard deviation $2^j$
for $j\ge1$, and $p_0=1-\sum_{j\ge1}p_j$ on standard deviation
one. Use zero means and divide the draw by $\sqrt V$, where
$V=p_0+\pi^2/6$. The resulting density is smooth by uniform
convergence of each differentiated series. Its variance is one,
but every absolute moment of order $2+\delta$, $\delta>0$, is
infinite. If $T(x)=2(x\varphi(x)+\Phi(-x))$, then
\[
 Q(B)=V^{-1}\left[p_0T(B\sqrt V)+
          \sum_{j\ge1} j^{-2}T(B\sqrt V/2^j)\right]
      \asymp (\log B)^{-1}.
\]
For the lower bound retain $j\ge\lceil\log_2(B\sqrt V)\rceil$.
For the upper bound split at half this index and use the normal
tail on the lower indices. In particular a slowly disappearing
part of the variance at extreme scales is compatible with the
same rate. There is no dimension-dependent change
of law in this test.

\begin{center}
\small
\begin{tabular}{rrrrrrr}
\toprule
$B$ & $E-1$ & $t_{2.1}$ & $t_{2.5}$ & $t_{2.9}$ & Two scales & Infinite scales\\
\midrule
1 & .676676 & .911869 & .838853 & .820756 & .786204 & .800670\\
16 & .000012 & .695873 & .240362 & .097980 & .499999 & .105366\\
256 & $<10^{-100}$ & .527388 & .060131 & .008097 & .493932 & .052303\\
$2^{20}$ & $<10^{-100}$ & .229559 & .000940 & .000005 & $<10^{-100}$ & .020954\\
\bottomrule
\end{tabular}
\end{center}
The entries are rounded numerical diagnostics for $Q(B)$, not
estimates of $s_*$. The code compares the Student formula with
a transformed direct quadrature and the exponential formula with
a direct integral. It also checks the normalization and the
truncation of the infinite series.

\subsection{What the checks establish}

The finite-variance arguments of this paper do not use fitted constants.
Exact rational checks in \texttt{row\_checks.py} exercise conditional
sign means, contraction of expected maxima, the centering and
variance of the sum after a first crossing, 180 radial cancellation
examples and 165 binomial bounds. They test finite instances.
The separate program \texttt{columns.py} enumerates rational
three-action games before and after column completion. In each of
two examples, removing the outside deviations would add one false
equilibrium with an improvement of $1/5$. Four completions preserve
the restricted pure and mixed equilibria when all deviations are
checked. These diagnostics do not certify the general lemmas.

The Gaussian verification run reproduced all eight outputs byte for
byte, including the illustration. Its global cover examined
13,483 vertices. The two common-multiplier covers used
55,297 and 11,574 integration calls, respectively, with zero
unresolved boxes. The largest accepted upper bounds were
$.138624545432996$ and $.138624544569474$, compared with the
program threshold $.13862455786$. These computations use the
Gaussian quadrature code with the modifications in
Appendices~\ref{sec:local} and~\ref{sec:global}. A replay shows
reproducibility; it is a certificate only where the arithmetic
conditions of the original certificates hold. In particular the runs do not establish uniformity
of the Gaussian deformation determinant or the near-identical
noise pair estimates in the Gaussian lower argument.

\subsection{Which conclusions survive a weaker Gaussian input?}

The two sides of the count theorem can be applied separately. In
particular, a change to a numerical upper bound need not change the
lower result. To state precisely what is needed, let $\ell>0$ be any
candidate lower rate and let $b\ge0$ be any candidate upper rate.

\begin{corollary}[Separate transfer of the two bounds]\label{cor:separate}
Let $F$ satisfy the model assumptions of Section~\ref{sec:result}.
For each fixed $a>0$ the following implications hold.
\begin{enumerate}
\item If the localized Gaussian lower statement in
Section~\ref{sec:inputs} holds with $\ell$ in place of $s_*$ at
every accuracy, then
$\Pr\{L_n(F)\le\ell-a\}\le e^{-c_a n^{1/17}}$
for all sufficiently large $n$.
\item Suppose that for this $F$ the smoothed upper bound
$\lim_{t\uparrow1}\limsup_n\Pr\{H_{n,t}(F)>b+d\}=0$
holds for every $d>0$. Then
$\Pr\{L_n(F)\ge b+a\}\le e^{-c'_a n}$
for all sufficiently large $n$.
\end{enumerate}
\end{corollary}
\begin{proof}
In the first implication take $0<a<\ell$, decreasing $a$ if
necessary. The mean estimate for the restricted completed game
in Section~\ref{sec:strong} uses only the localized Gaussian lower
statement, fixed-noise determinant removal, diffuse replacement and
two-sided recovery. It gives \eqref{eq:restrictedmean} with $\ell$
substituted for $s_*$. The concentration argument and
Corollary~\ref{cor:stretched} use no upper count estimate at any
positive rate. They apply with the same substitution.

In the second implication, recovery and the triangle inequality give
$\Pr\{L_n>b+2d\}\to0$ for each fixed $d>0$. Boundedness by $\log4$
implies $\limsup_n\mathbb E L_n\le b$. Apply
Proposition~\ref{prop:logtail} with accuracy $a/2$.
\end{proof}

Thus the limit of the unrestricted Gaussian count, by itself, would
still leave two specific tasks. One needs
a lower bound localized in the strategy coordinates and ties,
and an upper bound stable under the row-dependent shifts of
Section~\ref{sec:upper}. The latter is where the common choice of
multipliers is used.

\paragraph{Limits of the conclusion.}
The proof uses absolute continuity to extract a bounded-density
part of arbitrarily high probability for the row argument. The
smoothed bound alone needs only atomlessness and two moments.
The exact count for purely singular atomless laws and the case
of infinite variance are outside the result. The full joint
quadratic transport assertion for all finite-variance inputs
is also left open. Corollary~\ref{cor:wpweak} gives a sufficient
one-sided tail condition and separates the two sampling conclusions. The support and bounded-test assertions of
Theorem~\ref{thm:select} require no extra moment. Correlation of
payoffs within a cell is a separate change of model.
\section{How this work was carried out}\label{sec:howdone}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, \mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the AI systems were used to derive and check the proofs, to write the programs, to run the computations and to draft the text. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable 5.2, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} \emph{Proved in the text, using none of the inputs of Section~\ref{sec:inputs}:} Theorem~\ref{thm:det}; Lemma~\ref{lem:spread} and Corollary~\ref{cor:maskspread}; Lemmas~\ref{lem:width}, \ref{lem:crossing} and~\ref{lem:fiber}; Propositions~\ref{prop:fiberrow} and~\ref{prop:all}; Lemmas~\ref{lem:continuity} and~\ref{lem:neg}; Theorem~\ref{thm:recover}; Propositions~\ref{prop:mom} and~\ref{prop:logtail}; Lemma~\ref{lem:diffrep2}; Proposition~\ref{prop:subg}, under its subgaussian hypothesis; Corollary~\ref{cor:diff}; and Corollary~\ref{cor:separate}, an implication whose hypotheses take the place of the inputs. \emph{Proved given results of the Gaussian paper \cite{gauss}:} Lemma~\ref{lem:loc}, from the proof of \cite[Theorem~8]{gauss} with \cite[Lemma~4, Theorems~5 and~6]{gauss}; Proposition~\ref{prop:lower} and Corollary~\ref{cor:stretched}, which use Lemma~\ref{lem:loc}. \emph{Proved with computer assistance:} Lemma~\ref{lem:shared}, the common multipliers for all row thresholds (\texttt{local\_shared.cpp} for Appendix~\ref{sec:local}; \texttt{cover.cpp} with \texttt{upperquad.hpp} and \texttt{check\_tail\_constants.py} for Appendix~\ref{sec:global}), under the arithmetic model of item 4 of Section~\ref{sec:inputs}. \emph{Deduced in the text from these results and from items 1 to 4 of Section~\ref{sec:inputs}:} Theorems~\ref{thm:main}, \ref{thm:bulk2}, \ref{thm:select} and~\ref{thm:strong}, Corollaries~\ref{cor:refresh} and~\ref{cor:variance}, Proposition~\ref{prop:wp} and Corollary~\ref{cor:wpweak} (under their tail hypotheses). \emph{Tests and diagnostics only, not proofs:} the two-action check, the exact finite examples and the tail table of Section~\ref{sec:checks} (\texttt{two\_actions.py}, \texttt{row\_checks.py}, \texttt{columns.py}, \texttt{tail\_checks.py}), and the cross-check of printed inputs and margins (\texttt{check\_summaries.py}).

\textbf{Limits:} The model has two players with $n$ actions each and independent payoffs from one fixed absolutely continuous law of mean zero and variance one. Purely singular atomless laws, infinite variance and payoffs correlated within a cell are outside the result, and the full quadratic transport assertion for every finite-variance law is open (Corollary~\ref{cor:wpweak} gives a sufficient one-sided tail condition). The identification of the limit rests on the Gaussian paper \cite{gauss}, which has not yet been peer reviewed, and on the computer-assisted Lemma~\ref{lem:shared}. The computer-assisted steps are interval computations with directed rounding (GNU MPFR) and binary64 quadrature sums with a priori error bounds proved in the text and in \cite{gauss}; they are not formal proofs, and they hold under the arithmetic model of item 4 of Section~\ref{sec:inputs}. The programs do not check the probabilistic arguments, the symbolic reductions or the error proofs. The margin of the common-multiplier covers is small: the largest bounds are $.138624545432996$ and $.138624544569474$, against $.13862455786$. No rate of convergence is claimed; for laws with slowly decaying tails the replacement errors may tend to zero only slowly. The power $1/17$ in the lower deviation bound is not claimed to be optimal. The proof is not machine-checked in full.

{\sloppy\textbf{Programs and saved outputs:} The programs and their saved outputs are at \url{\repourl}, in the folders \texttt{code} and \texttt{checks}; the file \texttt{README.md} there gives the command for each program, the environment and the run times. The programs of the Gaussian paper are in its own repository \cite{gauss}. Section~\ref{sec:checks} and Appendices~\ref{sec:local} and~\ref{sec:global} describe what each program checks.\par}
\clearpage
\appendix
\section{A local choice independent of the tie}\label{sec:local}
We prove the local part of Lemma~\ref{lem:shared} using the scalar
inputs of Section~\ref{sec:inputs}. The interval inputs of the program
for $p_*,q_1,q_0,\lambda_{\rm m},\mu_{\rm m},\nu_{\rm m}$ (decimal
centers padded by $10^{-10}$ to $2\cdot10^{-9}$) contain the printed
enclosures of \cite{gauss} in its file \texttt{rs\_root.txt};
\texttt{check\_summaries.py} checks this. The affine choices in
\cite[Lemma~10]{gauss} depend on the tie. Here the same pair of
multipliers must work on the entire tie line. Let $\gamma$ be the
binary64 value nearest $.756$, $W=w/\sqrt d$, $X=(y-\gamma w)/\sqrt d$,
and use a star for the values at $w=B_*,y=A_*$. Put
$z=(s,W-W_*,X-X_*)$. Use the exact decimals
\begin{align*}
 \lambda&=\lambda_*+(1.00994503,.15113901,.38990492)\cdot z,\\
 R&=(.29700624,-.78519216,-1.56588052)\cdot z,\qquad r=R/\sqrt d .
\end{align*}
Take the cube of radius $.002$ in the \emph{original} coordinates
$x=(s,w-B_*,y-A_*,v-\nu_*)$. Bound $L$ in \eqref{eq:U} from above by
$(\mathbb E P-p_*)^2/(2p_*)$ and denote the resulting composite by
$V_0(x)$. At the center $\mathbb E P=p_*$, so this quadratic and
its first derivatives vanish. Also
$\lambda_*-D_*T_*^2=p_*$, giving $V_0(0)=s_*/2$.

Here are the stationarity checks before composition. For
$\ell=\log K_{p_*}$ the scalar equations and the heat equation
$2K_d=K_{cc}$ give
\[
 \mathbb E[Z(\ell_c)_*]=-B_*\lambda_*,\qquad
 2\mathbb E(\ell_d)_*=-\lambda_*+T_*^2,\qquad
 \mathbb E(\ell_\lambda)_*=-1/2
\]
as in \cite[Sections~4.1 and~7.1]{gauss}. In particular
$\mathbb E[H(\ell_h)_*]=A_*$ whereas $\mathbb E HM=A_*/B_*$.
The latter ratio enters the geometric exclusion in
Section~\ref{sec:global}. In the order $(s,w,y,v,\lambda,r)$
the gradient of the expected log term at the center is
\[
 (z_*,-B_*T_*^2,0,0,-1/2,-A_*).
\]
Indeed the $s$ entry uses $(\ell_h)_*=B_* M$ and the $r$ entry
uses $(\ell_c)_*=-T_*Q_0$ with both fields of unit second moment.
The derivative in $v$ uses $\ell_v=-\ell_c$ and $\mathbb E Q_0=0$.
The deterministic terms have opposite gradient, so $V_0'(0)=0$.

The program \texttt{code/local\_shared.cpp} uses value, gradient,
Hessian and third derivatives with directed interval endpoints.
It implements the above nonlinear composition before forming the two
ray arguments, padding the slope decimals by $10^{-12}$. In the
notation below the two log weights are $\chi+\log J(a)$ and
$\log J(b)$, with $J$ from Section~\ref{sec:inputs}. Their difference
has logistic transform $P$, and $\ell$ is the log of the sum of
their exponentials plus $\log\varphi(b)$. Thus the first three
logistic derivatives use $P(1-P)$ times $1$, $1-2P$ and
$1-6P(1-P)$. The program encloses
the central Hessian and adds to each entry its variation bound
$\sum_k[-.002000001,.002000001]\partial_{ijk} V_0(\text{cube})$,
using the slightly enlarged cube. For each orthant up to overall
sign, choose the upper endpoint for same-sign pairs and the lower
for opposite signs. This symmetric matrix dominates the quadratic
form on that orthant. All four Schur pivots were negative in each
of the eight cases. The largest upper pivot on the enlarged cube
was below $-.08316$. Thus $V_0$ is strictly concave there and the
claimed local inequality follows.

\paragraph{Error account for the changed multipliers.}
We use the local certified quadrature argument in
\cite[Section~7.4]{gauss}, including its Legendre nodes, Taylor table
and arithmetic assumptions. Both appendices assume IEEE binary64
with rounding to nearest, gradual underflow, correctly rounded
square roots, no contraction or reassociation, and at least 64
significand bits for the long-double rule data. The local check uses
outward interval operations and directed MPFR endpoints. For $J$ it
uses the degree-12 Taylor expansion at a multiple of $1/256$ with
coefficients from $J'=1+xJ$. For a center $u\in[-16,16]$,
$J(u+1/16)<3J(u)$ bounds the modulus on the disk of radius $1/16$.
The checked offset below $.002$ gives remainder at most
$3(.032)^{13}J(u)/(1-.032)<10^{-18}J(u)$, covered by the
$10^{-16}J(u)$ allowance. The following bounds check that the
new derivatives fit its error allowance. On the enlarged cube
$\lambda>.3398$, $|r|<.012$, $|w|<.519$ and $d>.73$.
The program bounds the absolute partial derivatives at orders
one, two, three respectively by
\[
 \begin{array}{c|rrr}
 &1&2&3\\\hline
 \lambda &1.011&.325&1.664\\
 r &2.144&3.044&14.51
 \end{array}
\]
and the chain rule gives bounds $2.63,14,107$ for $\lambda^{-1/2}$.
To check the substitution use
\[
 a=(T_*H+s(H+M))\lambda^{-1/2},\quad
 b=(v-wZ)d^{-1/2}-rQ_0\sqrt d,\quad
 \chi=\tfrac12\log(p_*/(\lambda d)).
\]
For a mixed derivative of order $j$ of a product, sum the suprema
of the two factor derivatives of orders $k,j-k$ times $\binom jk$.
The scalar derivative bounds for $d^{-1/2}$ and $\sqrt d$ in the
Gaussian estimate are $(1,4,20)$ and $(.62,1.7,4)$. With
$F_0=2+|H|+|Z|$, using $|M|\le4F_0,|Q_0|\le10F_0$ gives common
real bounds $(40,100,500)F_0$ on the three orders for $a,b,\chi$.
On the same complex panel ellipses of parameter $1.6$ we have
$|M|\le21,|Q_0|\le86$ and $|H|,|Z|\le11.04$.
The corresponding derivative bounds are $300,5000,5000$ and
$|\chi'|<2.2$. The smaller ranges of $s,w,v,r$ and the lower bound
on $\lambda$ preserve the argument bounds
$|a|\le5,|b|\le9.6,|\operatorname{Im}a|\le.072,
|\operatorname{Im}b|\le.155$ using the base field imaginary-part
bounds $2.5,4.1$. In particular the denominator estimates for the
two rays are unchanged. The resulting integrands before weighting
by the normal densities are bounded by $10^{10} F_0^6$ on the real
plane. On the ellipses the weighted integrands are bounded by
$10^{16}$, using the same derivative estimates for $J'/J$ as in
\cite[Section~7.4]{gauss}. The integrated real tail allowance
$4\cdot10^{-9}$ and the tensor quadrature allowance
$8\cdot22^2\cdot10^{16}(1.6)^{-127}/.6<8\cdot10^{-7}$
fit within $10^{-5}$ per expectation. The program uses 46 panels on
$[-11,11]$ per variable with the order-64 rule.
\section{Verifying one multiplier pair for all real thresholds}\label{sec:global}

This section completes the computer-assisted proof of
Lemma~\ref{lem:shared}. The deterministic terms, the tails and the
interpolation are evaluated in outward interval arithmetic. The normal
expectations at the vertices are binary64 quadrature sums with the a
priori error budget of \cite[Section~7.6]{gauss}; the proof therefore
rests on item 4 of Section~\ref{sec:inputs}. The cover in \cite[Section~7.5]{gauss} has
four coordinates. Here we subdivide only the three that determine the
multipliers. At each vertex we enclose the supremum over the entire
threshold line with the same multipliers. We then interpolate on the
three-dimensional box. A second pass treats the outside of the local
threshold interval at the triples sent to Section~\ref{sec:local}.

\subsection{Interpolation on a triple}

Let $\gamma$ be the binary64 number nearest $.756$, and use
\[
 W=w/\sqrt d,\quad X=(y-\gamma w)/\sqrt d,\quad
 Y=X+\gamma W,\quad V=v/\sqrt d,\quad R=r\sqrt d .
\]
Write $\rho=\mathbb E[ZQ_0]=B_*\lambda_*/T_*$ by the scalar identities
and Gaussian integration by parts. Put
\[
 a=V-WZ-RQ_0,\qquad b=\alpha H+\beta M,\quad
 \alpha=(T_*+s)/\sqrt\lambda,\quad\beta=s/\sqrt\lambda,\quad
 \eta=\sqrt{p_*/(d\lambda)} .
\]
Here $\eta$ denotes a ratio of site weights. In this section $a$ is
the threshold argument and $b$ the strategy argument, reversing the
order in the local derivative check. With
$J(u)=\int_0^\infty\exp(-x^2/2+ux)\,dx$ we have
\[
 K_{p_*}=\varphi(a)\{J(a)+\eta J(b)\},
 \qquad P=\frac{\eta J(b)}{J(a)+\eta J(b)} .
\]
At each triple vertex choose $\lambda>0,R$, and extend them by
multilinear interpolation in $(s,W,X)$ alone. This keeps $\lambda$
positive and gives $r=R/\sqrt d$ independently of $V$. On a shared
boundary either box's prescription suffices.

For each fixed $u\in I$ write $c_u=u/\sqrt{p_*}-1$. The last term of
\eqref{eq:U} is the supremum of
$c_u\mathbb E P-(u^2-p_*)/2$. After separating $\log\varphi(a)$,
the remaining random expression for this fixed $u$ has the form
$\log(e^f+e^g)+c_uP$ with $P=e^g/(e^f+e^g)$. It is convex and
coordinatewise nondecreasing in $(f,g)$ since $|c_u|<1$, its derivative
in $g$ is $P+c_uP(1-P)$, the derivative in $f$ is the complement,
and the curvature in the difference
is $P(1-P)(1+c_u(1-2P))\ge0$. Here $f=\log J(a)$ and
\[
 g=\tfrac12\log p_*+\tfrac12\log(1+W^2)
   +\log\int_0^\infty e^{-\lambda x^2/2+hx}\,dx .
\]
At fixed $V$ the arguments $a,\lambda,h$ are affine along each
coordinate axis, so the two log integrals are convex along that
axis by H\"older. Both first derivatives of the outer function lie
in $[0,1]$. Thus only
the negative part of the second derivative of $g_0(W)=\log(1+W^2)/2$
needs a curvature allowance in these terms.

Since $\mathbb E Q_0=0$ and $\mathbb E Q_0^2=1$, we have
$\mathbb E a^2=V^2+W^2+R^2+2\rho WR$. After cancellation of $R^2$
against the term $(Y+R)^2/2$, the remaining terms, up to constants
and separately affine terms,
are
\[
 -s^2-V^2/2+G(W,X)+R\{X+(\gamma-\rho)W\},\qquad
 G=\frac{Y^2-W^2}{2}-T_*y-\frac{(w+y-z_*)^2}{4}.
\]
In particular $U+V^2/2$ is convex in $V$. If the interval length on
the threshold line is $h_V$, the linear interpolant of the endpoints
plus $\tfrac12 h_V^2 t(1-t)$ is an upper bound at fractional position $t$.
This holds after maximizing over $u$, since the correction is
independent of $u$.

For the other three axes let $\Delta_X$ be the maximum of zero and all
drops of $R$ on increasing $X$ edges, and $\Delta_W$ the largest absolute
change on $W$ edges. Multilinearity bounds parallel segments by the same
changes. The respective coefficients of $t(1-t)$ for the three axes are
\begin{align*}
 c_s&=h_s^2,\\
 c_W&=\tfrac12h_W^2\{\sup(-g_0'')_+-\inf G_{WW}\}
        +|\gamma-\rho|h_W\Delta_W,\\
 c_X&=h_X\Delta_X-\tfrac12 h_X^2\inf G_{XX}.
\end{align*}
Negative coefficients may be replaced by zero. To see the derivative
bounds used in the program, put $D_0=(1+W^2)^{-1/2}$ and
$P_0=(X+(1+\gamma)W)D_0$. Then
\begin{align*}
 G_{XX}&=1-D_0^2/2,\qquad
 G_{WW}=\gamma^2-1-T_*y''-((P_0')^2+(P_0-z_*)P_0'')/2,\\
 P_0'&=(1+\gamma-XW)D_0^3,\qquad
 P_0''=((2W^2-1)X-3(1+\gamma)W)D_0^5,\\
 y''&=((2W^2-1)X-3\gamma W)D_0^5 .
\end{align*}
Primes here mean differentiation in $W$. Each bound follows by adding
a quadratic to make the slice convex. Apply them at fixed $V,u$ and use
the vertex suprema. Edge elimination in order $X,W,s$ is valid because
interpolation in the other variables is a convex combination. For
endpoint upper bounds $f_0,f_1$ and positive coefficient $c$ the edge
upper bound is
\[
 \max(f_0,f_1)+\frac{(c-|f_0-f_1|)_+^2}{4c}.
\]
For $c\le0$ use the larger endpoint. This proves the reduction to
one-dimensional suprema without adapting the multipliers to $V$.

\subsection{The two infinite tails at a vertex}

Write $x_+=\max(x,0)$ and $x_-=\max(-x,0)$.
All certified vertices have $\eta<5$. Write $L_0(m)=L(m/\sqrt{p_*})$.
Convexity and evaluation at endpoints give $L_0(m)<.09$ for
$0\le m\le1$ and $L_0(m)<.027$ for $0\le m\le.45$.
For $V<0$ the Gaussian tail bound $\Phi(a)\le e^{-(a_-)^2/2}$
and the upper bound $J(b)\le\sqrt{2\pi}e^{b_+^2/2}$ give
\[
 \mathbb E\log K_{p_*}
 \le 1.81+\tfrac12(.708|\alpha|+\beta_+)^2-V^2/2 .
\]
Indeed both summands of $K_{p_*}$ admit a factor $e^{-a_-^2/2}$
in their upper bounds, $\log 6<1.81$,
$\mathbb E a_-^2\ge(\mathbb E a)_-^2=V^2$, and
$\|b_+\|_2\le|\alpha|/\sqrt2+\beta_+$ since $M\ge0$.

For $V\ge K$ partition each of $|H|,|Z|$ into unit intervals with upper
endpoints $i,j\in\{1,\ldots,6\}$, and a tail. On a finite rectangle put
\begin{align*}
 b_i^+&=|\alpha|i+3.31\beta_+(1+.402i),\\
 Q_j^+&=5\{.81+(.604j-.969)_+\},\quad Q_j^-=5(.971+.604j),\\
 A_j&=K-Wj-R_+Q_j^+-R_-Q_j^-,\qquad
 h_{ij}=\tfrac12\{(A_j)_+^2-(b_i^+)^2\}.
\end{align*}
These give $b_+\le b_i^+$ and $a\ge A_j$. In fact the $D=1$
representation in Section~\ref{sec:inputs} and \cite[Section~7.6]{gauss} gives
$M=P_*j_0(t_0H)/(s_0\sqrt{\lambda_0})$ and
$Q_0=((1-P_*)j_0(B)-B)/\sqrt{\mu_0}$, where $j_0=J'/J$,
$B=v_0-s_0 Z$ and $P_*$ is the base active probability.
Use $j_0(u)\le1+u_+$, $j_0(u)-u=1/J(u)\le\sqrt{2/\pi}$
for $u\ge0$, and $j_0(u)\le j_0(0)$ otherwise. The scalar enclosures
give the constants above.

The log factor is at most $1.81+(-h_{ij})_+$, since
$K_{p_*}\le1+\eta e^{-h_{ij}}$.
For $h_{ij}>0$ we can also use
\[
 \log K_{p_*}\le q_{ij},\qquad
 P\le\min(1,2q_{ij}),\qquad
 q_{ij}=\eta(1+h_{ij}/32)^{-32}.
\]
Here $a>0$ implies $\Phi(a)\ge1/2$. Upper bounds on the six
half-normal bin probabilities in order are
$.683,.272,.043,.00264,.000063,.0000006$. Independence gives product
weights. Outside this square $b_+\le6.4+5.5|H|$ and
$\log K_{p_*}\le43+31H^2$. Mills' inequality and integration by parts
bound the contribution by $.0000027$. The program charges $.00002$
to each upper expectation. The companion
\texttt{code/check\_tail\_constants.py} checks the numerical inequalities
using rational arithmetic, including the six bin masses by an integrated
Taylor upper bound.

The code selects a left endpoint in $[-10,-4]$ and a right endpoint
$K\in[4,90]$. It uses the two bounds above outside those endpoints
and recursively bisects the remaining threshold interval. Every
termination of bisection returns the edge upper bound, including
termination at a resource cap. A loose bound can require a finer
triple subdivision.

\subsection{Enclosures and the two runs}

To convert the $D=1$ root to the present normalization, put
$q=1+s_0^2$. Then $B_*=s_0/\sqrt q$, $D_*=1/q$,
$T_*=\sqrt{q\mu_0}$, $\nu_*=v_0/\sqrt q$ and
$\lambda_*=q\lambda_0$. In particular $W_*=s_0$.
The input intervals for $s_0,p_*,v_0,\lambda_0,\mu_0$ contain
the corresponding directed enclosures in \texttt{rs\_root.txt}.
In particular we use the finer printed enclosures in addition to
the rounded bounds of Lemma~4 of \cite{gauss}.
The analytic quadrature and arithmetic estimates of
\cite[Section~7.6]{gauss} are inputs to this check. Relative to the Gaussian program,
the only change in \texttt{code/upperquad.hpp} is its threshold guard. Here are the range checks
for extending that argument. At the actual calls $|V|\le90$,
$W\le1.86$, $d>.224$, $|r|<2.451$, $\lambda>.0649$,
$|\alpha|<2.81$, $|\beta|<2.83$. The internal threshold after midpoint
rounding has $|v/\sqrt d|<90.001$. Thus on the real node square
$|H|,|Z|\le9$, the bounds $|Q_0|<38$, $|M|<16$ still give
$|a|<203$, $|b|<72$. In particular the lower end of the interpolation
table is safe and the affine arithmetic stays within the absolute
sum bound $500$. Globally $|a|\le115+10|Z|$, $|b|\le10+7|H|$,
so $24+2a^2+2b^2\le10^5(1+H^2+Z^2)$. The tile and complex bounds
in that section use the computed argument enclosures, and the
summation allowance uses the actual $|v/\sqrt d|$.

For the outer midpoint conversion the multipliers used in the
quadrature are the chosen binary64 values. The program charges
$500000$ times the sum of coordinate errors in $w,v$ (the multipliers
are binary64 numbers, so they carry no conversion error) to each
expectation.
Indeed along the rounding segments $\|a\|_2<96$,
$\|a_w\|_2<470$, $|a_v|<3$ and
$|(\log\eta)_w|<5$. These follow by differentiating
$a=(v-wZ)/\sqrt d-r\sqrt d Q_0$. Use Cauchy--Schwarz and
$|\partial_a\log K_{p_*}|,|\partial_a P|\le1+2|a|$.
In the inner run the exact affine multipliers of Section~\ref{sec:local}
are enclosed using the scalar root intervals. The slope pads are
$10^{-13}$ about the displayed decimal coefficients converted to
binary64. There $|V|\le12$, $W<.61$, $|r|<.01$, $\lambda>.34$,
$|s|<.002$. Consequently $\|a\|_2<12.63$,
$\|a_w\|_2<12$, $\|a_r\|_2\le1$ and $\|b\|_2<.412$.
The program charges $1000$ times the summed $w,v$ errors and $40$
times the summed $\lambda,r$ errors. For the $\lambda$ term use
$|b_\lambda|=|b|/(2\lambda)$, $|\partial_b \log K_{p_*}|,|\partial_bP|
\le1+|b|$ and $|(\log\eta)_\lambda|=1/(2\lambda)$.
The deterministic terms are evaluated by outward interval arithmetic.

In the following box descriptions, the non-dyadic decimal endpoints
and the deferral radius denote their nearest binary64 values. The
same endpoints are used on both sides of each split.
The initial outer box in $(s,W,X)$ is
\[
 [-.71875,.46875]\times[0,1.859375]\times[-2.90625,.71875].
\]
It contains the domain of Lemma~\ref{lem:shared} by direct substitution
(the upper $X$ endpoint follows also by monotonicity of
$(.71-\gamma w)/\sqrt{1-w^2}$).
We exclude boxes disjoint from that domain, using in particular
$|X+(\gamma-A_*/B_*)W|\le1$. A box wholly within
$\max(|s|,|w-B_*|,|y-A_*|)<.00105$ is deferred. Other boxes must have
a certified upper bound below the binary64 number nearest
$.13862455786<s_*/2$, or be subdivided. Trial evaluations and Newton
iterations only suggest controls and subdivisions.

The inner run covers a box containing all deferred triples,
\[
 [-.001051,.001051]\times[.60210,.60546]\times[-.25743,-.25272].
\]
It uses the exact affine choices in $(s,W,X)$ from
Section~\ref{sec:local}, so interpolation reproduces those same choices.
It checks $V\le.96878$ and $V\ge.9718$, including both infinite tails.
For a deferred triple and $.96878\le V\le.9718$ the program verifies
$|v-\nu_*|<.001912$ by interval substitution. Thus the local Hessian
check applies for all remaining thresholds with the very same
multipliers. These arguments establish the claimed strict inequality
off the central point.

\begin{center}
\small
\begin{tabular}{lrr}
\toprule
Check & Outer & Inner\\
\midrule
Triple vertices & 2,237 & 294\\
Quadrature calls & 55,297 & 11,574\\
Boxes accepted by interpolation & 1,197 & 145\\
Boxes excluded by the domain & 41 & 0\\
Boxes sent to the inner run & 29 & 0\\
Unresolved boxes & 0 & 0\\
Largest accepted upper bound & $.1386245454330$ & $.1386245445695$\\
\bottomrule
\end{tabular}
\end{center}

These are the recorded runs of \texttt{code/cover.cpp} with \texttt{-DVERIFY},
and additionally \texttt{-DINNER} for the second run.
The script \texttt{code/replay.sh} builds both. A subdivision message concerns a
preliminary bound on a vertex of a larger box. The final acceptance
test uses the certified bounds on the resulting smaller boxes.

\clearpage
\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}\raggedright
\bibitem{first}
T. Atashbar. \emph{The Typical Random Game Has Fewer Nash Equilibria Than
the Average}. Version 1.1, 12 December 2026.
\href{https://doi.org/10.5281/zenodo.25112191}{doi:10.5281/zenodo.25112191}.

\bibitem{second}
T. Atashbar. \emph{The Second-Moment Exponent of the Number of Nash
Equilibria in Random Bimatrix Games Is Attained at a Symmetric Point}.
Version 1.0, 15 December 2026.
\href{https://doi.org/10.5281/zenodo.25253442}{doi:10.5281/zenodo.25253442}.

\bibitem{gauss}
T. Atashbar. \emph{The Typical Number of Nash Equilibria in Gaussian
Bimatrix Games}. Version 1.5, 18 December 2026.
\href{https://doi.org/10.5281/zenodo.25341317}{doi:10.5281/zenodo.25341317}
(all versions).
\href{https://github.com/tatashbar/typical-number-nash-equilibria-gaussian-games/tree/v1.5}{Source and verification programs}.

\bibitem{corr}
T. Atashbar. \emph{Payoff Correlation and the Typical Number of Nash
Equilibria}. Version 1.4, 18 December 2026.
\href{https://doi.org/10.5281/zenodo.25363143}{doi:10.5281/zenodo.25363143}
(all versions).

\bibitem{conc}
T. Atashbar. \emph{Concentration of the Number of Nash Equilibria in
Gaussian Bimatrix Games Across the Full Correlation Range}. Version 1.2, 18 December 2026.
\href{https://doi.org/10.5281/zenodo.25365353}{doi:10.5281/zenodo.25365353}
(all versions).
\href{https://github.com/tatashbar/concentration-number-nash-equilibria-gaussian-games}{Source and programs}.

\bibitem{minus}
T. Atashbar. \emph{The Typical Number of Nash Equilibria in Gaussian
Bimatrix Games at Correlation $-9/20$}. Version 1.1, 18 December 2026.
\href{https://doi.org/10.5281/zenodo.25370097}{doi:10.5281/zenodo.25370097}
(all versions).
\href{https://github.com/tatashbar/typical-number-nash-equilibria-correlation-minus-9-20}{Source and programs}.

\bibitem{dim}
T. Atashbar. \emph{The Dimension Limit for the Number of Nash Equilibria in
Gaussian Bimatrix Games}. Version 1.0, 18 December 2026.
\href{https://doi.org/10.5281/zenodo.25400154}{doi:10.5281/zenodo.25400154}
(all versions:
\href{https://doi.org/10.5281/zenodo.25400153}{doi:10.5281/zenodo.25400153}).
\href{https://github.com/tatashbar/dimension-limit-nash-equilibria-gaussian-games}{Source and programs}.

\bibitem{bvh}
A. S. Bandeira and R. van Handel. Sharp nonasymptotic bounds on the
norm of random matrices with independent entries.
\emph{Annals of Probability} 44 (2016), 2479--2506.
\href{https://doi.org/10.1214/15-AOP1025}{doi:10.1214/15-AOP1025}.

\bibitem{bvv}
I. B\'ar\'any, S. Vempala and A. Vetta. Nash equilibria in random games.
\emph{Random Structures \& Algorithms} 31 (2007), 391--405.
\href{https://doi.org/10.1002/rsa.20199}{doi:10.1002/rsa.20199}.

\bibitem{bbm}
G. Ben Arous, P. Bourgade and B. McKenna. Exponential growth of random
determinants beyond invariance. \emph{Probability and Mathematical
Physics} 3 (2022), 731--789.
\href{https://doi.org/10.2140/pmp.2022.3.731}{doi:10.2140/pmp.2022.3.731}.

\bibitem{berg}
J. Berg. Statistical mechanics of random two-player games.
\emph{Physical Review E} 61 (2000), 2327--2339.
\href{https://doi.org/10.1103/PhysRevE.61.2327}{doi:10.1103/PhysRevE.61.2327}.
\href{https://arxiv.org/abs/cond-mat/9910357}{arXiv:cond-mat/9910357}.

\bibitem{bw}
J. Berg and M. Weigt. Entropy and typical properties of Nash equilibria
in two-player games. \emph{Europhysics Letters} 48 (1999), 129--135.
\href{https://doi.org/10.1209/epl/i1999-00456-2}{doi:10.1209/epl/i1999-00456-2}.
\href{https://arxiv.org/abs/cond-mat/9905076}{arXiv:cond-mat/9905076}.

\bibitem{chat}
S. Chatterjee. A generalization of the Lindeberg principle.
\emph{Annals of Probability} 34 (2006), 2061--2076.
\href{https://doi.org/10.1214/009117906000000575}{doi:10.1214/009117906000000575}.

\bibitem{cls}
W.-K. Chen, T.-L. Lu and A. Sen. Universality of annealed complexity in
the spherical pure $p$-spin model.
\href{https://arxiv.org/abs/2610.23701v1}{arXiv:2610.23701v1}, 2026.

\bibitem{kim}
T. Kim. Regularized bulk universality versus bounded-disorder
nonuniversality for annealed complexity of spherical $p$-spin
landscapes. \href{https://arxiv.org/abs/2607.27613v1}{arXiv:2607.27613v1}, 2026.

\bibitem{mb}
A. McLennan and J. Berg. Asymptotic expected number of Nash equilibria
of two-player normal form games. \emph{Games and Economic Behavior}
51 (2005), 264--295.
\href{https://doi.org/10.1016/j.geb.2004.10.008}{doi:10.1016/j.geb.2004.10.008}.

\bibitem{ns}
S. Nakajima and N. Sun. Sharp threshold sequence and universality for
Ising perceptron models. In \emph{Proceedings of the 2023 Annual ACM-SIAM
Symposium on Discrete Algorithms (SODA)}, 638--674, 2023.
\href{https://doi.org/10.1137/1.9781611977554.ch28}{doi:10.1137/1.9781611977554.ch28}.
\href{https://arxiv.org/abs/2204.03469v1}{arXiv:2204.03469v1}.

\bibitem{nash}
J. F. Nash, Jr. Equilibrium points in $n$-person games.
\emph{Proceedings of the National Academy of Sciences} 36 (1950), 48--49.
\href{https://doi.org/10.1073/pnas.36.1.48}{doi:10.1073/pnas.36.1.48}.

\bibitem{rv}
M. Rudelson and R. Vershynin. Small ball probabilities for linear
images of high-dimensional distributions.
\emph{International Mathematics Research Notices} 2015 (19), 9594--9617.
\href{https://doi.org/10.1093/imrn/rnu243}{doi:10.1093/imrn/rnu243}.

\bibitem{ss}
M. Sawhney and M. Sellke. Free energy universality of spherical spin glasses.
\href{https://arxiv.org/abs/2408.13701v1}{arXiv:2408.13701v1}, 2024.

\bibitem{ybk}
Y. Q. Yin, Z. D. Bai and P. R. Krishnaiah. On the limit of the largest
eigenvalue of the large dimensional sample covariance matrix.
\emph{Probability Theory and Related Fields} 78 (1988), 509--521.
\href{https://doi.org/10.1007/BF00353874}{doi:10.1007/BF00353874}.

\bibitem{zhou}
H. Zhou. Equilibrium fluctuations and exact ties in random matrix games.
\href{https://arxiv.org/abs/2611.38719v1}{arXiv:2611.38719v1}, 2026.
\end{thebibliography}
\endgroup
\end{document}